\documentclass[runningheads,envcountsame,envcountsect,orivec]{llncs}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{enumitem,etoolbox}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{tikz}
\definecolor{linkblue}{RGB}{0,51,153}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\usepackage{orcidlink}
\usepackage{xurl}

\makeatletter
\ifdefined\Hy@theorem@makelinktarget
  \let\sp@makelinktarget\Hy@theorem@makelinktarget
  \let\sp@refstepcounter\Hy@theorem@refstepcounter
  \patchcmd{\sp@refstepcounter}{\Hy@theorem@makelinktarget}{\sp@makelinktarget}
    {\patchcmd{\@spthm}{\refstepcounter}{\sp@refstepcounter}{}{}}{}
\fi
\makeatother

\makeatletter
\def\toclevel@part{0}
\renewcommand{\part}[1]{%
  \clearpage
  \refstepcounter{part}%
  \addcontentsline{toc}{part}{Part \thepart\texorpdfstring{\quad}{ }#1}%
  {\centering\LARGE\bfseries Part \thepart\quad #1\par}%
  \nobreak\medskip}
\makeatother

\hypersetup{
  bookmarksdepth=2,
  pdftitle={A Geometric Approach to Provable Security in Symmetric Primitives},
  pdfauthor={Chongxu Ren, Chun Guo, and Hongbo Yu}
}

\allowdisplaybreaks[4]
\numberwithin{equation}{section}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Adv}{\operatorname{Adv}}
\newcommand{\Feis}{\mathsf{Feis}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\cM}{\mathcal{M}}

\newcommand{\cD}{\mathcal{D}}
\newcommand{\cF}{\mathcal{F}}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\sR}{\mathsf{R}}
\newcommand{\sL}{\mathsf{L}}

\newcommand{\sT}{\mathsf{T}}

\newcommand{\F}{\mathbb{F}_2}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\GL}{\operatorname{GL}}

\newcommand{\rk}{\operatorname{rank}}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Unif}{\operatorname{Unif}}
\newcommand{\law}{\operatorname{law}}

\title{A Geometric Approach to Provable Security\texorpdfstring{\\}{ }in Symmetric Primitives}
\titlerunning{A Geometric Approach to Provable Security}

\author{Chongxu Ren\inst{1}\orcidlink{0009-0006-6230-3375} \and
Chun Guo\inst{2}\orcidlink{0000-0002-8520-6301} \and
Hongbo Yu\inst{1}\orcidlink{0000-0001-8500-5991}}
\authorrunning{C. Ren, C. Guo, and H. Yu}

\institute{Department of Computer Science and Technology, Tsinghua University, Beijing, China\\
\email{\{rcx23@mails.,yuhongbo@\}tsinghua.edu.cn}
\and
School of Cyber Science and Technology, Shandong University, Qingdao, China\\
\email{chun.guo@sdu.edu.cn}}

\begin{document}
\maketitle

\begin{abstract}
A classical proof of block cipher security can follow the transcript of an adversary's queries and the cipher oracle's replies. When queries are made in superposition, measuring the replies to obtain such a transcript can destroy interference.

Inspired by Tim Beyne's geometric approach to symmetric-key cryptanalysis, we assign each unordered set of input--output pairs a vector. Its squared length gives the probability that the cipher realizes the pairs. Inner products capture interference. This separates cipher structure from adaptive choices in a classical linear program and a quantum semidefinite program for optimal distinguishing. Their duals unify classical transcript bounds and quantum query recording.

For polynomially many queries, we characterize eventual security of XOR-linear networks on $d\ge2$ words. Each of $L$ stages reads XORs of words and XORs a function of them into the state, preserving the values read. With independent uniform functions at each occurrence, classical chosen-plaintext security after some fixed number of repetitions implies quantum chosen-ciphertext security after $2\min\{d,L\}$ repetitions.

For balanced Feistel with independent uniform round functions, we prove that four rounds suffice against polynomially many adaptive quantum encryption queries and five when decryption is also allowed. Known quantum distinguishers show that both counts are minimal.

\end{abstract}

\section{Introduction}\label{sec:intro}\label{sec:intro-background}

In 1977 the US National Bureau of Standards published the Data Encryption Standard (DES)~\cite{nbs-des}. DES uses the Feistel construction to build an invertible cipher from round functions that need not be invertible. A decade later, Luby and Rackoff~\cite{luby-rackoff} showed that the same construction turns pseudorandom functions into a pseudorandom permutation.

Their proof separates the security of the round functions from the security provided by the Feistel structure. To study the structure in isolation, one replaces the round functions by independent uniform random functions, sampled once and kept fixed for all queries. The goal is to show that even a computationally unbounded adversary making polynomially many adaptive queries has negligible advantage in distinguishing the cipher from a uniform permutation.

For balanced Feistel on $2n$-bit blocks, the number of rounds needed for security depends on the queries allowed. Three rounds are necessary and sufficient against classical chosen-plaintext attacks (CPA). For chosen-ciphertext attacks (CCA), which also allow decryption, the minimum rises to four~\cite{luby-rackoff,NR99,PRS02,hougaard-feistel}. Maurer and Pietrzak~\cite{maurer-pietrzak-many} showed that sufficiently many rounds give security for up to $2^{cn}$ classical queries in both directions for any fixed $0<c<1$.

Much of the subsequent work kept the classical query model and varied the construction. In unbalanced~\cite{SK96,Lucks96,ZW09} and generalized Feistel networks~\cite{ZMI89,Nyb96,MV00}, a single round may update only part of the block. How quickly the effect of an update spreads~\cite{hoang-rogaway-gfn,SGW20,GS24} depends on which words share it~\cite{mars-nist,Nandi15,Sun24} and how they are permuted between rounds~\cite{SM10,YI11,YI14}. This dependence has motivated searches for efficient diffusion layers~\cite{DFLM19,DDGP22} and computer-aided security proofs~\cite{Chen26}. A similar issue arises in substitution--permutation networks with a partial nonlinear layer~\cite{cogliati-spn,guo-partial}.

A proof that applies to several constructions can help identify which features of a round matter for security. Work on alternatives to XOR~\cite{PRS02} and on the relation between Feistel, Lai--Massey and FOX~\cite{vaudenay-lai-massey,junod-vaudenay-fox,yun-park-lee,Grassi25} illustrates this approach. The UFLM framework~\cite{dai-uflm,GWL26}, for example, treats Feistel and Lai--Massey as instances of a single construction.

The security problem also changes if we keep the construction fixed and vary the adversary's access. A quantum adversary can submit a superposition of inputs and use the resulting state to prepare its next query~\cite{bdfz-qrom,kllnp-simon,kllnp-diff}. The classical round counts for balanced Feistel then no longer suffice. For three rounds under CPA, Kaplan et al.~\cite{kllnp-simon} and Santoli and Schaffner~\cite{santoli-schaffner} extended the result of Kuwakado and Morii~\cite{kuwakado-morii} to random round functions. Ito et al.~\cite{ito-feistel} established the corresponding result for four rounds under CCA. Both lower bounds use Simon's algorithm~\cite{simon}, also applied to Even--Mansour~\cite{kuwakado-em} and generalized Feistel networks~\cite{dong-li-wang-gfs,canale-leander-stennes}.

Zhandry~\cite{zhandry-prp} established the existence of quantum-secure pseudorandom permutations through a different construction. For balanced Feistel, Hosoyamada and Iwata~\cite{hosoyamada-iwata} claimed four-round security under adaptive quantum CPA. Bhaumik et al.~\cite{bhaumik-bad-norms} identified a gap in the proof and proved a bound against a uniform random function when all inputs are submitted together in one joint query. For fully adaptive queries, Carolan~\cite{carolan} proved that seven rounds suffice even under quantum CCA.

This leaves a gap between the known lower bounds and the seven-round proof. \emph{How many rounds of balanced Feistel are necessary and sufficient for security against polynomially many adaptive quantum queries, with and without decryption?}

One difficulty is that a classical transcript serves two purposes. Its plaintext--ciphertext pairs constrain the sampled permutation, while their order and the direction of each query describe the interaction. Learning that $x$ encrypts to $y$ imposes the same constraint as learning that $y$ decrypts to $x$, yet the adversary may choose different continuations. In a quantum interaction these alternatives can interfere, and measuring the replies to obtain a transcript can change the outcome.

The probability that the cipher satisfies a set of constraints is nevertheless well defined in either model. Separating these probabilities from the adversary's choices would let us analyze the cipher once and use that analysis in both classical and quantum security proofs.

Our work is inspired by Tim Beyne's geometric approach to symmetric-key cryptanalysis~\cite{beyne-linear,beyne-thesis}. Beyne studies a permutation through its action on distributions. A change of basis can reveal the propagation of differences~\cite{beyne-rijmen} or the interaction of several kinds of correlations~\cite{hu-mix,hu-niu-wang}. This perspective extends to sequential computations~\cite{NBHW26}.

For a security proof, we first need to decide which distribution to study. Consider two rounds of balanced Feistel (Example~\ref{ex:balanced-example}). Each round XORs a function of the left half into the right half and swaps the halves. Every fixed plaintext has a uniform ciphertext. For two plaintexts with the same left half, however, the first round uses the same mask twice. The XOR of their right halves is therefore preserved in the right halves of the ciphertexts. No change of basis can reveal this dependence from the distribution of a single ciphertext. We need the joint distribution, as in the study of pairwise independence by Beyne, Leander and Sch\"utt~\cite{beyne-leander-schutt}.

Vaudenay's distribution matrices~\cite{vaudenay-decorrelation} describe the joint behavior of an arbitrary tuple of inputs. They multiply when independent rounds are composed. An entry gives the probability $K(I)$ that a permutation realizes a specified set $I$ of input--output pairs. We call such a set a \emph{matching} when its inputs are distinct and its outputs are distinct. Throughout, one sampled permutation answers all queries. A public tweak, as in tweakable block ciphers~\cite{liskov-rivest-wagner,goldenberg-tweak,NI22}, would let the adversary select among permutations.

To see the geometry of these probabilities, give each permutation a coordinate. In the vector $v_I$ put the square root of its probability in that coordinate if it realizes $I$, and zero otherwise. Only permutations realizing both $I$ and $J$ contribute to the inner product, so
\[
  \langle v_I,v_J\rangle=K(I\cup J),
\]
where a conflict gives probability zero. Thus a squared length gives the probability of one matching, while an inner product supplies the coefficient of an interference term. In the two-round example, if $I$ and $J$ each contain a single pair, both vectors have their ideal lengths but their inner product can differ. This is why the dependence can already affect one quantum query (Example~\ref{ex:two-round-dephasing}).

For $q$ queries, each matching has at most $q$ pairs, so an inner product involves at most $2q$. This agrees with the polynomial method~\cite{bbcmw-polynomials,zhandry-prf,zhandry-collision}, including for bidirectional queries~\cite{bhaumik-huang-lifting}. Related Fourier arguments yield security bounds for sums of permutations~\cite{choi-xop,bhaumik-sop}. Two permutation distributions are perfectly indistinguishable with $q$ quantum queries precisely when they agree on all matchings of at most $2q$ pairs, with or without decryption (Corollary~\ref{cor:perfect-indistinguishability}). This specializes the results of Meyer and Pommersheim~\cite{meyer-pommersheim} and Harrow and Rosenbaum~\cite{harrow-rosenbaum}.

When the probabilities differ, as they do for Feistel, the advantage depends on how much weight a strategy can assign to the discrepancies. Vaudenay's adaptive norms~\cite{vaudenay-adaptive-norm,vaudenay-decorrelation} already give the optimal classical value. Quantum query algorithms have descriptions through Gram matrices~\cite{bss} and completely bounded forms~\cite{abp-cb-polynomials}. For general interactions, the theory of quantum strategies and combs~\cite{gutoski-watrous,chiribella-combs} provides a description on ordered registers, and Gutoski~\cite{gutoski-strategies} gives a semidefinite program (SDP) for strategy distance with strong duality.

For a permutation oracle the same matching may arise from many ordered histories. The task is to express the restrictions on the strategy directly in terms of matchings while preserving its freedom to use the order of the replies.

\subsection{Contribution}\label{sec:contributions}

The same joint probabilities characterize optimal adaptive strategies and let us prove security one query at a time. We obtain five results.

\begin{enumerate}
\item We use matchings to connect the theory of quantum strategies and testers with Vaudenay's adaptive norms. This gives a linear program (LP) for the optimal classical advantage and an SDP for its quantum counterpart (Theorem~\ref{thm:query-geometry}). In both primal programs the cipher determines the objective and the query model determines the constraints. Passing from ordered histories to matchings preserves every decision probability of the strategy (Section~\ref{sec:quantum-testers}).

Let $\mu$ be the cipher distribution and $\cD$ the allowed query directions. Each row gives the optimal advantage against a uniform permutation with at most $q$ queries.
\[
 \renewcommand{\arraystretch}{1.25}
 \begin{array}{@{}ccccc@{}}
  \text{Primal SDP} & = & \Adv_{\cD}^{\mathrm q}(\mu,q) & = & \text{Dual SDP} \\[-2pt]
  \scriptstyle\text{quantum testers~\cite{gutoski-watrous,chiribella-combs}} & &
  \scriptstyle\text{at most $2q$ pairs} & &
  \scriptstyle\text{reply partial trace~\cite{gutoski-strategies}} \\[4pt]
  \Big\Downarrow\rlap{$\;\substack{\text{dephase queries}\\\text{\cite[Lemma~4]{dunjko-classical}}}$} & & & &
  \llap{$\substack{\text{take diagonals}\\\text{Proposition~\ref{prop:sdp-to-lp-collapse}}}\;$}\Big\Downarrow \\[6pt]
  \text{Primal LP} & = & \Adv_{\cD}^{\mathrm{cl}}(\mu,q) & = & \text{Dual LP} \\[-2pt]
  \scriptstyle\text{query flow (Section~\ref{sec:cl-q1-lp})} & &
  \scriptstyle\text{at most $q$ pairs} & &
  \scriptstyle\text{Vaudenay's recursion~\cite{vaudenay-decorrelation}}
 \end{array}
\]
The primal maximizes advantage over strategies. Any feasible solution of the dual gives an upper bound, so a strategy that attains this bound is optimal. We prove that such a pair always exists.

In their study of learning agents, Dunjko, Taylor and Briegel enforce classical communication by measuring the interface before and after each interaction. The left arrow applies the same idea to a permutation oracle. Measuring its query registers in the computational basis restricts the strategies to diagonal testers. Their weights describe the flow of classical queries through the matchings.

The right arrow connects the partial trace over the reply register in Gutoski's dual to Vaudenay's adaptive recursion. In matching coordinates, the diagonals of any feasible quantum dual solution give a classical solution with the same bound. Averaging the quantum inequalities over all parities of the reply cancels the cross terms between distinct replies, leaving the sum in Vaudenay's recursion. At a fresh query the unused replies are equally likely under a uniform permutation, so normalizing by its matching probabilities turns this sum into an average.

\item We prove that \emph{the Wu--Bao measurement is optimal for one quantum query} under both CPA and CCA when the cipher distribution is invariant under arbitrary, independent XOR shifts of its inputs and outputs (Theorem~\ref{thm:one-walsh}). A suitable fixed choice of parity and direction attains the optimum. Even under CCA, a coherent choice between encryption and decryption gives no further advantage.

The same pair probabilities govern one quantum query and two classical queries. Classically, one can fix an input difference and observe the output difference~\cite{liu-tessaro-vaikuntanathan,beyne-leander-schutt}. The relation between differences and squared correlations~\cite{daemen-correlations} suggests a quantum counterpart. Building on Hosoyamada~\cite{hosoyamada-cea}, Wu and Bao~\cite{wu-bao} fix an output parity and sample an input parity according to its squared correlation with that output parity.

As in oracle identification~\cite{zhandry-qoc,copeland-pommersheim}, symmetry lets us prove optimality. The shift invariance yields matching dual bounds for Wu and Bao's reduced correlation measurement~\cite{wu-bao} and for a fixed pair of classical queries. In particular, adapting the second classical query to the first reply cannot improve the advantage.

\item We show that several classical proof methods and quantum query recording address the same two requirements of the dual. A comparison must bound the final decision under both laws, and the bound must propagate backwards through every permitted query. Changing the cipher on a fixed domain changes only the terminal conditions. Allowing decryption adds an inequality for each inverse query.

Classically, each bound must cover the average over replies under the uniform permutation, recovering Vaudenay's recursion~\cite{vaudenay-adaptive-norm,vaudenay-decorrelation}. Patarin's H-coefficient method~\cite{Pat91,Pat08,NPV17} bounds the relative shortfall in final transcript probabilities uniformly on good transcripts. Retaining its dependence on the transcript leads to the expectation method~\cite{hoang-tessaro-expectation}. Averaging the shortfall itself under the ideal distribution gives total variation distance~\cite{jha-nandi-h}. The probability of a bad transcript can in turn be bounded by considering the first bad reply~\cite{maurer-systems,MPR07,BR06}. Another approach compares the conditional reply distributions at each step~\cite{dai-hoang-tessaro-chi2} (Section~\ref{sec:classical-bounds}).

For quantum queries the inequality must hold on superpositions of matchings. Recording techniques~\cite{zhandry-record,carolan} retain information about queries without measuring them, with links to the adversary method~\cite{jeffery-zur-compressed} and applications to key-alternating ciphers~\cite{alagic-2em}. Building on comparisons of queries before and after encoding~\cite{carolan-majenz-compressed}, we encode a common reference state separately in the two experiments. If one update approximates a query in both encodings, the two errors yield a dual bound for the entire interaction (Theorem~\ref{thm:common-walk}).

Composition illustrates how much information a proof needs to retain. For two independent permutations, we recover the classical CCA bound of Maurer, Pietrzak and Renner~\cite{MPR07} by the H-coefficient method~\cite{patarin-composition}. It adds the nonadaptive forward advantage for the first permutation and the nonadaptive inverse advantage for the second. In the quantum setting, a single query to the composition can give more advantage than the sum of the two optimal one-sided advantages (Proposition~\ref{prop:composition-separation}).

\item We prove a \emph{quantum lifting theorem for XOR-linear networks}. A \emph{period} is one pass through a fixed wiring $W$ of $L$ stages on $d\ge2$ words of $n$ bits. Each stage reads XORs of words and XORs a function of them into the state, preserving the values read. The functions are independent and uniform across stages and periods, and fixed across queries.

If some fixed number of periods gives classical CPA security, then \emph{$2\min\{d,L\}$ periods suffice for quantum CCA security}, with advantage $O_W(q^{3/2}/2^{n/2})$ for $q$ adaptive queries (Theorem~\ref{thm:universal-periods} and Corollary~\ref{cor:eventual}).

Write the XOR of two states as $n$ columns in $\F^d$. If every stage keeps them in a fixed subspace $0<U<\F^d$ whenever all start in $U$, classical security fails. We prove that excluding such subspaces suffices for the quantum bound.

Two Feistel rounds form a period ($d=L=2$), so the lift gives eight rounds.

\item For balanced Feistel with independent uniform round functions, we prove that \emph{four rounds suffice under quantum CPA and five under quantum CCA}. At these and all larger round counts, the advantage with $q$ adaptive queries on $2n$-bit blocks is at most $24q^{3/2}/2^{n/2}$ (Theorem~\ref{thm:balanced-feistel-flagship}). The CCA bound allows a coherent choice of direction. At seven rounds it improves Carolan's lower bound~\cite{carolan} on the queries required for constant advantage from $\Omega(2^{n/6})$ to $\Omega(2^{n/3})$. The earlier three-round CPA~\cite{kuwakado-morii,kllnp-simon,santoli-schaffner} and four-round CCA~\cite{ito-feistel} results establish necessity for polynomially many queries (Corollary~\ref{cor:feistel-rounds}).

To apply Theorem~\ref{thm:common-walk}, we separate the outer rounds from a three-round core. Naor and Reingold~\cite{NR99} made a related distinction with two inner rounds. Here we add one round before the core and, for CCA, another after it. Replacing the outer rounds by independent uniform permutations gives the ideal experiment, using the masked Feistel representation~\cite{carolan,huang-feistel-tools} under CCA.

Once the outer permutations are fixed, each pair specifies the endpoints of a path through the three inner rounds. Several groupings of the same round table entries can give different paths. We average over the groupings allowed at each coordinate of the encoding. Answering a query singles out a path and restricts this average. To handle adaptive queries beyond the joint setting of Bhaumik et al.~\cite{bhaumik-bad-norms}, we bound the change uniformly over superpositions. The dual turns this estimate into the security bound. To make the selected path readable, we insert its entries into the round tables. This insertion preserves each possible reply separately. We can therefore add independent rounds by relabeling query points and replies without increasing the query budget (Corollary~\ref{cor:opening-composition}).
\end{enumerate}

Sections~\ref{sec:framework}--\ref{sec:comparison} develop the geometric approach. We apply it to XOR-linear networks in Sections~\ref{sec:stationary-networks}--\ref{sec:period-search} and to balanced Feistel in Sections~\ref{sec:feistel-primal}--\ref{sec:feistel-sum}.

\part{The Geometric Approach}
\section{Preliminaries}\label{sec:framework}\label{sec:notation}

We use one experiment throughout. The distinguisher receives access to a sampled permutation and must decide which of two laws produced it. We vary the allowed direction of a query and whether the query can be made in superposition.

\paragraph{Notations}
Let $X$ be a nontrivial finite vector space over $\F$ with fixed coordinates. We sample one permutation $P$ of $X$ and use it for every query. In the real experiment $P$ has a specified law $\mu$ on $\Sym(X)$, the set of permutations of $X$. In the ideal experiment it has law $*=\Unif(\Sym(X))$. We write $\law(P)$ for the distribution of $P$ and $+$ for XOR. We use $X^\circ=X\setminus\{0\}$, $[k]=\{1,\ldots,k\}$ and $[t]_+=\max\{t,0\}$.
\subsection{Security Notion}\label{sec:model}\label{sec:shear-hybrid-sec}

Write $P_+=P$ and $P_-=P^{-1}$. Chosen-plaintext access (CPA) allows only the forward direction $\cD=\{+\}$. Chosen-ciphertext access (CCA) allows both directions $\cD=\{+,-\}$. In either case the distinguisher may make at most $q$ adaptive queries in total, where $q$ is a nonnegative integer. Its computation is unrestricted.

\paragraph{Classical queries (Q1).}
A classical query specifies $(b,x)\in\cD\times X$ and returns $P_b(x)$. We allow arbitrary probabilities for each private choice. Quantum computation between classical queries (Q1)~\cite{bdfz-qrom,kllnp-simon,kllnp-diff} then leaves the optimal advantage unchanged. An unrestricted classical distinguisher can keep a description of the private state and use the same probabilities for the next query or the final decision.

\paragraph{Quantum queries (Q2).}
For a finite set $D$, the space $\C^D$ has orthonormal basis $\{|x\rangle:x\in D\}$. A pure state is a unit vector $|v\rangle$. We write $\langle v|=|v\rangle^*$ for its adjoint and $|x,y\rangle=|x\rangle\otimes|y\rangle$. We use $\|\,\cdot\,\|$ for the Euclidean norm and its induced operator norm. A linear map of norm at most one is a contraction. For Hermitian matrices $A,B$, write $A\succeq B$ if $A-B$ is positive semidefinite.

A distinguisher has superposition access to the unitary oracle
\begin{equation}\label{eq:oracle}
 O_P|b,x,z\rangle=|b,x,z+P_b(x)\rangle,
 \qquad b\in\cD,\quad x,z\in X.
\end{equation}
Under CCA, the direction $b$ may also be in superposition. Write $O_{P,b}$ for the restriction to a fixed direction.

A quantum distinguisher alternates calls to $O_P$ with oracle-independent unitaries $U_0,\ldots,U_q$ on the query registers and an arbitrary finite workspace. It makes a binary measurement on the state
\[
 |\psi_q(P)\rangle
 =U_qO_PU_{q-1}\cdots U_1O_PU_0|0\rangle,
\]
where $O_P$ acts trivially on the workspace and $q=0$ gives $U_0|0\rangle$. Auxiliary registers can store the outcomes of intermediate measurements until the end. A branch that stops early can pad its execution with calls at any fixed input using a uniform superposition in the answer register, which is invariant under every XOR update.

A binary measurement consists of two operators $E_0,E_1\succeq0$ with $E_0+E_1=\Id$. On a state $|\psi\rangle$ the probability of outcome $o\in\{0,1\}$ is $\langle\psi|E_o|\psi\rangle$. For a projection $E_o=|v\rangle\langle v|$ this is $|\langle v|\psi\rangle|^2$. If $P$ has law $\lambda$, the density matrix and the resulting outcome probabilities are
\begin{equation}\label{eq:measurement-law}
 \rho_\lambda=\mathbb E_{P\sim\lambda}|\psi_q(P)\rangle\langle\psi_q(P)|,
 \qquad \Pr_\lambda[o]=\Tr(E_o\rho_\lambda).
\end{equation}

\begin{definition}[Distinguishing advantage]\label{def:three-models}
Let $\mu,\nu$ be distributions on $\Sym(X)$ and $p_{\mathcal A}(P)$ the probability that $\mathcal A$ outputs one given access to $P$. For $\mathrm m\in\{\mathrm{cl},\mathrm q\}$, define
\begin{equation}\label{eq:adv-def}
 \Adv_{\cD}^{\mathrm m}(\mu,\nu;q)
 :=\sup_{\mathcal A}\left|
 \mathbb E_{P\sim\mu}p_{\mathcal A}(P)
 -\mathbb E_{P\sim\nu}p_{\mathcal A}(P)
 \right|,
\end{equation}
where the supremum ranges over classical or quantum distinguishers, respectively, making at most $q$ queries.
\end{definition}

We abbreviate $\Adv_{\cD}^{\mathrm m}(\mu,*;q)$ by $\Adv_{\cD}^{\mathrm m}(\mu,q)$ and use subscripts $+$ and $\pm$ for CPA and CCA. A random permutation in place of a law denotes its distribution. The advantage lies in $[0,1]$, satisfies the triangle inequality and is monotone in the query budget and available directions. Classical queries can be simulated by quantum queries, and even revealing $P$ gives advantage at most the total variation distance. Thus
\[
 \Adv_{\cD}^{\mathrm{cl}}(\mu,\nu;q)
 \le\Adv_{\cD}^{\mathrm q}(\mu,\nu;q)
 \le\TV(\mu,\nu)
 =\frac12\sum_{P\in\Sym(X)}|\mu(P)-\nu(P)|.
\]

\paragraph{Queries in the Walsh Basis}\label{sec:walsh-queries}

In the computational basis the oracle writes its answer into a register. We will need to compare the contributions of different possible answers to a single amplitude. For this purpose we use a basis in which the oracle keeps the query label fixed and multiplies its amplitude by a sign.

A mask $\xi\in X$ selects the character $\chi_\xi(z)=(-1)^{\langle\xi,z\rangle}$, where $\langle\xi,z\rangle=\xi^\top z\in\F$. On any binary vector space with fixed coordinates we use the normalized Walsh transform
\begin{equation}\label{eq:fourier-def}
 \cF_X[\alpha,x]=\frac{\chi_\alpha(x)}{\sqrt{|X|}},\qquad
 |\widehat\alpha\rangle=\cF_X|\alpha\rangle,\qquad
 |+\rangle_X=|\widehat0\rangle.
\end{equation}
Character orthogonality gives $\cF_X^\top=\cF_X^{-1}=\cF_X$. The amplitude of $|z\rangle$ in $|\widehat\xi\rangle$ is $\chi_\xi(z)/\sqrt{|X|}$. Translating $z$ by $P_b(x)$ multiplies every amplitude by the same sign. Thus, for a query label $s=(b,x,\xi)\in\Lambda=\Lambda_{\cD}=\cD\times X\times X$,
\begin{equation}\label{eq:oracle-phase-diag}
 O_P|b,x,\widehat\xi\rangle
 =\chi_s(P)|b,x,\widehat\xi\rangle,
 \qquad \chi_s(P)=\chi_\xi(P_b(x)).
\end{equation}
We write $|s\rangle=|b,x,\widehat\xi\rangle$. The label $s_0=(+,0,0)$ has sign one for every $P$.

\subsection{Query Cost under Composition}

An affine change of output coordinates sends each Walsh character to a signed character. For an arbitrary output permutation, a character can become a general sign function. This distinction accounts for the two query costs below.

\begin{lemma}[Affine invariance and composition]\label{lem:adv-affine}\label{lem:adv-basic}
Let $P\sim\mu$ and $c_{\mathrm{cl}}=1$, $c_{\mathrm q}=2$.
\begin{enumerate}[label=(\roman*)]
\item For public affine bijections $A,B$ on $X$,
\[
 \begin{aligned}
 \Adv_\pm^{\mathrm m}(\law(P^{-1}),q)
 &=\Adv_\pm^{\mathrm m}(\mu,q),\\
 \Adv_{\cD}^{\mathrm m}(\law(B\circ P\circ A),q)
 &=\Adv_{\cD}^{\mathrm m}(\mu,q).
 \end{aligned}
\]
\item For a pair of permutations $(R,S)$ independent of $P$,
\[
 \begin{aligned}
 \Adv_{\cD}^{\mathrm m}(\law(S\circ P\circ R),q)
 &\le\Adv_{\cD}^{\mathrm m}(\mu,c_{\mathrm m}q),\\
 \Adv_+^{\mathrm m}(\law(P\circ R),q)
 &\le\Adv_+^{\mathrm m}(\mu,q).
 \end{aligned}
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Inversion interchanges the two direction labels. Fix $R,S$ and put $P'=S\circ P\circ R$. For $b=+,-$ write $P'_b=T_b\circ P_b\circ A_b$, where
\[
 (A_+,T_+)=(R,S),\qquad (A_-,T_-)=(S^{-1},R^{-1}).
\]
If $T_b(y)=L_b y+t_b$ is affine, its answer phase factors as
\[
 \chi_\xi(P'_b(x))=\chi_\xi(t_b)\,\chi_{L_b^\top\xi}(P_b(A_b(x))).
\]
Thus the oracle in~\eqref{eq:oracle-phase-diag} is a known diagonal sign times the original oracle conjugated by the basis permutation $(b,x,\xi)\mapsto(b,A_b(x),L_b^\top\xi)$. The conjugation preserves superpositions of directions. Classically the corresponding relabeling reads $P_b(A_b(x))$ and applies $T_b$. For public affine $R,S$ the inverse changes give equality.

For arbitrary $R,S$ the classical relabeling still uses one call. In the quantum case append a zero register and let $C_P$ add $P_b(A_b(x))$ to it. This takes one call by conjugating the input by $A_b$. The diagonal unitary $D$ multiplies a basis state with auxiliary word $y$ by $\chi_\xi(T_b(y))$. On the subspace with auxiliary word zero,
\[
 C_P^* D C_P\, |b,x,\widehat\xi,0\rangle
   =\chi_\xi(P'_b(x))\,|b,x,\widehat\xi,0\rangle .
\]
This implements the query with two calls and returns the auxiliary word to zero. Under forward access with $S=\Id$, the output map is already affine. Finally, a uniform $P$ stays uniform for every fixed choice of $R,S$. Averaging the resulting bounds over their joint law proves (ii).
\end{proof}

\subsection{Balanced Feistel}\label{sec:running-feistel}

For $n\ge1$ let $V=\F^n$ be the space of $n$-bit words and put $V^\circ=V\setminus\{0\}$. A balanced Feistel permutation acts on $X=V^2$, the set of $2^{2n}$ blocks of two words each.{} For a network on $d\ge2$ words we use $X=V^d$, of size $2^{dn}$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    x=1cm,y=-1cm,
    >=stealth,thick,
    func/.style={draw,minimum width=9mm,minimum height=6mm},
    xor/.style={inner sep=0pt,font=\large},
    bridge/.style={preaction={draw=white,line width=3pt,-}}
]

\foreach \dx/\readx/\writex/\panel in {
    0/0/3/{Balanced Feistel},
    5/3/0/{Stationary form}
}{
\begin{scope}[xshift=\dx cm]

    \node (x)  at (0,0)   {$x$};
    \node (y)  at (3,0)   {$y$};
    \node (xo) at (0,4.2) {$x'$};
    \node (yo) at (3,4.2) {$y'$};

    \node[func] (f1) at (1.5,0.8) {$f_1$};
    \node[func] (f2) at (1.5,2.5) {$f_2$};

    \node[xor] (a1) at (3,0.8)       {$\oplus$};
    \node[xor] (a2) at (\writex,2.5) {$\oplus$};

    \draw[->] (x) -- (0,1.2) -- (\writex,2.1) -- (a2);
    \draw[->] (a2) -- (\writex,2.9) -- (0,3.8) -- (xo);

    \draw[->] (y) -- (a1);
    \draw[->,bridge] (a1) -- (3,1.2) -- (\readx,2.1)
                     -- (\readx,2.9) -- (3,3.8) -- (yo);

    \fill (0,0.8) circle (1.5pt);
    \draw[->] (0,0.8) -- (f1);
    \draw[->] (f1) -- (a1);

    \fill (\readx,2.5) circle (1.5pt);
    \draw[->] (\readx,2.5) -- (f2);
    \draw[->] (f2) -- (a2);

    \node[font=\small] at (1.5,4.9) {\panel};

\end{scope}
}

\node at (4,2.1) {$\equiv$};

\end{tikzpicture}
\caption{Two balanced Feistel rounds in the original and stationary coordinates. Both compute $(x',y')=(x+f_2(u),u)$, where $u=y+f_1(x)$.}
\label{fig:feistel-stationary}
\end{figure}

\begin{example}[Balanced Feistel]\label{ex:balanced-example}
A balanced Feistel round maps $(x,y)$ to $(y+f_t(x),x)$. Moving the swaps to the output, as in Figure~\ref{fig:feistel-stationary}, gives alternating updates
\[
 \sR_f(a,u)=(a,u+f(a)),\qquad
 \sL_g(a,u)=(a+g(u),u).
\]

Thus $(\sR,\sL)$ first applies $\sR_{f_1}$ and then $\sL_{f_2}$, where $f_1,f_2\colon V\to V$ are independent uniform functions. Each table is sampled once and used for every query. The final swap for an odd number of rounds is a public linear map and has no effect on the advantage by Lemma~\ref{lem:adv-affine}. We use the alternating updates throughout.

Write $P=\sL_{f_2}\circ\sR_{f_1}$ and $u=y+f_1(x)$. For $a\in V^\circ$ the two evaluations use the same entry of the first table,
\[
 \begin{aligned}
 P(x,y)&=(x+f_2(u),u),\\
 P(x,y+a)&=(x+f_2(u+a),u+a).
 \end{aligned}
\]
The word $u$ is uniform, and for every $u$ the word $x+f_2(u)$ is uniform. A single classical reply therefore has the ideal distribution. In the pair of replies the second words always differ by $a$.
\end{example}

The dependence in Example~\ref{ex:balanced-example} is lost if we average each reply separately. To retain it, we let the same permutation act on both inputs before we average.

\section{The Geometry of Random Permutations}\label{sec:transitions}\label{sec:pushforward}

Averaging the action of a single round on a single input can lose information about the dependence between replies. To keep that information we let one sampled permutation act on a tuple. This combines the operator description of Beyne~\cite{beyne-linear,beyne-rijmen,beyne-thesis} with the distribution matrices of Vaudenay~\cite{vaudenay-adaptive-norm,vaudenay-decorrelation}.

\subsection{Composition of Tuple Matrices}\label{sec:tuple-probabilities}

A function $F\colon X\to Y$ sends a point mass at $x$ to a point mass at $F(x)$. Its \emph{pushforward matrix} has input columns and output rows,
\begin{equation}\label{eq:pushforward-def}
 \sT_F|x\rangle=|F(x)\rangle,\qquad
 \sT_F[y,x]=\mathbf1_{\{F(x)=y\}}.
\end{equation}
Thus function composition becomes matrix multiplication,
\[
 \sT_{G\circ F}=\sT_G\sT_F.
\]
For a permutation $P$, the matrix $\sT_P$ is orthogonal and $\sT_{P^{-1}}=\sT_P^\top$.

Let $P\sim\mu$ and let $X^h_{\ne}$ denote the ordered tuples of $h$ distinct elements of $X$. Applying the same permutation to all $h$ inputs and averaging over $P$ gives the \emph{tuple matrix}
\begin{equation}\label{eq:tuple-lift}
 K_\mu^{(h)}[\mathbf y,\mathbf x]
 =\mathbb E_{P\sim\mu}\prod_{i=1}^h\sT_P[y_i,x_i]
 =\Pr_{P\sim\mu}[P(x_i)=y_i\text{ for all }i\in[h]],
\end{equation}
where $\mathbf x,\mathbf y\in X^h_{\ne}$. Equivalently, $K_\mu^{(h)}$ is the restriction of $\mathbb E_{P\sim\mu}[\sT_P^{\otimes h}]$ to distinct tuples. We transpose Vaudenay's convention so that inputs index columns, and restrict to tuples of distinct points. Column $\mathbf x$ gives the law of $P(\mathbf x)$, and row $\mathbf y$ gives that of $P^{-1}(\mathbf y)$. The number of tuples is the falling factorial $(|X|)_h$, where $(a)_h=\prod_{j=0}^{h-1}(a-j)$ and $(a)_0=1$. In particular $K_\mu^{(0)}=1$.

\begin{proposition}[Tuple matrices]\label{prop:tuple-comp}
Let $P\sim\mu$ and let $P_1\sim\mu_1$ and $P_2\sim\mu_2$ be independent. Put $\lambda=\law(P_2\circ P_1)$. For $0\le h\le |X|$,
\[
 K_*^{(h)}=\frac{\mathbf1\mathbf1^\top}{(|X|)_h},\qquad
 K_\lambda^{(h)}=K_{\mu_2}^{(h)}K_{\mu_1}^{(h)},\qquad
 K_{\law(P^{-1})}^{(h)}=(K_\mu^{(h)})^\top.
\]
For $h<|X|$, fixing a fresh input and summing over all unused outputs gives
\[
 \sum_{y\notin\{y_1,\ldots,y_h\}}
 K_\mu^{(h+1)}[(\mathbf y,y),(\mathbf x,x)]
 =K_\mu^{(h)}[\mathbf y,\mathbf x].
\]
The same identity holds with inputs and outputs exchanged.
\end{proposition}
\begin{proof}
Fix $\mathbf x,\mathbf y\in X^h_{\ne}$ and write $P(\mathbf x)$ for the tuple obtained by applying $P$ to each coordinate. A permutation with $P(\mathbf x)=\mathbf y$ is determined by a bijection between the two remaining sets of $|X|-h$ points. Hence
\[
 K_*^{(h)}[\mathbf y,\mathbf x]
 =\frac{(|X|-h)!}{|X|!}=\frac1{(|X|)_h}.
\]

For the composition, each outcome determines a unique intermediate tuple $\mathbf z=P_1(\mathbf x)\in X^h_{\ne}$. Partitioning by this tuple gives
\[
 \begin{aligned}
 K_\lambda^{(h)}[\mathbf y,\mathbf x]
 &=\sum_{\mathbf z\in X^h_{\ne}}
     \Pr[P_1(\mathbf x)=\mathbf z,\ P_2(\mathbf z)=\mathbf y]\\
 &=\sum_{\mathbf z\in X^h_{\ne}}
     K_{\mu_2}^{(h)}[\mathbf y,\mathbf z]K_{\mu_1}^{(h)}[\mathbf z,\mathbf x]\\
 &=(K_{\mu_2}^{(h)}K_{\mu_1}^{(h)})[\mathbf y,\mathbf x].
 \end{aligned}
\]
For fixed $\mathbf z$ the two events depend on independent permutations, giving the second equality. The order of the factors follows from our convention that outputs index rows. Inversion gives the transpose because $P^{-1}(\mathbf y)=\mathbf x$ and $P(\mathbf x)=\mathbf y$ are the same event.

For $h<|X|$ fix $x\notin\{x_1,\ldots,x_h\}$. On the event $P(\mathbf x)=\mathbf y$, the value $P(x)$ is a unique unused output. Thus
\[
 \{P(\mathbf x)=\mathbf y\}
 =\bigsqcup_{y\notin\{y_1,\ldots,y_h\}}
    \{P(\mathbf x)=\mathbf y,\ P(x)=y\}.
\]
Taking probabilities gives the marginalization identity. Applying it to $P^{-1}$ and transposing gives the identity for a fresh output.
\end{proof}

\subsection{The Walsh Transform of Difference Probabilities}\label{sec:difference-compression}\label{sec:walsh-correlations}

For the two-round Feistel law $\mu$ of Example~\ref{ex:balanced-example}, $K_\mu^{(1)}=K_*^{(1)}$. The second tuple matrix already differs from the ideal one. For any word $d\in V^\circ$, an input difference $(0,d)$ forces the second word of the output difference to equal $d$. Under a uniform permutation the output difference is uniform over all nonzero pairs of words.

\paragraph{Differences.}
For two inputs, we may retain only their XOR difference and that of their outputs. For block differences $a,b\in X$, the \emph{difference matrix} is
\begin{equation}\label{eq:s-b-def}
 D_\mu[b,a]
 =\Pr_{P\sim\mu,\,x\sim\Unif(X)}[P(x+a)+P(x)=b],
\end{equation}
where $x$ and $P$ are independent. We use the same formula for $a=0$, so $D_\mu[b,0]=\mathbf1_{\{b=0\}}$. For $a,b\ne0$ the definition averages the two-point probabilities,
\[
 D_\mu[b,a]=\frac1{|X|}\sum_{x,y\in X}
 K_\mu^{(2)}[(y,y+b),(x,x+a)].
\]

For $P\sim\mu$ and $\tau_t(x)=x+t$, call $\mu$ \emph{left shift invariant} if $\tau_t\circ P\sim\mu$ for all $t\in X$, and \emph{right shift invariant} if $P\circ\tau_t\sim\mu$ for all $t\in X$. If both hold, the $|X|^2$ summands above are equal. Thus for $a,b\ne0$,
\begin{equation}\label{eq:shift-pair}
 K_\mu^{(2)}[(y,y+b),(x,x+a)]=\frac{D_\mu[b,a]}{|X|}.
\end{equation}
In general, averaging over the base point loses information. Equation~\eqref{eq:shift-pair} shows that the two shift invariances allow us to reconstruct every two-point probability from $D_\mu$. Liu, Tessaro and Vaikuntanathan~\cite{liu-tessaro-vaikuntanathan} and Beyne, Leander and Sch\"utt~\cite{beyne-leander-schutt} use this fixed-pair calculation with independent uniform shifts before and after the permutation. Such whitening preserves any law with both invariances.

\paragraph{Walsh representation.}
The same two-point probabilities enter a calculation with masks. Squaring a correlation introduces a second input, and the product of the two character values depends only on the difference of the corresponding words.
In the Walsh bases of~\eqref{eq:fourier-def}, the pushforward of a map $F\colon X\to Y$ between binary vector spaces has \emph{correlation matrix}
\[
 C^F=\cF_Y\sT_F\cF_X,\qquad
 c_{\beta,\alpha}(F):=C^F[\beta,\alpha]
 =\frac{\sum_{x\in X}\chi_\alpha(x)\chi_\beta(F(x))}
        {\sqrt{|X||Y|}}.
\]
For a random permutation $P\sim\mu$, define the \emph{squared-Walsh matrix}
\[
 S_\mu[\beta,\alpha]=\mathbb E_{P\sim\mu}|c_{\beta,\alpha}(P)|^2.
\]
For a translation $\tau_a$, the character identity $\chi_\alpha(x+a)=\chi_\alpha(x)\chi_\alpha(a)$ gives $\cF_X\sT_{\tau_a}\cF_X|\alpha\rangle=\chi_\alpha(a)|\alpha\rangle$.

Daemen, Govaerts and Vandewalle~\cite{daemen-correlations} established the Walsh relation between differences and squared correlations. The identity survives averaging over $P$. For composition there is a further issue. The tuple product in Proposition~\ref{prop:tuple-comp} sums over an intermediate pair, whereas a product of difference matrices keeps only the intermediate difference. A uniform shift between the factors supplies the missing base point~\cite{beyne-thesis,hu-niu-wang,beyne-leander-schutt}.

\begin{proposition}[Differences and squared correlations]\label{prop:wiener-khinchin}
Both $D_\mu$ and $S_\mu$ are doubly stochastic, and
\begin{equation}\label{eq:wiener-khinchin}
 S_\mu=\cF_XD_\mu\cF_X,\qquad
 D_*=S_*=
 \begin{pmatrix}
 1&0\\
 0&\mathbf1\mathbf1^\top/(|X|-1)
 \end{pmatrix}
\end{equation}
on $\{0\}\sqcup X^\circ$. For independent $P_i\sim\mu_i$ put $\lambda=\law(P_2\circ P_1)$. Suppose $\mu_1$ is left shift invariant, $\mu_2$ is right shift invariant, or either law is invariant under conjugation by translations. Then
\[
 D_\lambda=D_{\mu_2}D_{\mu_1},\qquad
 S_\lambda=S_{\mu_2}S_{\mu_1}.
\]
\end{proposition}
\begin{proof}
Double stochasticity follows from the bijectivity of $a\mapsto P(x+a)+P(x)$ and the orthogonality of $C^P$. Expanding the squared correlation and substituting $x'=x+a$ gives
\[
 \begin{aligned}
 S_\mu[\beta,\alpha]
 &=\frac1{|X|^2}\sum_{x,a}\chi_\alpha(a)
   \mathbb E_\mu\chi_\beta(P(x+a)+P(x))\\
 &=\frac1{|X|}\sum_{a,b}\chi_\alpha(a)\chi_\beta(b)D_\mu[b,a].
 \end{aligned}
\]
For a fixed pair of distinct inputs, Proposition~\ref{prop:tuple-comp} gives a uniform ordered pair of distinct outputs under $*$. Each nonzero difference occurs for $|X|$ such pairs, so $D_*[b,a]=1/(|X|-1)$ for $a,b\ne0$. For $\alpha,\beta\ne0$ the sum of each character over $X^\circ$ is $-1$. The preceding formula therefore gives
\[
 S_*[\beta,\alpha]
 =\frac1{|X|}\left(1+\frac{(-1)(-1)}{|X|-1}\right)
 =\frac1{|X|-1}.
\]
Since $P$ preserves the uniform vector, $C^P|0\rangle=(C^P)^\top|0\rangle=|0\rangle$ in Walsh coordinates. Thus the row and column indexed by zero in $S_*$ agree with those in $D_*$.

Insert an independent uniform translation $\tau_t$ between $P_1$ and $P_2$. If $\mu_1$ is left shift invariant or $\mu_2$ is right shift invariant, this preserves the composition in law. Under conjugation invariance of $\mu_1$, write $\tau_t P_1=(\tau_t P_1\tau_t)\tau_t$. The extra input translation preserves the uniform base point. For $\mu_2$ use $P_2\tau_t=\tau_t(\tau_t P_2\tau_t)$ instead. The extra output translation cancels in the difference.

Fix $a$ and take $x$ uniform and independent of the permutations and the shift. Put $d=P_1(x+a)+P_1(x)$ and $z=P_1(x)+t$. Conditional on $P_1,x$, the point $z$ is uniform and independent of $P_2$. Hence, given any value $c$ of $d$ with positive probability, the output difference $P_2(z+c)+P_2(z)$ has law $D_{\mu_2}[\cdot,c]$. Since the insertion preserves the difference law,
\[
 D_\lambda[b,a]
 =\sum_{c\in X} D_{\mu_2}[b,c]\Pr[d=c]
 =\sum_{c\in X} D_{\mu_2}[b,c]D_{\mu_1}[c,a].
\]
Conjugating this product by $\cF_X$ and using $\cF_X^2=\Id$ gives $S_\lambda=S_{\mu_2}S_{\mu_1}$.
\end{proof}

\paragraph{Measurements of two-point distributions.}
The two matrices in~\eqref{eq:wiener-khinchin} determine each other, but their entries arise from different experiments. Fix $a\ne0$. Two classical forward queries at $x$ and $x+a$, with $x$ uniform and independent of $P$, sample an output difference from column $a$ of $D_\mu$. If $\mu$ is both left and right shift invariant, summing~\eqref{eq:shift-pair} over $y$ gives the same law for every fixed $x$. Inversion exchanges the roles of the input and output differences, so two inverse queries sample a row.

Hosoyamada~\cite{hosoyamada-cea} gives a one-query procedure for sampling pairs of masks. In the reduced correlation measurement of Wu and Bao~\cite{wu-bao}, one can fix the output mask $\beta\ne0$. A forward query on a uniform superposition of inputs, followed by a Walsh transform, samples row $\beta$ of $S_\mu$. An inverse query with fixed mask $\alpha$ samples column $\alpha$. Indeed, by~\eqref{eq:oracle-phase-diag} and $C^{P^{-1}}=(C^P)^\top$,
\[
 \begin{aligned}
 (\cF_X\otimes\Id)O_{P,+}|+,\widehat\beta\rangle
 &=\sum_\alpha c_{\beta,\alpha}(P)|\alpha,\widehat\beta\rangle,\\
 (\cF_X\otimes\Id)O_{P,-}|+,\widehat\alpha\rangle
 &=\sum_\beta c_{\beta,\alpha}(P)|\beta,\widehat\alpha\rangle.
 \end{aligned}
\]

These calculations give attainable distributions. To establish optimality we must also account for the dependence of a second classical query on the first reply and, under quantum CCA, for a coherent choice of direction. Both freedoms concern the strategy. We separate them from the probabilities supplied by the cipher in Section~\ref{sec:primal-dual} and return to the two measurements in Theorem~\ref{thm:one-walsh}.

\section{The Geometry of Adaptive Queries}\label{sec:primal-dual}

A fixed tuple of inputs selects a column of the tuple matrix. An adaptive algorithm can select each new input using earlier replies. It can even obtain the same information in different directions. After learning $P(x)=y$, for example, it can learn the pair $(x',y')$ by asking for $P(x')$ or, under CCA, for $P^{-1}(y')$. Both observations impose the same constraint $P(x')=y'$ on the sampled permutation.

For the cipher, both histories give the same event. Its probability can be computed once, without specifying the order of the queries or the rule for choosing them. For the strategy, the two histories can lead to different decisions. We therefore index the cipher probabilities by sets of pairs and let the algorithm retain the order in its private memory.

\subsection{Query Operators on Partial Permutations}\label{sec:adv-op}\label{sec:extension}

A \emph{partial permutation}, or \emph{matching}, is a set $I\subseteq X\times X$ of pairs with distinct first coordinates and distinct second coordinates. Write $I\subseteq P$ if $P(x)=y$ for every $(x,y)\in I$. For a law $\lambda$, put
\[
 K_\lambda(I)=\Pr_{P\sim\lambda}[I\subseteq P].
\]
By~\eqref{eq:tuple-lift} this is the entry of $K_\lambda^{(|I|)}$ obtained by listing the pairs in any order. In particular $K_\lambda(\varnothing)=1$ and $K_*(I)=1/(|X|)_{|I|}$. A set containing conflicting pairs has probability zero.

For a fixed $P$, a classical branch requiring $I$ contributes only if $I\subseteq P$. Two quantum contributions indexed by $I$ and $J$ can enter the same squared amplitude. Their cross term contains the product of the two indicators, which is the indicator of $I\cup J\subseteq P$. This suggests arranging all the probabilities in one matrix.

\begin{definition}[Moment matrix]\label{def:matching-moments}
Let $\cM_{\le i}$ consist of the matchings of size at most $i$. The space $W_i=\C^{\cM_{\le i}}$ has orthonormal basis $e_I$ indexed by these matchings. Define the evaluation vector and moment matrix by
\begin{equation}\label{eq:query-gram}
 v_i(P)[I]=\mathbf1_{\{I\subseteq P\}},\qquad
 H_{\lambda,i}=\mathbb E_{P\sim\lambda}v_i(P)v_i(P)^* .
\end{equation}
\end{definition}

The vector $v_I$ in the introduction fixes a matching and has one coordinate $v_I[P]=\sqrt{\lambda(P)}\,\mathbf1_{\{I\subseteq P\}}$ per permutation. The evaluation vector $v_i(P)$ fixes the permutation and lists the indicators for all matchings in $\cM_{\le i}$. Averaging the outer products in~\eqref{eq:query-gram} thus gives the Gram matrix of the first family of vectors. In particular $H_{\lambda,i}$ is positive semidefinite and
\begin{equation}\label{eq:matching-union}
 H_{\lambda,i}[I,J]=\langle v_I,v_J\rangle=K_\lambda(I\cup J).
\end{equation}
The diagonal uses at most $i$ pairs. The whole matrix uses at most $2i$, and every matching of size at most $2i$ is such a union. At $i=1$ two singleton matchings give a two-point probability if both endpoints differ, zero if just one endpoint agrees, and a one-point probability if the pairs coincide.

In Example~\ref{ex:balanced-example}, let $x,y,a,v,v',w\in V$ with $a\ne0$ and $v\ne v'$. Consider
\begin{equation}\label{eq:feistel-singletons}
 I=\{((x,y),(v,w))\},\qquad J=\{((x,y+a),(v',w))\}.
\end{equation}
Each constraint has the ideal probability. Together they require the same second output word for two inputs whose second words differ by $a$. The off-diagonal entry therefore vanishes for two-round Feistel and is positive for the uniform permutation.

A vector $f\in W_i$ represents the function $P\mapsto v_i(P)^*f$. Its mean squared modulus under $\lambda$ is $f^*H_{\lambda,i}f$. We keep the basis vectors separate even when the functions they represent are linearly dependent. For instance, $e_\varnothing$ and $\sum_y e_{\{(x,y)\}}$ both represent the constant one.

A call has two descriptions. In the computational basis a reply adds a pair to the constraints. In the Walsh basis the call multiplies the amplitude by a sign. We combine these descriptions by summing the extensions with the signs of their possible replies.

\begin{definition}[Query extension]\label{def:query-extension}
Write $I+(x,y)_b$ for the union of $I$ with $(x,y)$ if $b=+$ and with $(y,x)$ if $b=-$. Repeating a pair leaves $I$ unchanged. Set $e_J=0$ for a conflicting set $J$. For $0\le i<q$ and $s=(p,\xi)$ with $p=(b,x)\in\cD\times X$ and $\xi\in X$, define the linear map
\begin{equation}\label{eq:matching-query}
 L_s\colon W_i\longrightarrow W_{i+1},\qquad
 L_s e_I=\sum_{y\in X}\chi_\xi(y)e_{I+(x,y)_b}.
\end{equation}
Here $\chi_\xi(y)=(-1)^{\langle\xi,y\rangle}$ as in Section~\ref{sec:walsh-queries}. Allow also an idle label $\bot$ with $L_\bot e_I=e_I$ and $\chi_\bot(P)=1$. Write $\Lambda_\bot=\Lambda\cup\{\bot\}$.
\end{definition}

Fix $P$. If $I\subseteq P$, only the term $y=P_b(x)$ survives evaluation. If $I\not\subseteq P$, none does. Thus
\begin{equation}\label{eq:evaluated-extension}
 L_s^*v_{i+1}(P)=\chi_s(P)v_i(P),\qquad
 L_s^*H_{\lambda,i+1}L_s=H_{\lambda,i}.
\end{equation}
The first identity realizes the phase oracle after evaluation. Averaging its outer product gives the second. The idle map keeps $e_I$ unchanged, whereas the zero-mask query $s_0$ sums the consistent extensions. Both give the same value after evaluation. To implement idle coherently, keep a private bit distinguishing it from ordinary labels and use $s_0$ on that branch.

\subsection{Duality for Adaptive Distinguishing}\label{sec:q2-sdp-sec}

At step $i$, give matching $I$ a classical weight $Z_i[I,I]$. For fixed $P$ the probability of reaching $I$ is $\mathbf1_{\{I\subseteq P\}}Z_i[I,I]$. A quantum algorithm can contribute a workspace vector for each $I$. Its matrix $Z_i$ records the inner products of those vectors. In either description we can ask how much of $Z_i$ goes to each possible next call.

For a matrix $Z$ let $\Pi_{\mathrm{cl}} Z$ retain its diagonal and set all other entries to zero. Let $\Pi_{\mathrm q} Z=Z$. We work with positive semidefinite matrices, required to be diagonal in the classical model. For diagonal matrices the order $\succeq$ is the entrywise order on the diagonal.

A strategy distributes its matrix among calls and propagates it forward with the maps $L_s$. An upper bound runs the same calculation backwards. We call the matrices that bound both decisions and every preceding call a \emph{comparison}.

\begin{definition}[Strategy and comparison matrices]\label{def:query-matrices}
A strategy starts at $Z_0=1$ on $W_0$. For each $i<q$ it splits $Z_i$ among the allowed actions and forms the next matrix by
\begin{equation}\label{eq:query-strategy}
 Z_i=\sum_{s\in\Lambda_\bot}Z_{i,s},\qquad
 Z_{i+1}=\sum_{s\in\Lambda_\bot}\Pi_{\mathrm m}(L_s Z_{i,s} L_s^*).
\end{equation}
The last split $Z_q=Z^{(1)}+Z^{(0)}$ gives the two decisions. Every summand is positive semidefinite and is diagonal for $\mathrm m=\mathrm{cl}$. Outcome one guesses $\mu$ and outcome zero guesses $\nu$.

A comparison consists of matrices $M_i$ on $W_i$ in the same class such that
\begin{equation}\label{eq:query-comparison}
 \begin{aligned}
 M_q&\succeq\Pi_{\mathrm m} H_{\mu,q},\qquad M_q\succeq\Pi_{\mathrm m} H_{\nu,q},\\
 M_i&\succeq\Pi_{\mathrm m}(L_s^*M_{i+1}L_s)
       &&(0\le i<q,\ s\in\Lambda_\bot).
 \end{aligned}
\end{equation}
\end{definition}

Changing the cipher changes only the moment matrices in the terminal conditions. Allowing decryption adds query labels to the strategy and one inequality per additional label to the comparison. In the quantum case the latter inequality reads
\[
 (L_s f)^* M_{i+1}(L_s f)\le f^*M_i f
 \qquad\text{for every }f\in W_i\text{ and every }s .
\]
In the classical case we check each matching separately and sum over the possible replies. To see the difference, take the diagonal comparison $M_{i+1}$ and apply the classical inequality at $e_I$. Each distinct consistent extension contributes its diagonal entry once, since each Walsh sign has squared modulus one. In the quantum inequality the cross terms between extensions remain.

The sum of the two correct-decision probabilities is $1+\Pr_\mu[1]-\Pr_\nu[1]$. Subtracting one gives the objective below.

\begin{theorem}[Optimal adaptive advantage]\label{thm:query-geometry}
For either query model the following primal and dual programs attain the optimal advantage. The constraints on $Z$ and $M$ are those of Definition~\ref{def:query-matrices}.
\begin{align}
 \Adv_{\cD}^{\mathrm m}(\mu,\nu;q)
 &=\max_Z\left(\sum_{o=0}^1\Tr(H_{\lambda_o,q}Z^{(o)})-1\right)
       \label{eq:primal-sdp}\\
 &=\min_M (M_0-1),\qquad (\lambda_1,\lambda_0)=(\mu,\nu).
       \label{eq:dual-sdp}
\end{align}
The quantum programs are semidefinite programs (SDPs). In the classical linear programs (LPs), all variables are diagonal. The primal update retains the diagonal of each $L_sZ_{i,s}L_s^*$, and the dual compares only the diagonal entries in the terminal and query inequalities.
\end{theorem}
\begin{proof}
We show that one strategy describes the decision probabilities of an algorithm simultaneously for all permutations $P$, and conversely. The correspondence is
\begin{equation}\label{eq:evaluated-decision}
 \Pr[o\mid P]=v_q(P)^* Z^{(o)}v_q(P),\qquad o\in\{0,1\}.
\end{equation}
At every step $v_i(P)^* Z_i v_i(P)=1$, even though $\Tr Z_i$ can exceed one.

\emph{Classical queries.}
Write $z_i(I)=Z_i[I,I]$ and use the same convention for each split. Suppose the probability at $I$ for fixed $P$ is $\mathbf1_{\{I\subseteq P\}}z_i(I)$, as it is at $i=0$. When $z_i(I)>0$, choose action $s$ with probability $z_{i,s}(I)/z_i(I)$. For $s=(b,x,\xi)$ query $(b,x)$ and add the pair given by the reply. The mask is immaterial. On the diagonal, $L_s e_I e_I^*L_s^*$ contributes one to each consistent extension, since different answers give different extensions and the sign squares to one. Precisely one of these extensions lies in $P$. An idle action keeps $I$. Choices at zero-weight coordinates are immaterial. Summing the incoming contributions gives $\mathbf1_{\{J\subseteq P\}}z_{i+1}(J)$ at $J$, which proves the induction. The last split gives~\eqref{eq:evaluated-decision} by the same choice of probabilities.

Conversely, let an algorithm keep arbitrary private memory. Carry a nonnegative weight at each $(I,w)$, where $w$ is the memory state, initially of total weight one at the empty matching. Split this weight by the algorithm's action probabilities. For each possible reply, place the resulting weight at the corresponding consistent extension and update $w$ according to that reply. At fixed $P$, keeping only the matchings contained in $P$ implements the algorithm, by the unique reply property above. Summing over $w$ gives~\eqref{eq:query-strategy} and the decision split. Equivalently, one may first fix the private coins and then average the resulting matrices.

\emph{Quantum queries.}
Write $Z_i=A_i^*A_i$ with $A_i$ mapping $W_i$ to the workspace. The physical state for $P$ will be $A_i v_i(P)$. Start with $A_0 e_\varnothing$ equal to a fixed unit vector. Given a split $Z_{i,s}=A_{i,s}^* A_{i,s}$, the map
\[
 A_i f\longmapsto\sum_{s\in\Lambda_\bot}|s\rangle A_{i,s}f
\]
is well defined and isometric on the image of $A_i$. Indeed, the squared norm on each side is $f^* Z_i f$. All split factors can take values in $W_q$ by padding with zeros. In $\C^{\Lambda_\bot}\otimes W_q$ we can extend each isometry to a unitary by completing orthonormal bases. On $f=v_i(P)$ the oracle now gives
\[
 \sum_s|s\rangle\chi_s(P) A_{i,s}v_i(P)
 =\sum_s|s\rangle A_{i,s}L_s^*v_{i+1}(P)
 =A_{i+1}v_{i+1}(P).
\]
This defines $A_{i+1}=\sum_s|s\rangle\otimes A_{i,s}L_s^*$. Orthogonality of the label register gives $A_{i+1}^*A_{i+1}=Z_{i+1}$ in~\eqref{eq:query-strategy}. The register remains coherent, including the direction under CCA. Applying the same isometry for the two decision labels and measuring them proves~\eqref{eq:evaluated-decision}.

In the reverse direction, expand the algorithm's unitary before each query in the label basis. Its components on $A_i f$ are $A_{i,s}f$ and preservation of inner products gives the split. The oracle gives $A_{i+1}$ as above. For the final unitary $U_q$ and measurement $E_0,E_1$, take $Z^{(o)}=A_q^* U_q^* E_o U_q A_q$.

\emph{The duality gap.}
Put $\lambda_1=\mu$, $\lambda_0=\nu$ and $\langle A,B\rangle=\Tr(AB)$ for Hermitian matrices. Averaging~\eqref{eq:evaluated-decision} gives the primal value
\[
 p(Z)=\sum_o\langle H_{\lambda_o,q},Z^{(o)}\rangle-1
     =\Pr_\mu[1]-\Pr_\nu[1].
\]
Exchanging the decisions changes its sign. To derive the dual, pair $M_i$ with the equality for $Z_i$ in the primal. Moving $L_s$ to the other side of the trace and using self-adjointness of $\Pi_{\mathrm m}$ gives
\begin{equation}\label{eq:query-gap}
 \begin{aligned}
 M_0-1-p(Z)
 &=\sum_o\langle M_q-\Pi_{\mathrm m}H_{\lambda_o,q},Z^{(o)}\rangle\\
 &\quad+\sum_{i<q}\sum_s
 \langle M_i-\Pi_{\mathrm m}(L_s^*M_{i+1}L_s),Z_{i,s}\rangle .
 \end{aligned}
\end{equation}

Every term on the right is nonnegative for a feasible pair. This proves weak duality. Any feasible comparison gives an upper bound on every strategy. In particular, a strategy and a comparison with the same value certify each other's optimality. For $q=0$ both moment matrices are $1$ and the two programs have value zero.

\emph{A strictly feasible strategy.}
For $q\ge1$ it remains to prove that a comparison attains the maximum over strategies. We will obtain its matrices by a projection argument. To ensure that the minimum in that argument exists, we first construct a strategy in which every split matrix is positive definite.

Fix $p=(b,x)$ and a matching $I\in\cM_{\le i}$ with $i<q$. In the outer product of the sum in~\eqref{eq:matching-query}, the coefficient of the term indexed by replies $y,y'$ averages over $\xi$ to $|X|^{-1}\sum_\xi\chi_\xi(y+y')=\mathbf1_{\{y=y'\}}$. Hence
\begin{equation}\label{eq:mask-average}
 \frac1{|X|}\sum_\xi L_{(p,\xi)}e_Ie_I^*L_{(p,\xi)}^*
 =\sum_y e_{I+(x,y)_b}e_{I+(x,y)_b}^* .
\end{equation}

In the \emph{uniform strategy}, for each $i<q$ split $Z_i$ equally among the allowed labels, including idle. Split $Z_q$ equally between the decisions. Every split matrix is diagonal and positive definite. Indeed, averaging over the masks preserves diagonality by~\eqref{eq:mask-average}. Starting from $Z_0=1$, idle preserves positive weight on every old matching. Each new matching receives positive weight from a forward query at one of its inputs after removing the corresponding pair.

\phantomsection\label{sec:dual-attainment}\emph{Attainment of the optimum.}
For the projection argument take as variables only the split matrices $Z_{i,s}$ for $i<q$ and $Z^{(1)},Z^{(0)}$ at $q$. Denote their sum at level $i$ by $Z_i$, including $Z_q=Z^{(1)}+Z^{(0)}$. Set
\[
 \mathcal L_s(D)=\Pi_{\mathrm m}(L_s D L_s^*),\qquad
 \mathcal L_s^*(D)=\Pi_{\mathrm m}(L_s^* D L_s).
\]
These maps are adjoint for the trace inner product on the real space of Hermitian matrices, restricted to diagonal matrices for classical queries. Let $\mathcal U$ be the linear subspace of tuples satisfying
\begin{equation}\label{eq:strategy-subspace}
 Z_{i+1}-\sum_s\mathcal L_s(Z_{i,s})=0 \qquad (0\le i<q).
\end{equation}
We first allow the scalar $Z_0$ to vary.

\emph{The feasible strategy set.}
For a positive semidefinite tuple in $\mathcal U$,
\[
 \Tr Z_{i+1}\le\bigl(\max_s\|L_s\|^2\bigr)\Tr Z_i.
\]
This follows by taking traces in~\eqref{eq:strategy-subspace} and using $\sum_s Z_{i,s}=Z_i$. Thus a nonzero tuple has $Z_0>0$, and the closed set with $Z_0=1$ is bounded. Hence the maximum of $p(Z)$ in~\eqref{eq:query-gap} is attained. Let $p_\star=1+\max_Z p(Z)$ denote the maximum sum of the two terminal traces.

The uniform strategy constructed above gives a tuple $B\in\mathcal U$ with every block positive definite.

\emph{Projection onto the strategy subspace.}
Use the sum of the trace inner products on the split components. Let $P_{\mathcal U}$ be orthogonal projection onto $\mathcal U$ and let $A$ be the coefficient tuple of
\[
 \langle A,Z\rangle
 =p_\star Z_0-\Tr(H_{\mu,q}Z^{(1)})-\Tr(H_{\nu,q}Z^{(0)}).
\]
By normalization, $\langle A,Z\rangle\ge0$ whenever $Z\in\mathcal U$ is positive semidefinite in every component. We show that on $\mathcal U$ the same functional is represented by a positive semidefinite tuple $G$.

Choose $G\succeq0$ minimizing $\|P_{\mathcal U}(G-A)\|_{\rm F}^2$ in the norm of this inner product. To see that the minimum exists, observe that a bound on the objective bounds $\langle B,G\rangle=\langle B,P_{\mathcal U}G\rangle$. Since each block of $B$ dominates $\delta\Id$ for some common $\delta>0$, this bounds the sum of the traces of the blocks of $G$. The sublevel sets are therefore compact.

Put $R=P_{\mathcal U}(G-A)$. For $D\succeq0$, varying $G$ to $G+tD$ with $t\ge0$ gives $\langle R,D\rangle\ge0$ by the derivative at zero. Testing a rank-one projection in any one block gives $R\succeq0$. For diagonal matrices it suffices to test the coordinate projections. Scaling $G$ itself in either direction gives $\langle R,G\rangle=0$. Since $R\in\mathcal U$,
\[
 0\le\langle A,R\rangle=\langle A-G,R\rangle=-\|R\|_{\rm F}^2 .
\]
Thus $G-A\in\mathcal U^\perp$.

\emph{Dual multipliers.}
The space $\mathcal U^\perp$ is the row space of the equations~\eqref{eq:strategy-subspace}. Express $\langle G-A,Z\rangle$ as a linear combination of their left sides with matrix multipliers $M_{i+1}$ and put $M_0=p_\star$. The blocks of $G$ corresponding to $Z^{(1)},Z^{(0)}$ and $Z_{i,s}$ are
\[
 M_q-\Pi_{\mathrm m} H_{\mu,q},\qquad
 M_q-\Pi_{\mathrm m} H_{\nu,q},\qquad
 M_i-\mathcal L_s^*(M_{i+1}),
\]
respectively. Their positivity gives~\eqref{eq:query-comparison}, including $M_i\succeq0$ by backward induction. The comparison attains $p_\star-1$.
\end{proof}

The construction uses the Gram matrix description of quantum queries~\cite{bss}. Each extension multiplies an evaluated amplitude by one oracle sign. Squaring gives the degree bound of the polynomial method~\cite{bbcmw-polynomials}. The split constraints supply the additional information used to realize a strategy by isometries. Completely bounded forms give another characterization of quantum query algorithms~\cite{abp-cb-polynomials}.

\subsection{Classical Access by Dephasing}\label{sec:classical-dephasing}

Two operations involving diagonal matrices play different roles here. The Walsh transform diagonalizes the oracle while preserving all attainable advantages. Measuring the query registers in the computational basis removes coherence and restricts the attainable strategies.

\begin{proposition}[Walsh diagonalization]\label{prop:walsh-tester}
For every quantum algorithm using the XOR oracle there is an algorithm using the phase oracle in~\eqref{eq:oracle-phase-diag} with the same number of calls and the same decision probabilities simultaneously for all permutations $P$, and conversely. This holds also for coherent choices of direction.
\end{proposition}
\begin{proof}
By~\eqref{eq:oracle-phase-diag}, conjugating the XOR oracle by $\cF_X$ on the answer register gives the phase oracle. Since $\cF_X^2=\Id$, the same conjugation implements the reverse simulation. The adjacent unitaries absorb these changes of basis independently of $P$, and the transform leaves the direction register untouched.
\end{proof}

To restrict access to classical queries, we measure the input and reply registers in the computational basis. Forgetting the outcome of a measurement in a basis $\{|a\rangle\}$ acts on the joint state by
\[
 \mathsf{Deph}(B)=\sum_a (|a\rangle\langle a|\otimes\Id)\,
 B\,(|a\rangle\langle a|\otimes\Id).
\]
The identity acts on private memory.

\begin{proposition}[Computational dephasing]\label{prop:sdp-to-lp-collapse}
Dephasing the query registers in the computational basis at the input and output of each oracle call gives the classical decision probabilities. On matchings one obtains the same probabilities by requiring diagonal splits in the quantum primal, including the final decision split. In the dual, every quantum comparison yields a classical comparison of the same value by taking its diagonals.
\end{proposition}
\begin{proof}
After input dephasing each call is a mixture over classical labels $(b,x,z)$ with a private state for each label. The reply replaces $z$ by $z+P_b(x)$. A classical call supplies that word, and the remaining private computation is allowed under Q1 as in Section~\ref{sec:model}. Conversely a classical algorithm stores labels and replies in the computational basis, where dephasing has no effect.

For diagonal splits the sum $Z_i$ is diagonal at every level. Taking the diagonal of each update in~\eqref{eq:query-strategy} gives the classical update with the same terminal decisions. Conversely, at each point combine the classical weights over the masks and distribute the total equally among them. By~\eqref{eq:mask-average}, each consistent extension receives a copy of the weight at $I$, as in the classical update. Idle preserves the diagonal.

For the dual, write $m_i(I)=e_I^*M_i e_I$. At $p=(b,x)$ average the quantum inequalities in~\eqref{eq:query-comparison} over the masks. Equation~\eqref{eq:mask-average} gives
\[
 m_i(I)\ \ge\ \frac1{|X|}\sum_{\xi}
   (L_{(p,\xi)}e_I)^*M_{i+1}(L_{(p,\xi)}e_I)
 =\sum_{y:\,I_y\text{ consistent}}m_{i+1}(I_y),
\]
where $I_y=I+(x,y)_b$. The idle and terminal conditions follow by evaluation on $e_I$.
\end{proof}

The reverse implication for comparisons would require much more. At the terminal level the LP bounds $K_\lambda(I)$ for each $I$. The SDP must bound
\begin{equation}\label{eq:quadratic-obligation}
 f^*H_{\lambda,q}f
 =\mathbb E_{P\sim\lambda}|v_q(P)^*f|^2
 =\sum_{I,J}\overline{f_I}f_J K_\lambda(I\cup J)
\end{equation}
for every coefficient vector $f$. The terms with $I\ne J$ can change the optimum even at one query.

\subsection{Perfect Indistinguishability}\label{sec:perfect-queries}

Meyer and Pommersheim~\cite{meyer-pommersheim} showed that if $2q$ classical queries reveal no information then $q$ quantum queries reveal none. Harrow and Rosenbaum~\cite[Corollary~10]{harrow-rosenbaum} proved the converse for deterministic oracles. Once sampled, our permutation is deterministic. In the matching representation we can read this criterion directly from the objective, even for two laws with overlapping support.

A diagonal entry of $H_{\lambda,q}$ involves at most $q$ pairs, and any entry involves at most $2q$. Equality of the corresponding tuple probabilities makes the two objectives identical. For the converse we use a forward strategy whose final decision can respond to a discrepancy in any entry.

\begin{corollary}[Perfect indistinguishability]\label{cor:perfect-indistinguishability}
Put $h=\min(q,|X|)$ and $t=\min(2q,|X|)$. Then
\[
 \begin{aligned}
 \Adv_+^{\mathrm{cl}}(\mu,\nu;q)=0
 &\iff \Adv_\pm^{\mathrm{cl}}(\mu,\nu;q)=0 \iff K_\mu^{(h)}=K_\nu^{(h)},\\
 \Adv_+^{\mathrm q}(\mu,\nu;q)=0
 &\iff \Adv_\pm^{\mathrm q}(\mu,\nu;q)=0 \iff K_\mu^{(t)}=K_\nu^{(t)}.
 \end{aligned}
\]
\end{corollary}
\begin{proof}
Equality at the stated order gives equality at every smaller order by marginalization. Thus the diagonal or the whole matrix in~\eqref{eq:matching-union} agrees, respectively, and the advantage in~\eqref{eq:primal-sdp} vanishes even under CCA.

Conversely, suppose the indicated tuple matrices differ. Then $D=\Pi_{\mathrm m}(H_{\mu,q}-H_{\nu,q})$ is nonzero. For the quantum case, split the pairs of a differing entry into two matchings of size at most $q$ and use~\eqref{eq:matching-union}.

Take the uniform strategy from the proof of Theorem~\ref{thm:query-geometry} with forward access. Its final matrix $Z_q$ is diagonal and positive definite in both models. For $0<\epsilon\le\lambda_{\min}(Z_q)/(2\|D\|)$ the two matrices
\[
 Z^{(1)}=\tfrac12 Z_q+\epsilon D,\qquad
 Z^{(0)}=\tfrac12 Z_q-\epsilon D
\]
are positive semidefinite and form a legal split. The equal split has advantage zero. The displayed split increases the objective in~\eqref{eq:primal-sdp} by $\epsilon\Tr(D^2)>0$, using only forward queries.
\end{proof}

Allowing inverse queries does not change which pairs can occur in a matching. Hence it does not change the criterion for zero advantage. The optimal value when the advantage is positive can still depend on the available directions.

\begin{example}[Dephasing in two Feistel rounds]\label{ex:two-round-dephasing}
For the two-round law $\mu$ of Example~\ref{ex:balanced-example}, every single image is uniform. Thus $H_{\mu,1}$ and $H_{*,1}$ have the same diagonal. For the two singleton matchings in~\eqref{eq:feistel-singletons}, however,
\[
 H_{\mu,1}[I,J]=0,\qquad H_{*,1}[I,J]=1/(|X|)_2 .
\]
By Corollary~\ref{cor:perfect-indistinguishability}, one quantum query gives positive advantage. Dephasing reduces it to zero by Proposition~\ref{prop:sdp-to-lp-collapse}.
\end{example}

\subsection{Equivalence with Ordered Quantum Testers}\label{sec:quantum-testers}

Several ordered sequences of queries and replies can impose the same matching on a permutation. The algorithm can still use their order when it chooses its next query. The theory of quantum strategies and combs~\cite{gutoski-watrous,chiribella-combs} represents this interaction on ordered registers. Gutoski~\cite{gutoski-strategies} gives an SDP with strong duality for the strategy norm. With equal priors, the optimal success probability is one half plus one quarter of the strategy norm of the difference of the two oracle strategies. By~\eqref{eq:adv-def} the same probability is $(1+\Adv_{\cD}^{\mathrm q}(\mu,\nu;q))/2$. Thus our advantage is half that norm.

For a permutation oracle we can pass from ordered registers to matchings while preserving the probability of each decision, even before averaging over the permutation.

A \emph{tester} specifies the inputs to the interaction and the final measurement. Let $\mathcal X$ and $\mathcal Y$ be copies of the query register before and after a call, each with the idle label. Put $\cH_0=\C$ and $\cH_{i+1}=\mathcal Y\otimes\mathcal X\otimes\cH_i$. In the Walsh basis, the vector of matrix entries of $O_P\oplus 1$ in reply--input order is $w(P)=\sum_{s\in\Lambda_\bot}\chi_s(P)|s,s\rangle$. All calls use the same $P$. Define $C_i\colon W_i\to\cH_i$ by
\[
 C_0=1,\qquad C_{i+1}=\sum_s |s,s\rangle\otimes C_i L_s^* .
\]
By~\eqref{eq:evaluated-extension}, $C_i v_i(P)=w(P)^{\otimes i}$. Hence the moment matrix on the ordered registers is $C_i H_{\lambda,i} C_i^*$.

The tester starts at $\widehat Z_0=1$. It chooses a positive semidefinite input matrix $T_i$ on $\mathcal X\otimes\cH_i$ with $\Tr_{\mathcal X}T_i=\widehat Z_i$ and sets $\widehat Z_{i+1}=\Id_{\mathcal Y}\otimes T_i$. The partial trace sums the diagonal blocks of the indicated register. At the last step the tester splits $\widehat Z_q=\widehat Z^{(0)}+\widehat Z^{(1)}$ into positive semidefinite decision matrices. In the convention with the tester paired directly against the moment matrix,
\[
 \Pr_\lambda[o]=\Tr\!\left(C_q H_{\lambda,q} C_q^*\,\widehat Z^{(o)}\right).
\]
To express the tester on matchings, put
\[
 Z_i=C_i^*\widehat Z_i C_i,\qquad
 Z_{i,s}=C_i^*\langle s|T_i|s\rangle C_i .
\]
The input trace gives $\sum_s Z_{i,s}=Z_i$. Orthogonality of the reply labels gives $Z_{i+1}=\sum_s L_s Z_{i,s}L_s^*$. With $Z^{(o)}=C_q^*\widehat Z^{(o)}C_q$, cyclicity of the trace gives $\Pr_\lambda[o]=\Tr(H_{\lambda,q}Z^{(o)})$. Conversely, the algorithm realizing a matching strategy in Theorem~\ref{thm:query-geometry} can be described by a tester.

The reply partial trace in the dual has the same interpretation. For $\widehat M_i=C_iM_iC_i^*$,
\[
 \Tr_{\mathcal Y}\widehat M_{i+1}
 =\sum_s |s\rangle\langle s|\otimes C_i L_s^*M_{i+1}L_s C_i^*
 \preceq \Id_{\mathcal X}\otimes\widehat M_i .
\]
Each block uses one inequality of~\eqref{eq:query-comparison}. Thus a single comparison on matchings bounds every tester on the ordered registers, with the same initial value $M_0$.

Finally, a computationally diagonal tester keeps a classical record of the points and replies. Dephasing each input and reply register preserves the tester equations because it fixes the identity and commutes with tracing out a register. Since dephasing is self-adjoint for the trace inner product, dephasing the tester gives the same probabilities as dephasing the registers between oracle and tester. Proposition~\ref{prop:sdp-to-lp-collapse} therefore gives the same classical restriction in both representations.

\subsection{Classical Advantage by Backward Induction}\label{sec:cl-q1-lp}

Vaudenay's adaptive recursion~\cite{vaudenay-adaptive-norm,vaudenay-decorrelation} maximizes over the next query and sums over replies. To recover it from Theorem~\ref{thm:query-geometry}, multiply each diagonal weight $Z_i[I,I]$ by $K_*(I)$. The product is the probability of reaching $I$ under a uniform permutation. In these units the dual step averages over the available replies.

Call $p=(b,x)$ \emph{fresh} at $I$ if $x$ is an unused input for $b=+$ or an unused output for $b=-$. Put $h=\min(q,|X|)$. A classical strategy can answer known points from $I$ and ignore any additional replies after deciding. It therefore suffices to use $h$ fresh queries. After $|X|$ such queries the permutation is known.

At size $k<h$ take a fresh point $p=(b,x)$ and write $I_y=I+(x,y)_b$. Each of the $|X|-k$ unused partners $y$ gives a distinct extension $I_y$. Under the uniform permutation law these extensions are equally likely. The map $\mathcal E_p^*$ distributes the weight at $I$ equally among them. Its adjoint averages functions $f$ on that level,
\begin{equation}\label{eq:reply-averages}
 \mathcal E_p^*e_I=\frac1{|X|-k}\sum_y e_{I_y},\qquad
 (\mathcal E_p f)(I)=\frac1{|X|-k}\sum_y f(I_y).
\end{equation}
The sums use only unused partners. For each $p$ the domain of $\mathcal E_p^*$ has basis the matchings where $p$ is fresh.
For any law $\lambda$ the likelihood ratio $r_\lambda(I)=K_\lambda(I)/K_*(I)$ satisfies
\begin{equation}\label{eq:likelihood-martingale}
 \mathcal E_p r_\lambda(I)=r_\lambda(I),\qquad r_\lambda(\varnothing)=1,
\end{equation}
since $K_*(I_y)=K_*(I)/(|X|-k)$ and the $K_\lambda(I_y)$ sum to $K_\lambda(I)$.

\begin{definition}[Primal and dual linear programs]\label{def:cl-q1-lp}
A \emph{query flow} assigns nonnegative weights $w(I)$ to matchings and $w_p(I)$ to fresh points in the allowed directions. Write $w_k$ and $w_{k,p}$ for these vectors at size $k$. The initial weight is $w(\varnothing)=1$, and $w_{k+1}=\sum_p\mathcal E_p^*w_{k,p}$. In coordinates, for $|I|=k<h$ and $|J|=k+1$,
\begin{equation}\label{eq:extension-polytope}
 w(I)=\sum_p w_p(I),\qquad
 w(J)=\frac1{|X|-k}\sum_{\substack{I,p,y\\I_y=J}} w_p(I).
\end{equation}
For a real payoff $f$ on matchings of size $h$, the primal LP maximizes its mean under the uniform permutation law,
\begin{equation}\label{eq:primal-lp}
 \text{maximize}\quad \sum_{|I|=h}w(I)f(I)
 \qquad\text{over query flows $w$}.
\end{equation}
The dual LP minimizes a bound on this mean over functions $\Phi\colon\cM_{\le h}\to\R$,
\begin{equation}\label{eq:dual-lp}
 \begin{aligned}
 \text{minimize}\quad &\Phi(\varnothing)\\
 \text{subject to}\quad &\Phi(I)\ge f(I) && (|I|=h),\\
 &\Phi(I)\ge\mathcal E_p\Phi(I) && (|I|<h,\ \text{all fresh }p).
 \end{aligned}
\end{equation}
\end{definition}

For example, an incoming term at $J=\{(x,y),(x',y')\}$ can start at either singleton. Under CCA the missing pair $(x,y)$ can be supplied by a forward query at $x$ or an inverse query at $y$. Equation~\eqref{eq:extension-polytope} adds all such contributions.

\begin{proposition}[Classical duality and the adaptive recursion]\label{prop:cl-q1-lp}
For every $f$ the two optima equal $(\mathcal B f)(\varnothing)$, where $\mathcal B f=f$ at size $h$ and
\begin{equation}\label{eq:vaudenay-recursion}
 (\mathcal B f)(I)=\max_p\mathcal E_p(\mathcal B f)(I)
 \qquad (|I|<h).
\end{equation}
In particular,
\begin{equation}\label{eq:classical-payoff}
 \Adv_{\cD}^{\mathrm{cl}}(\mu,\nu;q)
 =\bigl(\mathcal B [r_\nu-r_\mu]_+\bigr)(\varnothing).
\end{equation}
\end{proposition}
\begin{proof}
For any feasible flow and dual bound,
\[
 \sum_{|J|=k+1}w(J)\Phi(J)
 =\sum_{|I|=k}\sum_p w_p(I)\,\mathcal E_p\Phi(I)
 \le\sum_{|I|=k} w(I)\Phi(I).
\]
Starting with $\Phi=f$ at size $h$ and applying~\eqref{eq:vaudenay-recursion} gives a feasible bound. At each matching put all its mass on a maximizing point. This makes every inequality an equality.

\emph{Primal normalization.}
For a classical strategy making fresh queries, set
\[
 w(I)=K_*(I)Z_k[I,I],\qquad
 w_p(I)=K_*(I)\sum_\xi Z_{k,(p,\xi)}[I,I].
\]
The classical update copies the split weight to every consistent extension. Multiplication by $K_*(I_y)$ gives the factor $1/(|X|-k)$ in~\eqref{eq:extension-polytope}. Conversely the ratios $w_p(I)/w(I)$ at positive weights give a strategy realizing the flow. Under $\lambda$ the mass at $I$ is $K_\lambda(I)Z_k[I,I]=r_\lambda(I)w(I)$. Maximizing $\Pr_\nu[0]-\Pr_\mu[0]$ assigns outcome zero where $r_\nu>r_\mu$, giving the payoff in~\eqref{eq:classical-payoff}.

\emph{Dual normalization.}
Writing $M_i(I)=M_i[I,I]$, the classical query inequality at a fresh point is
\begin{equation}\label{eq:classical-query-sum}
 M_i(I)\ge\sum_y M_{i+1}(I_y).
\end{equation}
At level $i=k$ make the substitution
\begin{equation}\label{eq:classical-normalization}
 M_i(I)=K_\mu(I)+K_*(I)\Phi(I).
\end{equation}
For every fresh $p$, marginalization gives $\sum_y K_\mu(I_y)=K_\mu(I)$ and uniformity gives $K_*(I_y)=K_*(I)/(|X|-k)$. Thus the slack in~\eqref{eq:classical-query-sum} is
\[
 M_i(I)-\sum_y M_{i+1}(I_y)
 =K_*(I)\bigl(\Phi(I)-(\mathcal E_p\Phi)(I)\bigr).
\]
Since $K_*(I)>0$, the query inequality is equivalent to $\Phi(I)\ge(\mathcal E_p\Phi)(I)$.

At size $h$, terminal domination gives $\Phi(I)\ge[r_\nu(I)-r_\mu(I)]_+$, since idle calls give $M_h(I)\ge M_q(I)$ if $h<q$. Conversely, any feasible $\Phi$ for this payoff also dominates $[r_\nu-r_\mu]_+$ at smaller sizes by~\eqref{eq:likelihood-martingale} and convexity of the positive part. Thus~\eqref{eq:classical-normalization} defines a comparison for all $|I|\le i$, with equality in the query bound for repeats and idle calls. Its value is $M_0-1=\Phi(\varnothing)$.
\end{proof}

For any flow the two terminal masses $w r_\mu$ and $w r_\nu$ both sum to one. Hence the mean of $[r_\nu-r_\mu]_+$ equals half the mean of $|r_\nu-r_\mu|$. This is the total variation normalization of the adaptive recursion.

\paragraph{Common probability mass.}\label{sec:common-weights}
For $\nu=*$, the terminal payoff $[1-r_\mu(I)]_+$ is the fraction of ideal mass at $I$ missing from the real law. We can estimate it by keeping any common weight $G(I)$ covered by both laws. A query may reduce this common weight. The next lemma converts bounds on the loss at each step into a bound on the total advantage. Write $r=r_\mu$.

\begin{lemma}[Common weights]\label{lem:common-weights}
Put $h=\min(q,|X|)$. Suppose a function $G$ on $\cM_{\le h}$ satisfies
\[
 G(\varnothing)=1,\qquad 0\le G(I)\le\min\{K_\mu(I),K_*(I)\}.
\]
For every $I$ of size $k<h$ and every fresh allowed point $(b,x)$ suppose that
\begin{equation}\label{eq:common-mass-loss}
 G(I)-\sum_y G(I+(x,y)_b)\le b_k K_*(I),\qquad b_k\ge0 .
\end{equation}
Then
\[
 \Adv_{\cD}^{\mathrm{cl}}(\mu,q)\le\sum_{k=0}^{h-1}b_k.
\]
For a fixed tuple $\mathbf x$ of $h$ distinct inputs, a uniform permutation gives a uniform tuple of distinct outputs. If $G(I)\le |X|^{-h}$ at size $h$, the same bound holds for the total variation distance between the law of $P(\mathbf x)$ for $P\sim\mu$ and the law $\Unif(X^h)$ of independent uniform outputs, which allows repetitions.
\end{lemma}
\begin{proof}
At a matching of size $k$ take
\begin{equation}\label{eq:classical-common-majorant}
 \Phi(I)=1-\frac{G(I)}{K_*(I)}+\sum_{j=k}^{h-1} b_j .
\end{equation}
Since $G(I)/K_*(I)\le\min\{r(I),1\}$, this dominates $[1-r(I)]_+$. For a fresh point $p$,
\[
 \Phi(I)-\mathcal E_p\Phi(I)
 =b_k-\frac{G(I)-\sum_y G(I_y)}{K_*(I)}\ge0
\]
by~\eqref{eq:common-mass-loss}. The dual LP gives the first claim from $\Phi(\varnothing)=\sum_{k<h}b_k$.

For a prescribed tuple of inputs $\mathbf x$, use the flow $w$ that queries these inputs. Its terminal weight at every matching with this domain is $K_*(I)$. Pairing $w$ with $\Phi$ as in Proposition~\ref{prop:cl-q1-lp} gives
\[
 1-\sum_{I:\,\operatorname{dom}I=\{x_1,\ldots,x_h\}}G(I)
 =\sum_{|I|=h}w(I)\Phi(I)\le\Phi(\varnothing).
\]
Extend $G$ by zero to output tuples with repetitions. Since $G(I)\le K_\mu(I)$ and $G(I)\le |X|^{-h}$, its sum is common mass of the law of $P(\mathbf x)$ under $\mu$ and $\Unif(X^h)$. The left side therefore bounds their total variation distance.
\end{proof}

\section{Connections between Security Methods}\label{sec:security-methods}

The measurements in Section~\ref{sec:difference-compression} give lower bounds on the optimal advantage. To prove optimality it suffices to exhibit a comparison with the same value. By weak duality~\eqref{eq:query-gap}, checking the terminal conditions and the inequality for each query bounds every adaptive strategy. Even when we have no candidate for an optimal strategy, these two requirements explain how several classical proof methods yield security bounds.

\subsection{Optimal Measurements under Shift Invariance}\label{sec:wu-bao}

Recall that two forward queries with a prescribed input difference sample a column of $D_\mu$ when the base point is uniform. One forward quantum query with a prescribed output mask samples a row of $S_\mu$. Inverse queries interchange rows and columns in each case.

In $D_\mu$ and $S_\mu$ every row or column indexed by a nonzero difference or mask is a distribution on $X^\circ$, uniform under the ideal law. Put $\pi=\Unif(X^\circ)$. For either matrix or its transpose define
\[
 d_+(K)=\max_{a\ne0}\TV(K[\cdot,a],\pi),\qquad
 d_\pm(K)=\max\{d_+(K),d_+(K^\top)\}.
\]
The transpose in the quantum formula below accounts for the row sampled by a forward query. Under CCA the upper bound must hold even for a superposition of directions.

\begin{theorem}[One-query optimality of the Wu--Bao measurement]\label{thm:one-walsh}
Suppose $\mu$ is both left and right shift invariant. For either direction set $\cD$,
\begin{equation}\label{eq:one-walsh}
 \Adv_{\cD}^{\mathrm{cl}}(\mu,2)=d_{\cD}(D_\mu),\qquad
 \Adv_{\cD}^{\mathrm q}(\mu,1)=d_{\cD}(S_\mu^\top).
\end{equation}
A fixed difference and direction attain the classical optimum. The reduced correlation measurement of Wu and Bao attains the one-query quantum optimum for a suitable fixed mask and direction.
\end{theorem}

Both upper bounds use the shift hypotheses. In the classical case they make the available difference distributions independent of the first reply. In the quantum case they make the moment matrix diagonal in a basis of correlations.

\begin{proof}
Both measurements give an observation whose law is some probability vector $p$ in the real experiment and $\pi$ in the ideal experiment. Guess the real experiment on the set $A=\{y:p_y>\pi_y\}$. Since $p$ and $\pi$ have equal total mass, this decision attains
\[
 p(A)-\pi(A)=\sum_y[p_y-\pi_y]_+=\tfrac12\sum_y|p_y-\pi_y|=\TV(p,\pi).
\]
The same sum gives the two forms of the distance used below,
\[
 \TV(p,\pi)=1-\sum_y\min\{p_y,\pi_y\}=\sum_y\max\{p_y,\pi_y\}-1.
\]

\emph{Two classical queries.}
A fixed input difference samples a column of $D_\mu$. An inverse query pair samples a row, since exchanging the input and output pairs in the formula for $D_\mu$ gives $D_{\law(P^{-1})}=D_\mu^\top$. Choosing a maximizing difference and direction and applying the decision above attains $d_{\cD}(D_\mu)$.

For the upper bound use $G(I)=\min\{K_\mu(I),K_*(I)\}$ in Lemma~\ref{lem:common-weights}. The weights agree on every singleton by shift invariance, so $b_0=0$. At $I=\{(x,y)\}$ the loss for a forward point $x+a$ with $a\ne0$ is, by~\eqref{eq:shift-pair},
\[
 \frac1{|X|}\left(1-\sum_{b\ne0}\min\{D_\mu[b,a],\pi(b)\}\right)
 =K_*(I)\,\TV(D_\mu[\cdot,a],\pi).
\]
An inverse query at $y+b$ gives the row distance in the same way. Hence $b_1=d_{\cD}(D_\mu)$ suffices for all choices of the second point.

\emph{One quantum query.}
Choosing a maximizing mask and direction gives a row or column of $S_\mu$ at distance $d_{\cD}(S_\mu^\top)$ from $\pi$. The same decision therefore attains this distance. To prove optimality, express the evaluation vector $v_1(P)$ in the Walsh basis on pairs. With $e_{xy}=e_{\{(x,y)\}}$, put
\[
 w_0=e_\varnothing+\frac1{|X|}\sum_{x,y}e_{xy},\qquad
 w_{\beta,\alpha}=\frac1{|X|}\sum_{x,y}\chi_\alpha(x)\chi_\beta(y)e_{xy}
 \quad(\alpha,\beta\in X^\circ).
\]
Walsh inversion on the two endpoints gives
\[
 v_1(P)=w_0+\sum_{\alpha,\beta\in X^\circ}
                   c_{\beta,\alpha}(P)w_{\beta,\alpha}.
\]
The terms with just one mask zero vanish by bijectivity. Replacing $P$ by $\tau_t\circ P\circ\tau_a$ multiplies $c_{\beta,\alpha}(P)$ by $\chi_\alpha(a)\chi_\beta(t)$. Averaging over independent uniform $a,t$ therefore cancels all cross terms. For either $\lambda=\mu$ or $\lambda=*$,
\begin{equation}\label{eq:mask-gram}
 H_{\lambda,1}=w_0 w_0^*+\sum_{\alpha,\beta\in X^\circ}
 S_\lambda[\beta,\alpha] w_{\beta,\alpha}w_{\beta,\alpha}^* .
\end{equation}

Form $M_1$ by taking the larger coefficient of the two laws at each pair of masks. This dominates both matrices. For $s=(+,x,\xi)$ with $\xi\ne0$,~\eqref{eq:matching-query} gives
\[
 w_0^*L_s e_\varnothing=0,\qquad
 w_{\beta,\alpha}^*L_s e_\varnothing=\mathbf1_{\{\beta=\xi\}}\chi_\alpha(x).
\]
Consequently the scalar $L_s^*M_1 L_s$ is
\[
 \sum_{\alpha\ne0}\max\{S_\mu[\xi,\alpha],\pi(\alpha)\}
 =1+\TV(S_\mu[\xi,\cdot],\pi).
\]
An inverse label exchanges the endpoints, giving one plus the column distance. For an idle or zero-mask query only $w_0$ contributes and the scalar is one. Thus $M_0=1+d_{\cD}(S_\mu^\top)$ satisfies all inequalities in~\eqref{eq:query-comparison} with the same $M_1$ for both directions. By~\eqref{eq:query-gap} this comparison gives the upper bound even for a superposition of directions.
\end{proof}

The classical proof uses the minimum in the total variation identity to bound the missing mass in a difference distribution. In the quantum proof, shift invariance eliminates the cross terms in~\eqref{eq:mask-gram}. Taking the maximum at each pair of masks then gives a matrix dominating both laws, and the excess over one is the total variation distance for the corresponding mask distribution.

\subsection{Classical Bounds from the Dual LP}\label{sec:classical-bounds}

In the classical proof of Theorem~\ref{thm:one-walsh}, we bounded the loss of common probability mass at the second query. Other proofs give information about the final matching or the conditional law of each reply. The normalization~\eqref{eq:classical-normalization} puts these estimates in the same units. For $\nu=*$ and $r=r_\mu$, a bound $\Phi$ must satisfy
\[
 \Phi(I)\ge [1-r(I)]_+\quad (|I|=h),\qquad
 \Phi(I)\ge\mathcal E_p\Phi(I)\quad (|I|<h)
\]
for every fresh $p$. The first inequality covers the shortfall of real probability at the final matching. The second propagates the bound backwards by averaging over the available replies of a uniform permutation. By~\eqref{eq:dual-lp} and~\eqref{eq:classical-payoff} the resulting bound on the advantage is $\Phi(\varnothing)$.

\paragraph{Terminal likelihood ratios.}
A lower bound on $r$ at a final matching gives an upper bound on its payoff. Keeping the dependence on the matching yields the expectation method of Hoang and Tessaro~\cite{hoang-tessaro-expectation}. A uniform bound on the good matchings yields Patarin's H-coefficient method~\cite{Pat91,Pat08,patarin-composition}.

\begin{corollary}[Expectation and H-coefficient bounds]\label{cor:h-coefficient}
Suppose $r(I)\ge1-\epsilon(I)$ outside a set $\mathsf{Bad}$ of matchings of size $h$, with $\epsilon(I)\ge0$. Then
\begin{equation}\label{eq:expectation-bound}
 \Adv_{\cD}^{\mathrm{cl}}(\mu,q)
 \le \max_w \sum_{|I|=h}w(I)
 \bigl(\mathbf1_{\mathsf{Bad}}(I)+\mathbf1_{\mathsf{Bad}^c}(I)\epsilon(I)\bigr).
\end{equation}
For constant $\epsilon$ this is at most
\[
 \epsilon+\max_w\sum_{I\in\mathsf{Bad}} w(I).
\]
Both maxima range over query flows under the uniform permutation law.
\end{corollary}
\begin{proof}
Let $f$ be the payoff in parentheses in~\eqref{eq:expectation-bound}. It dominates $[1-r]_+$ at size $h$, so Proposition~\ref{prop:cl-q1-lp} gives the first bound with $\Phi=\mathcal B f$. For constant $\epsilon$ the weights of the good matchings sum to at most one. Taking $\mathsf{Bad}=\varnothing$ and $\epsilon(I)=[1-r(I)]_+$ gives equality in~\eqref{eq:expectation-bound}~\cite{jha-nandi-h}.
\end{proof}

\paragraph{Bad events.}
For constant $\epsilon$, it remains to bound the probability of $\mathsf{Bad}$ under the uniform permutation. The game-playing and random-system approaches~\cite{BR06,MPR07} do this by considering the first reply that makes a matching bad. Suppose the empty matching is good, every extension of a bad matching is bad, and the bad matchings of size $h$ form $\mathsf{Bad}$. For $k<h$, let $a_k\ge0$ bound the number of replies that make the extension bad, uniformly over good matchings of size $k$ and fresh queries. Since the $|X|-k$ unused partners are equally likely, the chance of a first bad reply at this step is at most $a_k/(|X|-k)$. Summing the remaining bounds gives the function
\[
 B(I)=
 \begin{cases}
  1&\text{if $I$ is bad},\\[2pt]
  \displaystyle\sum_{j=|I|}^{h-1}\frac{a_j}{|X|-j}&\text{if $I$ is good}.
 \end{cases}
\]
At size $h$ we have $B=\mathbf1_{\mathsf{Bad}}$. At a bad matching every extension has value one. At a good matching of size $k<h$ the bad extensions contribute at most $a_k/(|X|-k)$ to the reply average, and the others contribute at most the sum starting at $k+1$. Hence $B(I)\ge\mathcal E_p B(I)$ in both cases. Thus $B(\varnothing)$ bounds the probability of $\mathsf{Bad}$. On a good terminal matching $B$ vanishes, but $[1-r]_+$ can be as large as $\epsilon$. Adding the constant $\epsilon$ preserves the averaging inequality, so $\Phi=\epsilon+B$ bounds the full shortfall and gives advantage at most $\epsilon+\sum_{k<h}a_k/(|X|-k)$.

A bad event may also depend on a finite register $z$ updated from the observed query and reply. With fixed initial value $z_0$ and update $F$, replace the forward map in~\eqref{eq:reply-averages} by
\[
 e_{I,z}\longmapsto\frac1{|X|-k}\sum_y e_{I_y,F(z,I,p,y)} .
\]
Use the coordinates generated from $(\varnothing,z_0)$ by all allowed fresh points and all consistent replies. Under the same hypotheses on these coordinates, the preceding argument gives $\Phi(I,z)=\epsilon+B(I,z)$. Taking the minimum over reachable $z$ at each $I$ gives a feasible bound on matchings. Indeed, the minimum at each $I_y$ can only decrease the reply average, so every value at $I$ dominates that average.

\paragraph{Bounds from reply divergences.}
When no useful pointwise lower bound on $r$ is available, we can estimate the variation of $r$ under the next reply. The choice between the real and ideal reply distributions then affects the weight of each term.
At $I$ with $r(I)>0$ the real and ideal reply laws for a fresh $p$ are
\[
 u_y=\frac{K_\mu(I_y)}{K_\mu(I)},\qquad
 \pi_y=\frac1{|X|-|I|},\qquad
 \pi_y r(I_y)=r(I)u_y .
\]
Write $D_{\rm KL}(u\Vert\pi)=\sum_{y:u_y>0}u_y\log(u_y/\pi_y)$ in natural logarithms and $\chi^2(u\Vert\pi)=\sum_y(u_y-\pi_y)^2/\pi_y$. For either divergence $D$ put $R_D(I)=0$ at size $h$ or when $r(I)=0$. Otherwise put
\begin{equation}\label{eq:reply-divergence}
 R_D(I)=\max_p\left\{D(u\Vert\pi)+\sum_y u_y R_D(I_y)\right\}.
\end{equation}
Thus $R_D(\varnothing)$ is the largest expected sum of the successive reply divergences under $\mu$. To see how this differs from a terminal second moment, expand the square using $\pi_y r(I_y)=r(I)u_y$. For $r(I)>0$,
\[
 \mathcal E_p\bigl((1-r)^2\bigr)(I)
 =(1-r(I))^2+r(I)^2\chi^2(u\Vert\pi).
\]
Thus the terminal second moment charges the divergence with weight $r(I)^2$ under $*$. A mean under $\mu$ uses weight $r(I)$ instead.

\begin{proposition}[Terminal and successive divergence bounds]\label{prop:reply-divergence}
The classical advantage satisfies
\begin{equation}\label{eq:two-chi-bounds}
 \begin{aligned}
 \Adv_{\cD}^{\mathrm{cl}}(\mu,q)
 &\le \tfrac12\sqrt{\bigl(\mathcal B((1-r)^2)\bigr)(\varnothing)},\\
 \Adv_{\cD}^{\mathrm{cl}}(\mu,q)
 &\le \sqrt{R_{D_{\rm KL}}(\varnothing)/2}
 \le \sqrt{R_{\chi^2}(\varnothing)/2}.
 \end{aligned}
\end{equation}
The first estimate uses the terminal likelihood ratio under $*$. The second gives the successive $\chi^2$ bound of Dai, Hoang and Tessaro~\cite{dai-hoang-tessaro-chi2}.
\end{proposition}
\begin{proof}
Let $g$ be nonnegative and affine on $[0,\infty)$. Suppose $V\ge0$ satisfies $g(r)V\ge (1-r)^2$ at size $h$ and $V(I)\ge\mathcal E_p V(I)$ at every earlier size. Then
\[
 \Phi=\tfrac12\bigl(\sqrt{g(r)V}+1-r\bigr)
\]
dominates $[1-r]_+$ at size $h$. Cauchy--Schwarz and~\eqref{eq:likelihood-martingale} give
\[
 \mathcal E_p\sqrt{g(r)V}
 \le\sqrt{(\mathcal E_p g(r))(\mathcal E_p V)}
 \le\sqrt{g(r)V}.
\]
Hence $\Phi$ is dual feasible with value $\sqrt{g(1)V(\varnothing)}/2$. Taking $g=1$ and $V=\mathcal B((1-r)^2)$ proves the first estimate.

For the second take $R=R_{D_{\rm KL}}$ and set
\[
 f(t)=t\log t-t+1,\quad f(0)=1,\qquad
 g(t)=2(t+2)/3,\qquad V=f(r)+rR .
\]
For $t>0$ the second derivative of $f(t)-3(t-1)^2/(2(t+2))$ is $1/t-27/(t+2)^3\ge0$, since $(t+2)^3\ge27t$. Its value and first derivative vanish at one. Continuity at zero gives $g(t)f(t)\ge(1-t)^2$ throughout. At a matching with $r=r(I)>0$, substitute $\pi_y r(I_y)=r u_y$ to get
\[
 \mathcal E_p V(I)
 = f(r)+r\left(D_{\rm KL}(u\Vert\pi)+\sum_y u_y R(I_y)\right)
 \le f(r)+rR(I).
\]
At $r=0$ all children have ratio zero and both sides equal one. Since $g(1)=2$ and $V(\varnothing)=R(\varnothing)$, this proves the relative entropy bound. Finally $\log t\le t-1$ gives $D_{\rm KL}(u\Vert\pi)\le\chi^2(u\Vert\pi)$ at every query, so~\eqref{eq:reply-divergence} gives the last inequality.
\end{proof}

\subsection{Composition under Chosen-Ciphertext Access}\label{sec:classical-composition}

For independent random permutations we recover the classical composition bound of Maurer, Pietrzak and Renner~\cite[Corollary~5]{MPR07}. The full version gives the proof in Appendix~B, equation~(36), for the bound stated in Corollary~2, equation~(3). Here we derive the bound from the H-coefficient method. A column of the first tuple matrix describes a fixed forward query tuple and a row of the second describes a fixed inverse query tuple. Their inner product gives one probability for the composition. A uniform lower bound on these probabilities lets us take the bad set to be empty.

\begin{lemma}[Composition of tuple laws]\label{lem:period-classical}
Let $P,Q$ be independent random permutations of $X$. Put $h=\min(q,|X|)$ and $\pi=\Unif(X^h_{\ne})$. Then
\begin{equation}\label{eq:cca-tuple-composition}
 \Adv_\pm^{\mathrm{cl}}(\law(Q\circ P),q)
 \le\max_{\mathbf x\in X^h_{\ne}}\TV(K_P^{(h)}[\cdot,\mathbf x],\pi)
   +\max_{\mathbf y\in X^h_{\ne}}\TV(K_{Q^{-1}}^{(h)}[\cdot,\mathbf y],\pi).
\end{equation}
\end{lemma}
\begin{proof}
Write $\epsilon$ for the right side and $\mu=\law(Q\circ P)$. For a matching $I$ of size $h$ list its inputs and outputs as $\mathbf x,\mathbf y$. Take $p=K_P^{(h)}[\cdot,\mathbf x]$ and $p'=K_{Q^{-1}}^{(h)}[\cdot,\mathbf y]$. Proposition~\ref{prop:tuple-comp} gives
\[
 \frac{K_\mu(I)}{K_*(I)}
 =\mathbb E_{\mathbf z\sim\pi}
 \left[\frac{p(\mathbf z)}{\pi(\mathbf z)}
       \frac{p'(\mathbf z)}{\pi(\mathbf z)}\right]
 \ge 1-\TV(p,\pi)-\TV(p',\pi).
\]
Indeed, $ab\ge 1-[1-a]_+-[1-b]_+$ for $a,b\ge0$, and the mean of $[1-p/\pi]_+$ is $\TV(p,\pi)$. Thus $K_\mu(I)\ge(1-\epsilon)K_*(I)$ for every matching of size $h$. Apply Corollary~\ref{cor:h-coefficient} with $\mathsf{Bad}=\varnothing$.
\end{proof}

\paragraph{The limit of the classical bound.}\label{sec:quantum-composition-limit}
Each maximum in Lemma~\ref{lem:period-classical} is attained by choosing a tuple in advance and making the optimal decision from its replies. Since a one-sided adaptive strategy may also fix its queries in advance, we obtain
\[
 \Adv_\pm^{\mathrm{cl}}(\law(Q\circ P),q)
 \le \Adv_+^{\mathrm{cl}}(\law(P),q)
    +\Adv_+^{\mathrm{cl}}(\law(Q^{-1}),q).
\]
Even this weaker inequality can fail for quantum queries with a single call. Two permutations can each map a linear bit to a nonlinear bit, up to an unknown additive constant. Composing one with the inverse of the other cancels the nonlinear bit.

\begin{proposition}[One-query separation]\label{prop:composition-separation}
There exist independent random permutations $P,Q$ on $\F^3$ for which
\[
 \Adv_\pm^{\mathrm q}(Q\circ P,1)
 \ \ge\ \frac67
 \ >\ \frac9{14}
 \ \ge\ \Adv_+^{\mathrm q}(P,1)+\Adv_+^{\mathrm q}(Q^{-1},1).
\]
\end{proposition}
\begin{proof}
On $X=\F^3$ put $f(x)=x_1$ and $g(x)=x_1+x_2x_3$. Both bits are balanced. Choose a uniform bit $b_P$, then a uniform permutation $P$ satisfying
\[
 g(Px)=f(x)+b_P\qquad(x\in X).
\]
Take $R$ independently with the same law and set $Q=R^{-1}$. Then $f(QP x)=f(x)+b_P+b_R$. A forward call with a uniform superposition of inputs and answer mask $e_1$ therefore puts the input in $|\widehat{e_1}\rangle$ up to sign. Under the ideal law this outcome of a Walsh measurement has probability $1/7$ by~\eqref{eq:wiener-khinchin}.

It remains to bound \emph{every} forward query to $P$. For $h=f,g$ write
\[
 |h^\pm\rangle=8^{-1/2}\sum_x(-1)^{h(x)}|x\rangle,\qquad
 J=\Id-|+\rangle_X\langle+|_X,\qquad
 B_h=|h^\pm\rangle\langle h^\pm|-J/7 .
\]
Let $\mu=\law(P)$ and $\Delta=H_{\mu,1}-H_{*,1}$. Conditional on $b_P$, the restriction of $P$ to each of the two fibres of $f$ is a bijection onto the corresponding fibre of $g$. Each fibre has four elements. All $(4!)^2$ choices of the two bijections are equally likely, so the bijections are independent and uniform. For any $x,y$ just one bit $b_P$ permits $P(x)=y$, whence $\Pr[P(x)=y]=\tfrac12\cdot\tfrac14=\tfrac18$. The empty matching therefore gives a zero row and column in $\Delta$. We claim that on singleton matchings indexed by $(x,y)$,
\begin{equation}\label{eq:bit-comparison}
 \Delta=\frac76 B_f\otimes B_g .
\end{equation}
Fix $x\ne x'$ and $y\ne y'$. Put $d_f=f(x)+f(x')$ and $d_g=g(y)+g(y')$. The two prescribed images require the same bit $b_P$ precisely when $d_f=d_g$. If both differences vanish, the images are drawn without replacement from one fibre. If both are one, they are drawn independently from different fibres. Thus
\[
 \Pr[P(x)=y,\ P(x')=y']=
 \begin{cases}
  \tfrac12\cdot\tfrac14\cdot\tfrac13=\tfrac1{24}
    &d_f=d_g=0,\\
  \tfrac12\cdot\tfrac14\cdot\tfrac14=\tfrac1{32}
    &d_f=d_g=1,\\
  0 &d_f\ne d_g.
 \end{cases}
\]
For $i\ne j$ we have $B_h[i,j]=(-1)^{h(i)+h(j)}/8+1/56$, which is $1/7$ for equal bits and $-3/28$ for unequal bits. Subtracting the ideal probability $1/56$ in the three cases gives
\[
 \left(\frac1{24}-\frac1{56},\ \frac1{32}-\frac1{56},\ -\frac1{56}\right)
 =\frac76\left(\frac1{7^2},\ \frac{3^2}{28^2},\ -\frac{3}{7\cdot28}\right).
\]
These are precisely the corresponding entries of $\tfrac76 B_f\otimes B_g$. If an endpoint repeats, the two events either coincide or conflict, so the probability difference is zero. This agrees with $B_h[i,i]=1/8-(1-1/8)/7=0$ and proves~\eqref{eq:bit-comparison}.

For a Hermitian matrix $D$ write $|D|$ for its spectral absolute value. The dual choice $M_1=H_{*,1}+(\Delta+|\Delta|)/2$ dominates both moment matrices. For a forward label $s=(+,x,\xi)$,
\[
 L_s e_\varnothing=\sqrt8\,|x\rangle|\widehat\xi\rangle .
\]
The ideal term has quadratic form one by~\eqref{eq:evaluated-extension}. The $\Delta$ term vanishes because $B_f[x,x]=0$. On the image of $J$, the eigenvalue of $B_h$ is $6/7$ along $|h^\pm\rangle$ and $-1/7$ on its orthogonal complement. Both $B_h$ and $J$ vanish on $|+\rangle_X$. Hence
\[
 |B_h|=(5|h^\pm\rangle\langle h^\pm|+J)/7,\qquad
 \langle x|\,|B_f|\,|x\rangle=3/14 .
\]
To evaluate the remaining factor, write $x=(x_1,u,v)$. Summing over $x_1$ first gives
\[
 \begin{aligned}
 \langle\widehat\xi|g^\pm\rangle
 &=\frac{\mathbf1_{\{\xi_1=1\}}}{4}
      \sum_{u,v\in\F}(-1)^{uv+\xi_2 u+\xi_3 v}\\
 &=\tfrac12\mathbf1_{\{\xi_1=1\}}(-1)^{\xi_2\xi_3},
 \end{aligned}
\]
since the sum over $v$ is two for $u=\xi_3$ and zero otherwise. Thus $|\langle\widehat\xi|g^\pm\rangle|^2\le1/4$. Using $J\preceq\Id$ and $|B_f\otimes B_g|=|B_f|\otimes|B_g|$ gives
\[
 L_s^*M_1L_s-1
 =\tfrac82\cdot\tfrac76\cdot\tfrac3{14}
   \langle\widehat\xi|\,|B_g|\,|\widehat\xi\rangle
 \le\frac{1+5/4}{7}=\frac9{28}.
\]
Idle contributes one since the empty row and column of $\Delta$ vanish. Thus $M_0=1+9/28$ is feasible in~\eqref{eq:query-comparison}. Theorem~\ref{thm:query-geometry} bounds the forward advantage for each of $P$ and $Q^{-1}=R$ by $9/28$, giving the claimed sum $9/14$.
\end{proof}

Thus the sum of the two one-sided quantum advantages can fail to bound the advantage against the composition at the same query budget. The tuple matrices still multiply. It is the passage to the two scalar advantages that loses information.{} In Part~II we use the weights from the classical proof before combining path amplitudes. Additional equations from the wiring will control their cross terms.

\section{From Classical to Quantum Comparisons}\label{sec:comparison}

Proposition~\ref{prop:composition-separation} shows that the two one-sided advantages alone can lose information needed for composition. We return to the underlying probabilities. When the cipher is sampled by choosing round tables, the samples that give any specified reply form a set of table assignments. Their indicator functions let us describe a query on the same space as the cipher. We first use this description to bound the error of a general comparison. For composition we will also require that the encoding preserve each reply separately.

\subsection{Common Weights as Squared Lengths}\label{sec:sample-projections}

In the introduction the vector $v_I$ had one coordinate per permutation. A single permutation may arise from many choices of the round tables. We now give each such choice its own coordinate. The inner products remain the same, and a condition on a particular table entry becomes a coordinate projection.

\begin{definition}[Realization vectors]\label{def:realization}
Let a private sample $\zeta$ from a finite space $\Omega_\lambda$ have probability $p_\zeta$ and determine a permutation $P_\zeta$ of law $\lambda$. Give the space $\C^{\Omega_\lambda}$ the orthonormal basis $|\zeta\rangle$. Its initial vector and the \emph{realization map} $u_\lambda\colon W_i\to\C^{\Omega_\lambda}$ are
\begin{equation}\label{eq:realization}
 e_\lambda=\sum_{\zeta}\sqrt{p_\zeta}\,|\zeta\rangle,\qquad
 u_\lambda(e_I)=\sum_{\zeta:\,I\subseteq P_\zeta}\sqrt{p_\zeta}\,|\zeta\rangle .
\end{equation}
We extend $u_\lambda$ linearly, so $u_\lambda(f)[\zeta]=\sqrt{p_\zeta}\,v_i(P_\zeta)^*f$.
\end{definition}

The vector $e_\lambda=u_\lambda(e_\varnothing)$ has norm one. For one matching, $\|u_\lambda(e_I)\|^2=K_\lambda(I)$. For two matchings, the common coordinates are precisely the samples realizing their union. Thus the same map realizes every entry of the moment matrix in~\eqref{eq:matching-union},
\begin{equation}\label{eq:realization-gram}
 \langle u_\lambda(e_I),u_\lambda(e_J)\rangle=K_\lambda(I\cup J),\qquad
 \|u_\lambda(f)\|^2=f^*H_{\lambda,i}f .
\end{equation}

For $p=(b,x)$ let $\Pi_{p,y}^\lambda$ project onto samples with $(P_\zeta)_b(x)=y$. These projections are mutually orthogonal and sum to the identity. Adding a pair retains just the samples with the prescribed answer,
\begin{equation}\label{eq:evaluated-answer}
 u_\lambda(e_{I+(x,y)_b})=\Pi_{p,y}^\lambda u_\lambda(e_I).
\end{equation}
A phase query assigns a sign to each of these subspaces. For $s=(p,\xi)$ put
\begin{equation}\label{eq:reply-projections}
 U_s^\lambda=\sum_y\chi_\xi(y)\Pi_{p,y}^\lambda,\qquad
 U_s^\lambda|\zeta\rangle=\chi_s(P_\zeta)|\zeta\rangle .
\end{equation}
With $U_\bot^\lambda=\Id$, the query extension~\eqref{eq:matching-query} therefore satisfies
\begin{equation}\label{eq:private-evaluation}
 u_\lambda(L_sf)=U_s^\lambda u_\lambda(f).
\end{equation}

\paragraph{Common weights from projections.}
Take $\lambda=\mu$ and compare with the uniform law. For a classical application of Lemma~\ref{lem:common-weights}, select a subset of the private samples realizing each matching. Let $\Pi_I^{\rm good}$ be the coordinate projection onto these samples in Definition~\ref{def:realization}, with $\Pi_\varnothing^{\rm good}=\Id$. We require that a sample selected for $I_y$ is selected for $I$ as well. Then
\begin{equation}\label{eq:sample-subprojection}
 \Pi_{I_y}^{\rm good}\preceq \Pi_I^{\rm good},\qquad \Pi_{I_y}^{\rm good}\Pi_{I_{y'}}^{\rm good}=0\quad(y\ne y').
\end{equation}
Indeed $\Pi_{I_y}^{\rm good}\preceq\Pi_{p,y}^\mu$, and the reply projections in~\eqref{eq:evaluated-answer} are orthogonal. Put $G(I)=\|\Pi_I^{\rm good} e_\mu\|^2$. Since $\Pi_I^{\rm good} e_\mu=\Pi_I^{\rm good}u_\mu(e_I)$, we have $G(I)\le K_\mu(I)$. The difference of the nested projections gives
\begin{equation}\label{eq:removed-subspace}
 G(I)-\sum_yG(I_y)=\left\|\left(\Pi_I^{\rm good}-\sum_y \Pi_{I_y}^{\rm good}\right)e_\mu\right\|^2 .
\end{equation}
The classical proof is now local. For each matching we check that $G(I)\le K_*(I)$. For each fresh point we bound the squared length in~\eqref{eq:removed-subspace} by $b_{|I|}K_*(I)$. Lemma~\ref{lem:common-weights} then bounds the advantage by the sum of the $b_i$ for any adaptive strategy.

\subsection{Comparison through a Common Reference}\label{sec:dual-sdp-template}

A bound on a single matching controls a squared length. By~\eqref{eq:quadratic-obligation}, a quantum comparison must also control the squared length of every linear combination. For instance, the two matchings $I,J$ of Example~\ref{ex:two-round-dephasing} give vectors of the same respective lengths under the real and ideal laws, but
\[
 \|u_\lambda(e_I+e_J)\|^2
 =K_\lambda(I)+K_\lambda(J)+2K_\lambda(I\cup J)
\]
differs between the experiments. The last term vanishes for Feistel and is positive for the uniform permutation.

In Theorem~\ref{thm:one-walsh} the two shift invariances gave a basis in which the comparison reduced to individual coefficients. Here we compare the two realization maps on a common reference space. Each experiment encodes the same reference vector in its own private space. A single update of the reference must approximate a query in both experiments, uniformly over the reference vectors at that step.

\begin{definition}[Common reference and encodings]\label{def:purified-ref}
A \emph{reference} consists of a finite-dimensional space $\mathcal R$ with subspaces $\mathcal R_0\subseteq\cdots\subseteq\mathcal R_q\subseteq\mathcal R$, a unit vector $e\in\mathcal R_0$, and contractions $B_s$ on $\mathcal R$ with $B_s\mathcal R_i\subseteq\mathcal R_{i+1}$ for $i<q$. Set $B_\bot=\Id$. An \emph{encoding} for $\lambda$ is a single contraction $E_\lambda\colon\mathcal R\to\C^{\Omega_\lambda}$ satisfying $E_\lambda e=e_\lambda$. It serves all query labels and levels.
\end{definition}

There are now two ways to act on $r\in\mathcal R_i$. We can encode $r$ and query the private sample, obtaining $U_s^\lambda E_\lambda r$. Or we can update $r$ and then encode it, obtaining $E_\lambda B_s r$. The operator norm of their difference measures the error uniformly on the unit ball of $\mathcal R_i$.

\begin{theorem}[Comparison through a common reference]\label{thm:common-walk}
Suppose $\mu,\nu$ have encodings on the same reference. For each law let
\begin{equation}\label{eq:common-error}
 \delta_i^\lambda=\max_{s\in\Lambda}
 \big\|(U_s^\lambda E_\lambda-E_\lambda B_s)|_{\mathcal R_i}\big\|.
\end{equation}
Then
\begin{equation}\label{eq:telescoping-dual-bound}
 \Adv_{\cD}^{\mathrm q}(\mu,\nu;q)
 \le 2\sum_{i=0}^{q-1}(\delta_i^\mu+\delta_i^\nu).
\end{equation}
\end{theorem}
\begin{proof}
Hybrid arguments also bound advantage by summing errors of encodings~\cite{carolan-majenz-compressed,alagic-2em}. Here we need a quadratic form on $W_i$ satisfying~\eqref{eq:query-comparison}. The same matching can arise in several orders, and the reference updates $B_s$ need not commute. Following one order would therefore make the reference vector depend on a choice that the matching does not record. Instead, for each $f\in W_i$ we minimize over a single $r\in\mathcal R_i$ that represents both $u_\mu(f)$ and $u_\nu(f)$ approximately.

The weights in the minimum serve two purposes. If we replace $f$ by $L_s f$ and $r$ by $B_s r$, the error $\|u_\lambda(f)-E_\lambda r\|$ can grow by at most $\delta_i^\lambda\|r\|$. We divide the squared error by the accumulated error bound so far, with a small positive offset to allow for zero error. As this denominator increases, the coefficient of $\|r\|^2$ decreases to absorb the cost of the next query. At the last level the form must dominate $\|u_\lambda(f)\|^2$ for either law. We therefore include a multiple of each of these squared lengths, which a query preserves.

Fix $\eta>0$ and put $t_i^\lambda=\eta+\sum_{j<i}\delta_j^\lambda$ and $T_\lambda=t_q^\lambda$. Summing over the two experiments, define
\begin{equation}\label{eq:reference-majorant}
 \begin{aligned}
 f^* M_i f
 &=\min_{r\in\mathcal R_i}\left\{
 a_i\|r\|^2+\sum_\lambda\left(
 \frac{\|u_\lambda(f)-E_\lambda r\|^2}{t_i^\lambda}
 +T_\lambda\|u_\lambda(f)\|^2\right)\right\},\\
 a_i&=1+\sum_\lambda(T_\lambda-t_i^\lambda).
 \end{aligned}
\end{equation}
Stack the squared norms in braces into one squared norm $\|Af+Br\|^2$, using the indicated positive weights. Minimization cancels the projection of $Af$ onto $\im B$. Thus
\begin{equation}\label{eq:eliminate-variable}
 f^*M_i f=\|(\Id-\Pi_{\im B})Af\|^2
\end{equation}
is a positive semidefinite form in $f$.

\emph{Terminal bound.}
At $i=q$ we have $a_q=1$. For either law, put $u=u_\lambda(f)$ and $T=T_\lambda$. Contractivity and Cauchy--Schwarz give
\[
 \|u\|^2\le(\|r\|+\|u-E_\lambda r\|)^2
 \le(1+T)\bigl(\|r\|^2+\|u-E_\lambda r\|^2/T\bigr).
\]
Since $1/(1+T)+T\ge1$, the expression in braces dominates $\|u\|^2$ for every $r$. By~\eqref{eq:realization-gram}, $M_q$ dominates both moment matrices.

\emph{Query bound.}
For the minimizer $r$ at $f$, use $B_s r$ as a trial vector at $L_s f$. Write $d=u_\lambda(f)-E_\lambda r$, $t=t_i^\lambda$ and $\delta=\delta_i^\lambda$. By~\eqref{eq:private-evaluation} the new residual is
\[
 U_s^\lambda d+(U_s^\lambda E_\lambda-E_\lambda B_s)r .
\]
Its squared norm divided by $t_{i+1}^\lambda=t+\delta$ is at most
\[
 \frac{(\|d\|+\delta\|r\|)^2}{t+\delta}
 \le\frac{\|d\|^2}{t}+\delta\|r\|^2.
\]
The last term in each summand of~\eqref{eq:reference-majorant} is unchanged by the unitary $U_s^\lambda$. Since $\|B_s r\|\le\|r\|$ and $a_i-a_{i+1}=\sum_\lambda\delta_i^\lambda$, the trial value is at most $f^*M_i f$. This is the desired inequality $L_s^*M_{i+1}L_s\preceq M_i$. It also holds for idle with zero residual increase.

\emph{Initial value.}
At $f=e_\varnothing$ use $r=e$. Both residuals vanish, so
\[
 M_0-1\le \sum_\lambda(T_\lambda-\eta)+\sum_\lambda T_\lambda
 =2\sum_{i=0}^{q-1}(\delta_i^\mu+\delta_i^\nu)+2\eta.
\]
Weak duality~\eqref{eq:query-gap} now bounds the advantage by $M_0-1$ for every $\eta>0$. Taking the infimum over $\eta$ proves the claim.
\end{proof}

The minimization constructs a comparison without choosing an order for the pairs in a matching. The trial vector $B_s r$ accounts for the next call even when successive reference updates do not commute. To apply the theorem it suffices to specify the encodings and bound the error of one update on each level.

\part{Eventual Security of XOR-Linear Networks}
\section{XOR-Linear Networks and Invariant Differences}\label{sec:stationary-networks}\label{sec:cpa-period}

Repeating a Feistel update that reads the first word and changes the second leaves the first word unchanged, however many independent functions we use. The alternating updates in Figure~\ref{fig:feistel-stationary} let each word influence the other. With more words, even a network that updates every word can leave their XOR unchanged.

We study a fixed wiring repeated with independent functions. To decide whether some fixed number of repetitions suffices for security, we track the difference between two states. If every stage preserves a common nonzero proper space of differences, repetition preserves it too. Section~\ref{sec:first-period} shows that this is the only obstruction to eventual security, even under quantum CCA.

\subsection{The Network Model}\label{sec:network-model}

Write a state in $X=V^d$ as a column of $d\ge2$ words, each in $V=\F^n$. A binary matrix acts on these words by XOR, so $Az$ stands for $(A\otimes\Id_n)z$. Equivalently, write the state as a $d\times n$ binary array. The same matrix $A$ acts on each of its $n$ columns.

For $U\le\F^d$, the space $U\otimes V$ consists of arrays whose columns all lie in $U$. A read matrix $P$ cannot distinguish two states that differ in $U\otimes V$ if $PU=\{Pu:u\in U\}$ is zero. We identify binary rows with linear forms on $\F^d$ in the given coordinates.

In the Feistel-like structures of Sun et al.~\cite{Sun24}, the update before the public permutation is $z\mapsto z+B^\top f(Az)$ with $AB^\top=0$. This condition leaves the value $Az$ unchanged, so the same update undoes itself. We use $P_t$ for the matrix that selects the arguments of $f_t$ and $Q_t$ for the matrix that distributes its output among the state words. The function may return a different number of words from the number it reads.

\begin{definition}[XOR-linear permutation network]\label{def:word-circuit}\label{def:elem-shear}\label{prop:stationary-norm}
An \emph{XOR-linear permutation network} $W$ consists of $L\ge1$ stages with nonzero read and write matrices
\[
 P_t\in\F^{s_t\times d},\qquad Q_t\in\F^{d\times r_t},
 \qquad P_tQ_t=0,\qquad t\in[L].
\]
For each word length $n\ge1$, sample independent uniform functions $f_t\colon V^{s_t}\to V^{r_t}$ once for all queries. In execution order the stages $1,\ldots,L$ give
\begin{equation}\label{eq:group-shear-def}
 S_t(z)=z+Q_tf_t(P_tz),\qquad
 W(n)=S_L\circ\cdots\circ S_1.
\end{equation}
\end{definition}

Since $P_tQ_t=0$, we have $P_tS_t(z)=P_tz$. A second application of $S_t$ uses the same function value and cancels the update. Hence $W(n)$ is a permutation with inverse $S_1\circ\cdots\circ S_L$. Write $\overleftarrow W$ for the reversed list. Then $\overleftarrow W(n)$ has the law of $W(n)^{-1}$. Consecutive stages with identical reads and writes merge into one stage by adding their functions. The sum of the independent uniform functions is uniform and independent of the other stages.

\paragraph{Stationary coordinates.}
A public linear layer can change which combinations of words the next stage reads. To express all reads in the original coordinates, we absorb the layers into the read and write matrices. For linear layers $A_0,\ldots,A_L\in\GL_d(\F)$ put $R_t=A_t\cdots A_0$. For stages $\widetilde S_t$ with matrices $\widetilde P_t,\widetilde Q_t$, define
\[
 P_t=\widetilde P_tR_{t-1},\qquad
 Q_t=R_{t-1}^{-1}\widetilde Q_t.
\]
Then $P_tQ_t=\widetilde P_t\widetilde Q_t$ and $S_t=R_{t-1}^{-1}\widetilde S_tR_{t-1}$. Hence
\begin{equation}\label{eq:stationary-pullback}
 A_L\widetilde S_L\cdots A_1\widetilde S_1A_0
 =R_L S_L\cdots S_1.
\end{equation}
By Lemma~\ref{lem:adv-affine}, removing $R_L$ preserves the distinguishing advantage. We call the resulting coordinates \emph{stationary}.

For the two updates $\sR,\sL$ of Example~\ref{ex:balanced-example}, the read and write pairs are $(e_1^\top,e_2)$ and $(e_2^\top,e_1)$, respectively. Here $e_i$ denotes the $i$th binary unit column.

\subsection{Security under Independent Repetition}\label{sec:network-repetition}
One \emph{period} is one execution of the fixed wiring $W$ in stationary coordinates. Each occurrence of a stage has its own independent uniform function, sampled once for all queries. Thus $W^j(n)$ composes $j$ independent samples of $W(n)$. More generally, the concatenation $AB$ executes $A$ followed by $B$, so $(AB)(n)$ has the law of $B(n)\circ A(n)$ with independent samples. Write $A[i:j]$ for stages $i$ through $j$ in order, with the empty list for $i>j$.

Equation~\eqref{eq:stationary-pullback} lets us remove a linear layer at the output of the entire computation. Removing it between copies can change the next read. For instance, two Feistel rounds with their swaps give $(\sR,\sL)$ in stationary coordinates. Repeating $\sR$ alone reads the same word twice and merges the two updates into one. We take $(\sR,\sL)$ as one period of two rounds.

\begin{definition}[Security for a fixed list]\label{def:security}
Fix a query model $(\mathrm m,\cD)$ and a stage list $A$ whose width and wiring are independent of $n$. We write $\mathsf{Sec}_{\cD}^{\mathrm m}(A)$ if the advantage is negligible for every polynomial query budget. Equivalently, for every pair of positive integers $a,c$,
\[
 \Adv_{\cD}^{\mathrm m}(A(n),n^a)\le n^{-c}
 \qquad\text{for all sufficiently large }n .
\]
\end{definition}

For $A=W^j$ we hold $j$ fixed as $n$ grows. Security persists when we append an independent period. Indeed, Lemma~\ref{lem:adv-affine}(ii) gives, for $n\ge2$,
\[
 \Adv_{\cD}^{\mathrm m}(W^{j+1}(n),n^a)
 \le\Adv_{\cD}^{\mathrm m}(W^j(n),2n^a)
 \le\Adv_{\cD}^{\mathrm m}(W^j(n),n^{a+1}).
\]

\subsection{Differences Preserved by Every Stage}\label{sec:period-conclusion}

Consider two states whose difference lies in $U\otimes V$. If a stage reads the same address on both states, it adds the same increment to each and their difference is unchanged. If the addresses differ, the difference can change. It still belongs to $U\otimes V$ whenever all possible writes lie in that space. Different stages may preserve the same space for different reasons.

\begin{definition}[Common invariant difference space]\label{def:period-invariant}
A nonzero proper subspace $U<\F^d$ is a \emph{common invariant difference space} of $W$ if
\begin{equation}\label{eq:period-invariant}
 U\subseteq\ker P_t\quad\text{or}\quad\im Q_t\subseteq U
 \qquad\text{for each stage $t$ of $W$}.
\end{equation}
\end{definition}

The invariant is membership in $U\otimes V$. In the geometric description of Part~I, this means that the indicator of $U\otimes V$ is fixed by the transpose of the difference matrix. The next lemma makes this connection precise.

\begin{lemma}[An obstruction to security]\label{lem:invariant-obstruction}
Let $0<U<\F^d$ and $j,n\ge1$. Write $\mathbf1_{U\otimes V}$ for the indicator of $U\otimes V$. Then
\[
 \begin{gathered}
 D_{W^j(n)}^\top\mathbf1_{U\otimes V}=\mathbf1_{U\otimes V}\\
 \Longleftrightarrow\quad U\text{ is a common invariant difference space of }W .
 \end{gathered}
\]
In this case
\begin{equation}\label{eq:period-invariant-adv}
 \Adv_+^{\mathrm{cl}}(W^j(n),2)
 \ge 1-\frac{2^{n\dim U}-1}{2^{dn}-1}.
\end{equation}
\end{lemma}

\begin{proof}
Fix a nonzero difference $a\in U\otimes V$. For any pair of inputs with difference $a$, the two cases of~\eqref{eq:period-invariant} preserve membership in $U\otimes V$ stage by stage. Under a uniform permutation the output difference is uniform on $X^\circ$. Testing membership with two forward calls therefore gives~\eqref{eq:period-invariant-adv}.

For the equivalence, consider the action of one stage on an arbitrary difference $a$. Put $H=(\ker P)\otimes V$ and $M=(\im Q)\otimes V$. Equal addresses give identical increments, and unequal addresses give independent uniform increments in $M$. Thus
\begin{equation}\label{eq:stage-difference}
 D_{P,Q}[\cdot,a]=
 \begin{cases}
 \Unif(\{a\})&a\in H,\\
 \Unif(a+M)&a\notin H .
 \end{cases}
\end{equation}
Since $M\subseteq H$, this is an orthogonal projection. It fixes each coordinate in $H$ and averages over disjoint cosets outside $H$. The transition depends only on the incoming difference, so independence gives the product of these projections in stage order.

A product of orthogonal projections fixes a vector precisely when each factor fixes it. Indeed, equality of the initial and final norms forces equality at every step. Apply this to the transposed product and the indicator of $U\otimes V$. If $U\not\subseteq\ker P$, some $a\in U\otimes V$ lies outside $H$. The average at that coordinate is one only if $a+M\subseteq U\otimes V$, which gives $\im Q\subseteq U$. Conversely either condition in~\eqref{eq:period-invariant} makes the indicator constant on each averaging class.
\end{proof}

\subsection{A Graph Criterion for Invariant Differences}\label{sec:stage-graph}

The definition quantifies over subspaces of $\F^d$, but the wiring gives a shorter test. Whenever a stage detects a difference in an invariant space $U$, its entire write space must lie in $U$. A second stage that reads any part of this write must then have its write space in $U$ as well. A directed graph records these implications.

\begin{definition}[Read span, write span and stage graph]\label{def:stage-graph}
For a set $I$ of positions, its \emph{read span} and \emph{write span} are
\[
 R_I=\sum_{i\in I}\operatorname{row}(P_i),
 \qquad
 \sum_{i\in I}\im Q_i ,
\]
respectively. A span is \emph{full} if its dimension is $d$. The \emph{stage graph} of $W$ has one vertex per position and the directed edges
\begin{equation}\label{eq:stage-edge}
 i\longrightarrow j\qquad\Longleftrightarrow\qquad P_jQ_i\ne0 .
\end{equation}
\end{definition}

An edge records a possible influence of one stage on another. The graph concerns positions in a period, so $i>j$ is allowed. In that case the write can affect the read in the next period. There are no loops because $P_iQ_i=0$. The graph is \emph{strongly connected} if every vertex can reach every other vertex by directed edges.

\begin{lemma}[Graph criterion]\label{lem:stage-graph}
The wiring $W$ has no common invariant difference space if and only if its read and write spans are full and its stage graph is strongly connected.
\end{lemma}
\begin{proof}
If the reads fail to span, a line in their common kernel is invariant. If the writes fail to span, their span is itself nonzero and invariant. If the graph is not strongly connected, take a nonempty proper set $S$ with no edge leaving it, for instance the set reachable from a vertex that cannot reach every other vertex. Put
\[
 U=\sum_{i\in S}\im Q_i .
\]
The space $U$ is nonzero. Every $P_j$ outside $S$ annihilates $U$ by~\eqref{eq:stage-edge}. Since there is such a $j$ and its read is nonzero, $U$ is proper. Inside $S$ the writes belong to $U$ by construction. This gives~\eqref{eq:period-invariant}.

Conversely, suppose that both spans are full and the graph is strongly connected. If a common invariant difference space $U$ existed, some $P_i$ would detect it by full read span. Thus $\im Q_i\subseteq U$. For every edge $i\to j$, the condition $P_jQ_i\ne0$ would then give $P_jU\ne0$ and hence $\im Q_j\subseteq U$. Following directed paths shows that $U$ contains every write, contradicting full write span.
\end{proof}

\begin{example}[Alternating updates]\label{ex:stage-graph}
For $W=(\sR,\sL)$ both coordinate forms are read and both coordinate lines are written. Each write affects the other read, so the graph has both arrows between its two vertices. If we run two such pairs on disjoint pairs of words, both spans remain full on four words. The two components now have no edge between them, and the difference space supported on the first pair is invariant.
\end{example}

Reordering the stages only relabels the graph and preserves both spans. In particular, reversal and cyclic shifts preserve the absence of a common invariant difference space. The order still matters for the number of periods needed, since a write can affect only subsequent reads.

\section{A Common Criterion for Eventual Security}\label{sec:first-period}

A wiring $W$ can give classical CPA security after repetition only if it has no common invariant difference space (Lemma~\ref{lem:invariant-obstruction}). Negating~\eqref{eq:period-invariant} gives the following necessary condition on a single period.
\begin{equation}\label{eq:period-escape}
 \text{for each }0<U<\F^d\text{ there is a stage }t
 \text{ with }P_t U\ne0\text{ and }\im Q_t\not\subseteq U .
\end{equation}
For each $U$, the \emph{same} stage must detect a difference in $U$ and be able to write outside $U$. The condition makes no reference to the query model. Our quantum lifting theorem shows that it already suffices for security against adaptive quantum queries in both directions.

\begin{theorem}[Eventual security of XOR-linear networks]\label{thm:universal-periods}
Fix a wiring $W$ of $L$ stages on $d\ge2$ words. Use independent uniform functions at every occurrence and put $\rho=\min\{d,L\}$.
\begin{enumerate}[label=(\roman*)]
\item If~\eqref{eq:period-escape} fails, let $U$ be a common invariant difference space. For every $r,n\ge1$,
\[
 \Adv_+^{\mathrm{cl}}(W^r(n),2)
 \ge 1-\frac{2^{n\dim U}-1}{2^{dn}-1}.
\]
\item If~\eqref{eq:period-escape} holds, then for every $n\ge1$ and integer $q\ge0$,
\begin{equation}\label{eq:universal-round-adv}
 \Adv_\pm^{\mathrm q}(W^{2\rho}(n),q)
 \le 32\sqrt{\rho L+2L+2^{2L}}\;q^{3/2}2^{-n/2}.
\end{equation}
At each call the adversary may choose the direction in superposition.
\end{enumerate}
\end{theorem}

Lemma~\ref{lem:invariant-obstruction} proves part~(i). For part~(ii) we bound the advantage for a network with a repeated core (Theorem~\ref{lem:period-quantum}) and locate such a core inside $2\rho$ periods in Section~\ref{sec:period-search}. For fixed wiring,~\eqref{eq:universal-round-adv} requires $\Omega_W(2^{n/3})$ queries for constant advantage.

\begin{corollary}[Classical and quantum security under repetition]\label{cor:eventual}
For any one of classical CPA, classical CCA, Q2-CPA and Q2-CCA, call $W$ \emph{eventually secure} if some fixed positive number of periods gives security in the sense of Definition~\ref{def:security}. The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $W$ is eventually secure in at least one of the four models.
\item The read and write spans of $W$ are full and its stage graph is strongly connected.
\item $W$ is secure at $2\rho$ periods in all four models, where $\rho=\min\{d,L\}$.
\end{enumerate}
\end{corollary}
\begin{proof}
Every model permits two classical forward queries. If (ii) fails, Lemma~\ref{lem:stage-graph} and Theorem~\ref{thm:universal-periods}(i) give advantage tending to one at every fixed depth, ruling out (i). If (ii) holds, the graph criterion gives~\eqref{eq:period-escape}. Theorem~\ref{thm:universal-periods}(ii) then gives negligible advantage for polynomially many queries under Q2-CCA, which includes the other three models. This proves (iii), which implies (i).
\end{proof}

Thus classical CPA security at \emph{any} fixed number of periods implies quantum CCA security at $2\rho$ periods. Two rank computations and a graph search decide whether the wiring admits this lift. The first secure period can still differ between models. For $(\sR,\sL)$, Example~\ref{ex:stage-graph} gives (ii). One period leaves the dependence of Example~\ref{ex:two-round-dephasing}. Four periods, or eight rounds, suffice for quantum CCA by the theorem. Part~III determines the minimum number of individual Feistel rounds.

\subsection{Path Recovery in the Quantum Security Proof}\label{sec:rank-transfer}

A matching specifies the endpoints of each evaluation. The private register of the network stores one table per stage. Applying the quantum comparison of Part~I requires us to represent the matching in these tables and bound the change in its representation under one query.

The construction is simplest with two extra periods. In execution order the three lists of stages are
\begin{equation}\label{eq:three-lists}
 \underbrace{W^\rho}_{\text{entrance}}\quad
 \underbrace{W\,W}_{\text{core}}\quad
 \underbrace{W^\rho}_{\text{exit}} .
\end{equation}
Applying the entrance to a plaintext and the inverse exit to its ciphertext fixes both endpoints of a path through the core. To represent this pair we choose one address and value in each core table consistent with these endpoints. Several paths must then share the same tables.

\paragraph{Recovery of the recorded pairs.}
In a classical Feistel proof, two paths that use the same address can invalidate a count based on independent table values~\cite[Lemma~9 and Theorem~7]{maurer-systems}. A quantum encoding must meet a further requirement. Even at distinct addresses, entries from different paths can form another path. Once the row labels are removed, the tables alone may no longer identify the original pairs. This is the over-recording problem of Huang et al.~\cite[Section~3.2]{huang-feistel-tools}.

Repeated reads help with both tasks. In Feistel, let $a_j$ and $z_j$ be the address and value in round $j$. The identity $a_3=a_1+z_2$ explains the two uses of the second write. In the forward direction, the value $z_2$ carries the effect of the second read to the third address. In the reverse direction, the first and third addresses determine $z_2$. Substituting the second entry of a different path can therefore work only if its value agrees. Sections~\ref{sec:classical-security} and~\ref{sec:repeated-reads} develop these two observations for general wiring.

\paragraph{Erasure of a recorded value.}
A second XOR query can uncompute an answer. If it uncomputes only part of the answer, a cell can disappear while the record still carries information about the pair~\cite[ePrint, discussion after Definition~4.27]{carolan}. Erasing a cell adds the amplitudes of its possible values. A later address often restricts the number of values in this sum. For the last write there is no later address, so we instead bound the sum by the squared linear correlations of the outer permutation.

Section~\ref{sec:quantum-security} combines these estimates. At a fresh point the loss of common probability mass in the classical proof bounds the squared error of recording a path. At a recorded point we also account for erasure. With $k-1$ other records, both squared errors are $O_W(k2^{-n})$ in the range where~\eqref{eq:universal-round-adv} is nontrivial. Theorem~\ref{thm:common-walk} adds the error norms over the queries. The resulting dependence on $q$ follows from
\[
 \sum_{k=1}^q\sqrt{k2^{-n}}\le q^{3/2}2^{-n/2}.
\]
The two complete periods in the core of~\eqref{eq:three-lists} repeat every read. Only a set of reads spanning the input is needed. This observation will let us choose the boundaries inside periods and save two periods in Section~\ref{sec:period-search}.

\subsection{Input Forms Inherited by a Read}\label{sec:inherited-inputs}

The outer lists in~\eqref{eq:three-lists} distribute prescribed inputs over possible endpoints of the core. To study this distribution we trace the dependence of each table address on the input. For a list $A$ of $\ell$ stages, let $a_t(x)$ be the address read at stage $t$ on input $x$ and $z_t(x)$ the value returned. Expanding~\eqref{eq:group-shear-def} gives
\begin{equation}\label{eq:cpa-stage}
 \begin{aligned}
 a_t(x)&=P_t x+\sum_{j<t}P_tQ_jz_j(x),&
 z_t(x)&=f_t(a_t(x)),\\
 A(n)(x)&=x+\sum_{t=1}^{\ell}Q_tz_t(x).
 \end{aligned}
\end{equation}
The first term of $a_t(x)$ reads the forms in $\operatorname{row}(P_t)$ directly from $x$. To compute a term with $P_tQ_j\ne0$ we also need the forms that determine the earlier address $a_j(x)$.

This distinction makes the order of the stages relevant. An edge of the stage graph can cross a period boundary, but in a finite list only earlier occurrences can contribute to the address at $t$.

\begin{definition}[Predecessors and inherited input space]\label{def:inherited-space}
The predecessors of occurrence $t$ are the earlier occurrences $j$ whose writes can affect its address. The \emph{inherited input space} $H_t$ is given recursively by
\begin{equation}\label{eq:inherited-space-def}
 J_t=\{j<t:P_tQ_j\ne0\},
 \qquad H_t=\operatorname{row}(P_t)+\sum_{j\in J_t}H_j .
\end{equation}
\end{definition}

Thus $H_t$ is the span of the reads reached by following predecessors backwards, including the initial read at $t$. If two inputs agree on all forms in $H_t$, induction in~\eqref{eq:cpa-stage} gives equal addresses and equal table values at $t$ for every choice of the functions.

When the inherited forms span the whole input space, they separate every pair of distinct inputs. If those inputs also reach distinct addresses, the table supplies an independent value for each of them. To realize arbitrary output displacements using these values, the corresponding writes must together span all $d$ words.

\begin{definition}[Full stages and the rank test]\label{def:full-stage-test}
A stage $t$ is \emph{full} if $\dim H_t=d$. Concatenate the write columns of the full stages, in order, to form $C_A$. The \emph{rank test} is
\begin{equation}\label{eq:cw-def}
 C_A=[\,Q_t:\dim H_t=d\,],\qquad
 F(A)\quad\Longleftrightarrow\quad\rk_{\F} C_A=d .
\end{equation}
The empty matrix has rank zero.
\end{definition}

The matrix $C_A$ depends only on the wiring. Full rank ensures that the writes have enough independent directions. It does not prevent two inputs from reaching the same address for particular table values. Section~\ref{sec:tuple-comparisons} bounds the probability of these coincidences.

\begin{example}[The first full writes in Feistel]\label{ex:three-period-tests}
In the list $(\sR,\sL,\sR)$ on input $(a,u)$ the addresses are
\[
 a_1=a,\qquad a_2=u+z_1,\qquad a_3=a+z_2 .
\]
The first stage reads only $a$. The second reads $u$ and inherits $a$ through $z_1$. The third inherits both forms through $z_2$. Thus the full stages in two rounds write only the first word. In three rounds they give $C_A=[e_1\ e_2]$, of rank two.
\end{example}

\subsection{Growth of the Inherited Spaces}\label{sec:period-proof}

To relate the graph criterion to the rank test, we trace a read backwards through successive periods. As long as its inherited space is proper, an earlier write supplies a new input form. The edge that identifies this write will also constrain paths in Section~\ref{sec:mixed-rows}.

\begin{lemma}[A write detected by a set of reads]\label{lem:outside-write}
Let $S$ be a nonempty proper subset of the positions of $W$. If the stage graph is strongly connected, there are $i\notin S$ and $j\in S$ with $P_jQ_i\ne0$. If in addition $W$ has no common invariant difference space and $R_S$ is proper, one can choose $i$ with $\operatorname{row}(P_i)\not\subseteq R_S$.
\end{lemma}
\begin{proof}
For the first assertion follow a directed path from outside $S$ into $S$ and take its first entering edge. For the second take $U=\bigcap_{j\in S}\ker P_j$, the differences missed by all reads in $S$. Since every read is nonzero, $0<U<\F^d$. By~\eqref{eq:period-escape} some $i$ detects a difference in $U$ and writes outside $U$. The first property gives a row of $P_i$ outside $R_S$, so $i\notin S$. The second gives $P_jQ_i\ne0$ for some $j\in S$.
\end{proof}

For a binary row space $H$ write $HQ_t=\{hQ_t:h\in H\}$. Tracing the forms of $H$ through a preceding copy of $W$ brings in at least the reads of the stages whose writes affect $H$. Put
\begin{equation}\label{eq:period-expansion}
 \mathcal E_W(H)=H+\sum_{t:\,HQ_t\ne0}\operatorname{row}(P_t).
\end{equation}

\begin{lemma}[Full rank within $\rho$ periods]\label{lem:period-growth}
Suppose $W$ has no common invariant difference space. For each position $t$, let $H_t^{(r)}$ denote the inherited space at its last occurrence in $W^r$. Then
\begin{equation}\label{eq:period-growth}
 H_t^{(r+1)}\supseteq\mathcal E_W(H_t^{(r)}),
 \qquad \dim H_t^{(r)}\ge\min\{r,d\}.
\end{equation}
Every stage of the last period in $W^\rho$ is full. In particular $F(W^\rho)$ and $F(\overleftarrow{W^\rho})$ hold.
\end{lemma}
\begin{proof}
Every inherited space is $R_S$ for the set $S$ of positions reached by tracing predecessors. If it is proper, then $S$ is proper by Lemma~\ref{lem:stage-graph}. Lemma~\ref{lem:outside-write} gives an $i$ with $R_S Q_i\ne0$ and a new read form outside $R_S$. Hence $\mathcal E_W(R_S)$ strictly contains $R_S$.

Prepend $W$ to $W^r$. If $H_t^{(r)}Q_i\ne0$, some read $P_j$ reached by tracing backwards from $t$ has $P_jQ_i\ne0$. The new occurrence of $i$ precedes this read. It is therefore among its predecessors. This proves the inclusion in~\eqref{eq:period-growth}. The initial read is nonzero, so the dimension bound follows by induction.

There is also a bound in terms of $L$. Starting from $\operatorname{row}(P_t)$, every strict expansion adds at least one dimension and the read space of at least one previously unrepresented position. After $\rho-1$ expansions either the dimension is $d$ or the reads of all $L$ positions are included. By Lemma~\ref{lem:stage-graph} both cases give
\begin{equation}\label{eq:growth-iterations}
 \mathcal E_W^{\rho-1}(\operatorname{row}(P_t))=\F^{1\times d}.
\end{equation}
By~\eqref{eq:period-growth}, the inherited space at the last occurrence of $t$ contains the left side of~\eqref{eq:growth-iterations}. Thus every stage of the last period is full. Its writes span $\F^d$ by Lemma~\ref{lem:stage-graph}, giving $F(W^\rho)$. Reversal preserves the graph criterion, so the same argument gives $F(\overleftarrow{W^\rho})$.
\end{proof}

\section{Security Bounds from the Classical Rank Test}\label{sec:classical-security}

For a fixed list $A$, the rank test of Section~\ref{sec:inherited-inputs} characterizes classical CPA security. We prove this by counting the table assignments that map a given tuple of plaintexts to prescribed ciphertexts. The count has to distinguish two reasons for sharing a table cell. Some inputs must share a cell for every choice of the functions. Others happen to meet at the same address for the particular functions sampled.

\subsection{Counting Table Assignments for Prescribed Outputs}\label{sec:tuple-comparisons}

Two Feistel inputs $(a,u)$ and $(a,u')$ share the first value $f_1(a)$. Treating it as two independent values would give the wrong joint distribution. For a general list $A$, the inherited space $H_t$ identifies the values that must be shared at stage $t$.

\paragraph{Inputs with a common label.}
Choose a matrix $B_t$ whose rows form a basis of $H_t$ in~\eqref{eq:inherited-space-def}. We call $B_t x$ the \emph{label} of input $x$ at stage $t$. By the recursion for $H_t$,
\begin{equation}\label{eq:label-equality}
 B_t x=B_t x'
 \quad\Longleftrightarrow\quad
 P_t x=P_t x'\ \text{ and }\ B_jx=B_jx'\ \text{for every }j\in J_t .
\end{equation}
Induction in~\eqref{eq:cpa-stage} now shows that equal labels give the same address and hence the same table value for every choice of the functions. At a full stage $B_t$ is invertible, so distinct inputs have distinct labels. Even then, particular choices of earlier table values can send different labels to the same address.

\paragraph{Equations for the outputs.}
Fix distinct inputs $\mathbf x=(x_1,\ldots,x_k)$. For each distinct label $l=B_t x_i$ at stage $t$, introduce one variable $z_{t,l}\in V^{r_t}$. Initially choose all these variables independently and uniformly. The address in row $i$ and the displacement of that row are then
\begin{equation}\label{eq:label-fibres}
 a_{t,i}=P_t x_i+\sum_{j\in J_t}P_tQ_j z_{j,B_j x_i},\qquad
 (D_{\mathbf x}z)_i=\sum_{t=1}^\ell Q_t z_{t,B_t x_i}.
\end{equation}
Thus the prescribed outputs $\mathbf y$ impose the linear equations $D_{\mathbf x}z=\mathbf x+\mathbf y$. The binary matrix $D_{\mathbf x}$ has $d$ rows per input. When several inputs share a label at $t$, the same variable contributes through $Q_t$ to each of their row blocks.

Let $\mathcal G_A(\mathbf x)$ be the event that distinct labels reach distinct addresses at every stage. This \emph{address test} applies both to sampled tables and to the variables in~\eqref{eq:label-fibres}. By~\eqref{eq:label-equality}, on this event labels correspond bijectively to the addresses used at each stage.

To bound the probability of a collision after prescribing the outputs, we need to know which label variables remain uniform. We reserve enough variables to satisfy the equations and leave the others free.

\begin{lemma}[Uniform coordinates under linear constraints]\label{lem:free-coordinates}
Let $z$ be a vector of independent uniform words in $V$ and let $D$ be a binary matrix with $s$ rows. Suppose the columns indexed by a set of reserved coordinates have rank $s$. Then $\Pr[Dz=w]=2^{-ns}$ for every $w\in V^s$. Conditional on $Dz=w$, the coordinates outside the reserved set remain independent and uniform.
\end{lemma}
\begin{proof}
Let $R$ be the reserved set and $F$ its complement. Write $z=(z_R,z_F)$ and $D=[D_R\ D_F]$ in the same order. For fixed $z_F=b$, the equation is $D_R z_R=w+D_F b$. Since $D_R$ has rank $s$, this equation has $2^{n(|R|-s)}$ solutions for every $b$. Thus
\[
 \Pr[Dz=w\mid z_F=b]=\frac{2^{n(|R|-s)}}{2^{n|R|}}=2^{-ns}.
\]
Averaging over $b$ gives the first assertion. Since this conditional probability is independent of $b$, conditioning on $Dz=w$ leaves the joint law of $z_F$ unchanged.
\end{proof}

\begin{lemma}[Address collisions for an additional input]\label{lem:new-label-addresses}
Consider $k$ distinct inputs to a list of $a\ge1$ stages. Suppose their label variables at the nonfull stages strictly before $a$ are jointly uniform. For an additional distinct input $x$, assign independent uniform values to its new labels, independently of the old variables. The probability that there exist an old input $x'$ and a stage at which $x$ and $x'$ have different labels but the same address is at most $(a-1)k2^{-n}$.
\end{lemma}
\begin{proof}
Compare $x$ with an old input $x'$ at a stage $t$ where their labels differ. The address difference is
\begin{equation}\label{eq:label-difference}
 P_t(x+x')+\sum_{j\in J_t}P_t Q_j\bigl(z_{j,B_jx}+z_{j,B_jx'}\bigr).
\end{equation}
If all predecessor labels agree, every term in the sum vanishes and $P_t(x+x')\ne0$ by~\eqref{eq:label-equality}. In particular, a collision of different labels cannot occur at the first stage.

Otherwise we can isolate one uniform value in~\eqref{eq:label-difference}. If a predecessor $j$ is full, $B_jx$ is a new label and its value is independent of every other term in the sum. If all predecessors are nonfull, their old variables are jointly uniform by hypothesis since $j<t\le a$. Choose a predecessor where the two labels differ. Its two values are distinct variables, and either is independent of the other terms.

Condition on all the other variables in the sum. The address difference is uniform on a translate of $(\im(P_tQ_j))\otimes V$. It vanishes with probability at most $2^{-n\rk(P_tQ_j)}\le2^{-n}$ because $j\in J_t$. A union bound over the $k$ old inputs and the stages $2\le t\le a$ gives the claim.
\end{proof}

We can now compare the two ways of sampling the values. For a fixed tuple of outputs, every assignment that passes the address test has the same probability under both descriptions.

\begin{lemma}[Probability of prescribed outputs]\label{lem:outer-domination}
Let $A$ have $\ell\ge1$ stages. For a tuple $\mathbf x$ of $k$ distinct inputs and arbitrary $\mathbf y\in X^k$,
\begin{equation}\label{eq:outer-domination}
 \Pr[\mathcal G_A(\mathbf x),\,A(n)(\mathbf x)=\mathbf y]
 =\Pr_z[\mathcal G_A(\mathbf x),\,D_{\mathbf x}z=\mathbf x+\mathbf y].
\end{equation}
If $F(A)$ holds, the common probability is at most $|X|^{-k}$. For $k\ge1$ and any rank, removing one input to obtain $\mathbf x'$ gives
\begin{equation}\label{eq:outer-mark}
 \Pr[\mathcal G_A(\mathbf x'),\,\neg\mathcal G_A(\mathbf x)]
 \le(\ell-1)(k-1)2^{-n}
\end{equation}
under the network law.
\end{lemma}
\begin{proof}

Let $m_t$ be the number of labels at $t$ and write $r_t$ for its number of output words. On the address test, each assignment of $z$ prescribes $m_t$ distinct cells in table $t$. Induction in~\eqref{eq:label-fibres} gives the prescribed paths for every sample satisfying these assignments. Conversely, the tables and inputs determine all path values. Hence distinct assignments on the test specify disjoint sets of samples.

In the private register of~\eqref{eq:realization}, take the uniform unit vector over the samples for each such assignment. These vectors are orthonormal. The coefficient of $e_{\law(A(n))}$ on each of them is
\[
 \left(\prod_t 2^{-nr_t m_t}\right)^{1/2},
\]
since all unconstrained cells are free. The map taking each passing assignment to its unit vector is therefore an isometry on their span. For each assignment the squared coefficient is precisely its product probability under the independent label variables. Summing these squared coefficients over the passing assignments satisfying $D_{\mathbf x}z=\mathbf x+\mathbf y$ proves~\eqref{eq:outer-domination}.

Under $F(A)$ the variables at full stages appear in separate rows for distinct inputs. Restricting $D_{\mathbf x}$ to these variables gives $k$ diagonal blocks $C_A$, each of rank $d$. By Lemma~\ref{lem:free-coordinates}, the endpoint equations alone have probability $2^{-ndk}=|X|^{-k}$.

For the deletion bound, sum~\eqref{eq:outer-domination} over all $\mathbf y$. At every rank, the two laws give the same probability of passing the address test. If $\mathbf x$ passes, so does the shorter tuple $\mathbf x'$. Moreover, deleting the variables used only by the removed input leaves the product law for $\mathbf x'$. Taking the difference of the two success probabilities therefore gives
\[
 \Pr[\mathcal G_A(\mathbf x'),\,\neg\mathcal G_A(\mathbf x)]
 =\Pr_z[\mathcal G_A(\mathbf x'),\,\neg\mathcal G_A(\mathbf x)] .
\]
On the right a new collision must involve the deleted input. Apply Lemma~\ref{lem:new-label-addresses} with $\ell$ stages and $k-1$ old inputs.
\end{proof}

For use in both query models, write
\begin{equation}\label{eq:classical-network-weight}
 G_A(\mathbf x,\mathbf y)=\Pr[\mathcal G_A(\mathbf x),\,A(n)(\mathbf x)=\mathbf y].
\end{equation}
For fixed $\mathbf x$ these weights form a subprobability distribution on output tuples. Under $F(A)$ each weight is at most $|X|^{-k}$. In the classical LP we sum over possible replies. In~\eqref{eq:outer-product-mass} the same bound lets us average over independent uniform endpoints in the quantum proof.

\subsection{A Rank Criterion for Classical CPA Security}\label{sec:cl-opt}\label{sec:cpa-criterion}

Chen et al.~\cite{Chen26} combine diffusion and the rank of the round-function outputs to give sufficient round counts for extended generalized Feistel networks. For a fixed list, the writes of the full stages alone decide classical CPA security.

\begin{theorem}[Classical CPA rank criterion]\label{thm:cl-prp-rank}
For a list $A$ of $\ell$ stages, the following bounds hold for all $n\ge1$. Put $r=\rk_{\F} C_A$.
\begin{enumerate}[label=(\roman*)]
\item If $r=d$, then for every $q\ge0$,
\begin{equation}\label{eq:copy-cl-cpa}
 \Adv_+^{\mathrm{cl}}(A(n),q)\le \frac{\ell-1}{2^n}\binom q2 .
\end{equation}
\item If $r<d$, a fixed set of $2^d$ plaintexts gives
\begin{equation}\label{eq:prp-rank-iff}
 \Adv_+^{\mathrm{cl}}(A(n),2^d)
 \ge 1-\frac{2^{rn}}{2^{dn}-2^d+1}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Full rank.}

List the pairs of $I$ in any order as $(\mathbf x,\mathbf y)$ and set $G(I)=G_A(\mathbf x,\mathbf y)$. This is the squared norm of the projection of $e_{\law(A(n))}$ onto samples realizing $I$ and passing $\mathcal G_A(\mathbf x)$. By Lemma~\ref{lem:outer-domination},
\[
 G(I)\le K_{A(n)}(I),\qquad G(I)\le|X|^{-k}\le K_*(I)
 \qquad(k=|I|).
\]

Deleting a pair preserves the address test on the remaining inputs, so~\eqref{eq:sample-subprojection} holds. For a fresh input $x$ we must bound the part of $G(I)$ that is lost when we extend the matching by one pair. In the notation of~\eqref{eq:removed-subspace}, this is a squared length. We compute it using the label variables.

Keep the old label variables and adjoin independent uniform variables for each new label of $x$. Equation~\eqref{eq:label-fibres} determines its output $y$. If the address test still holds then all rows are realized by some tables, so the output is unused by bijectivity. Conversely each assignment counted by a child weight arises this way, with the same product weight. Consequently
\[
 G(I)-\sum_y G(I+(x,y)_+)
 =\Pr_z[D_{\mathbf x}z=\mathbf x+\mathbf y,\ \mathcal G_A(\mathbf x),\
                                      \neg\mathcal G_A(\mathbf x,x)] .
\]
A new collision on the right must involve $x$. To bound its probability, keep the old output equations but drop the requirement that the old addresses pass the test. The columns for the full stages have rank $dk$ as in Lemma~\ref{lem:outer-domination}. Lemma~\ref{lem:free-coordinates} therefore gives
\[
 \Pr_z[D_{\mathbf x}z=\mathbf x+\mathbf y]=|X|^{-k}.
\]
Conditional on these equations, the old label variables at nonfull stages remain jointly uniform. The variables for new labels are independent of the equations. Applying Lemma~\ref{lem:new-label-addresses} under this conditional law and multiplying by the displayed probability bounds the loss by
\[
 |X|^{-k}(\ell-1)k2^{-n}\le K_*(I)(\ell-1)k2^{-n}.
\]
Lemma~\ref{lem:common-weights} gives~\eqref{eq:copy-cl-cpa} after summing over $k<\min(q,|X|)$.

\emph{Deficient rank.}
Fix $\delta\in V^\circ$ and query the cube $U=\{u\otimes\delta:u\in\F^d\}$. At a nonfull stage $t$, a nonzero $u_t\in\ker B_t$ pairs $x\in U$ with $x+u_t\otimes\delta$. The two inputs have the same table value, so $\sum_{x\in U}z_t(x)=0$. The pairing can be chosen separately at each stage. Also $\sum_{x\in U}x=0$, since $d\ge2$. For any realization $E$ of $A(n)$, equation~\eqref{eq:cpa-stage} now gives
\[
 \sum_{x\in U}E(x)=\sum_{t:\,\dim H_t=d}Q_t\sum_{x\in U}z_t(x)
 \ \in\ (\im C_A)\otimes V.
\]
Test this membership. In the ideal tuple matrix the column indexed by $U$ in any order is uniform on distinct outputs. For each choice of all but one coordinate, there are $2^{dn}-2^d+1$ completions. The test accepts only those whose remaining coordinate lies in a particular coset of $(\im C_A)\otimes V$. This gives at most $2^{rn}$ accepting completions and proves~\eqref{eq:prp-rank-iff}.
\end{proof}

\begin{corollary}[Classical CPA security and fixed tuples]\label{cor:cpa-period}\label{cor:rank-tuple}
Classical CPA security of a fixed list $A$ of $\ell$ stages is equivalent to $F(A)$. Extend each tuple column by zero on outputs with repeated entries. Under $F(A)$, for $0\le h\le |X|$ and $\mathbf x\in X^h_{\ne}$,
\begin{equation}\label{eq:rank-tuple}
 \TV\bigl(K_{A(n)}^{(h)}[\cdot,\mathbf x],\pi\bigr)
 \le\frac{\ell-1}{2^n}\binom h2
 \qquad\text{for }\pi=\Unif(X^h_{\ne})\text{ or }\Unif(X^h).
\end{equation}
\end{corollary}
\begin{proof}
The upper bound of Theorem~\ref{thm:cl-prp-rank} is negligible for polynomial $q$. At deficient rank the lower bound tends to one with $2^d$ queries. Querying the fixed tuple and using the optimal decision rule gives the distance to $\Unif(X^h_{\ne})$. For $\Unif(X^h)$ use the last assertion of Lemma~\ref{lem:common-weights}, since the proof gave $G(I)\le |X|^{-|I|}$.
\end{proof}

\subsection{Classical CCA by Independent Composition}\label{sec:cl-dual}\label{sec:cca-two-copies}

Classical CCA security requires CPA security in each direction. For a sufficient condition we split the network into two independent lists, possibly of different lengths. The composition result of Maurer, Pietrzak and Renner~\cite[Corollary~5]{MPR07} uses the forward tuple estimate for the first list and the inverse tuple estimate for the second.

\begin{corollary}[The two classical ranks]\label{cor:cca-test}
Classical CCA security of a fixed list $A$ requires $F(A)$ and $F(\overleftarrow A)$. For a period $W$ of length $L$, suppose $F(W^i)$ and $F(\overleftarrow{W^j})$ hold for positive integers $i,j$. Then
\begin{equation}\label{eq:copy-cl-cca}
 \Adv_\pm^{\mathrm{cl}}(W^{i+j}(n),q)
 \le \frac{(i+j)L-2}{2^n}\binom q2 .
\end{equation}
\end{corollary}
\begin{proof}
Restrict to forward queries and then to inverse queries for necessity. For sufficiency take independent $P\sim W^i(n)$ and $Q\sim W^j(n)$ in Lemma~\ref{lem:period-classical}. Apply Corollary~\ref{cor:rank-tuple} to $P$ and $Q^{-1}$. Their two contributions have coefficients $iL-1$ and $jL-1$. Taking $W=A$ and $i=j=1$ proves that two independent copies suffice when both ranks are full.
\end{proof}

For a wiring with no common invariant difference space, Lemma~\ref{lem:period-growth} and the two classical bounds give
\[
 \begin{aligned}
 \Adv_+^{\mathrm{cl}}(W^\rho(n),q)&\le(\rho L-1)\binom q2\,2^{-n},\\
 \Adv_\pm^{\mathrm{cl}}(W^{2\rho}(n),q)&\le2(\rho L-1)\binom q2\,2^{-n}.
 \end{aligned}
\]
Conversely, if $F(W^r)$ holds for any $r$, then classical CPA security at that depth excludes a common invariant difference space by Lemma~\ref{lem:invariant-obstruction}.

\begin{example}[The two ranks of three Feistel rounds]\label{ex:cca-one-copy}
The list $W=(\sR,\sL,\sR)$ passes both rank tests by Example~\ref{ex:three-period-tests} and $\overleftarrow W=W$. One copy gives classical CPA security. Two independent copies give classical CCA security by Corollary~\ref{cor:cca-test}. The following classical separation~\cite{luby-rackoff,NR99} explains why the second copy can matter. Write $t=u+f_1(a)$ for the second address on input $(a,u)$.

Fix $\delta\in V^\circ$. Consider the matching on inputs $(a,u)$ and $(a,u+\delta)$ with respective images $(v,w)$ and $(v',w')$. At this matching query the inverse at $(v,w+\delta)$. Accept if the first word of its preimage is $a+v+v'$. This always holds for $W$. Undoing the last update gives $t+\delta$, the second address of the other input, so the first word is $v+f_2(t+\delta)=a+v+v'$.

Under $*$ the query flow on the two prescribed inputs is uniform on distinct pairs of images. The inverse point is already matched only when $(v',w')=(v,w+\delta)$, a set of mass $1/(2^{2n}-1)$. On the remaining matchings the reply average~\eqref{eq:reply-averages} of the acceptance indicator is at most $2^n/(2^{2n}-2)$. Thus the ideal acceptance probability is at most
\[
 \frac{1}{2^{2n}-1}+\frac{2^{2n}-2}{2^{2n}-1}\,\frac{2^n}{2^{2n}-2}
 =\frac1{2^n-1}.
\]

Thus the advantage with three queries is at least $1-1/(2^n-1)$.
\end{example}

\subsection{An Erasure Bound from Squared Correlations}\label{sec:stage-operators}

The classical estimate for two prescribed inputs also controls the erasure of a quantum record. Suppose that the last update of a Feistel path adds an unknown word to the first coordinate. Its endpoint can then be any $(z,w)$ with $w$ fixed. If $P$ maps this endpoint to the external answer, erasing the word gives the normalized sum $2^{-n/2}\sum_{z\in V}c(P(z,w))$ of the answer amplitudes.

In the Walsh expansion of $c(P(z,w))$, summing over $z$ cancels every term with a nonzero mask on $z$. We bound the contribution of the remaining masks by expressing their total squared correlation in terms of two images of $P$.

In general let the unknown increment range over $M\le X$. Averaging each coset gives the orthogonal projection
\begin{equation}\label{eq:coset-average}
 \mathcal A_M=\frac1{|M|}\sum_{a\in M}X_a,
 \qquad
 \mathcal A_M|\widehat\beta\rangle
   =\mathbf1_{\{\beta\in M^\perp\}}|\widehat\beta\rangle .
\end{equation}
Here $X_a$ translates a basis state by $a$. The second identity follows by summing a character over $M$. To control this projection after a random permutation, we first record a symmetry of the network law.

\begin{lemma}[Shift invariance and write span]\label{lem:shift-span}
For an XOR-linear network with independent uniform functions, left shift invariance, right shift invariance and $\sum_t\im Q_t=\F^d$ are equivalent.
\end{lemma}
\begin{proof}
With $U=\sum_t\im Q_t$, every realization $P$ satisfies $P(x)+x\in U\otimes V$. If $U$ is proper, a translation by any vector outside $U\otimes V$ on either side violates this condition.

Conversely, suppose the writes span. For input and output translations $a,b\in X$, choose $c_t\in V^{r_t}$ with $\sum_t Q_t c_t=a+b$. Put $d_0=a$ and $d_t=d_{t-1}+Q_t c_t$. Replace each function by
\[
 g_t(w)=f_t(w+P_t d_{t-1})+c_t .
\]
The $g_t$ are independent and uniform. The stage with function $g_t$ is $\tau_{d_t}\circ S_t\circ\tau_{d_{t-1}}$, since $d_t+d_{t-1}=Q_tc_t$. Adjacent translations cancel in the product and $d_L=b$, so the modified permutation is $\tau_b\circ P\circ\tau_a$.
\end{proof}

\begin{lemma}[Averaging over an unknown increment]\label{lem:joint-cosets}
Let $M\le X$ have size at least $2^n$. Suppose that $\Phi^{-1}$ is uniform or has the law of a list of at most $m$ stages passing the rank test, with $m\ge1$. For every vector $c$ independent of $\Phi$ with $\sum_v c(v)=0$,
\begin{equation}\label{eq:joint-cosets}
 \mathbb E_\Phi\|\mathcal A_M\sT_\Phi c\|^2
 \le (2m-1)2^{-n}\|c\|^2 .
\end{equation}
The same estimate holds with workspace coefficients.
\end{lemma}
\begin{proof}
Write $P=\Phi^{-1}$. Full rank implies full write span, so $P$ is left shift invariant by Lemma~\ref{lem:shift-span}. The uniform law has the same symmetry. Thus $\Phi$ is right shift invariant and $\mathbb E_\Phi\sT_\Phi^*\mathcal A_M\sT_\Phi$ commutes with every translation. The Walsh characters form an eigenbasis for this operator, since each joint eigenspace of the translations is one-dimensional.

It suffices to evaluate the quadratic form on $|\widehat\alpha\rangle$ with $\alpha\ne0$, since the coefficients of $c$ sum to zero. Write $\lambda=\law(P)$. At endpoint $x$, the coefficient of $\sT_\Phi|\widehat\alpha\rangle$ is $\chi_\alpha(P(x))/\sqrt{|X|}$. Its Walsh coefficient at $\beta$ is therefore $c_{\alpha,\beta}(P)$ in the convention of Section~\ref{sec:walsh-correlations}. Using the two expressions for $\mathcal A_M$ in~\eqref{eq:coset-average} gives
\begin{equation}\label{eq:pair-to-mask}
 \begin{aligned}
 \mathbb E_\Phi\|\mathcal A_M\sT_\Phi|\widehat\alpha\rangle\|^2
 &=\sum_{\beta\in M^\perp} S_\lambda[\alpha,\beta]\\
 &=\frac1{|M|\,|X|}\sum_{a\in M}\sum_{x\in X}
  \mathbb E_P\chi_\alpha\big(P(x)+P(x+a)\big).
 \end{aligned}
\end{equation}
The first line sums squared correlations over input masks of $P$ that vanish on $M$. The second line uses only two images. The terms with $a=0$ contribute $1/|M|$. For $a\ne0$ the sign has mean zero under independent uniform images. By Corollary~\ref{cor:rank-tuple}, a list passing the rank test changes their law by at most $(m-1)2^{-n}$ in total variation, so the mean increases by at most $2(m-1)2^{-n}$. For uniform $P$ the difference is uniform on $X^\circ$ and the expectation is $-1/(|X|-1)$. Adding the bounds proves~\eqref{eq:joint-cosets}. For workspace coefficients sum in an orthonormal basis.
\end{proof}

The sum in~\eqref{eq:pair-to-mask} is the probability that the one-query correlation measurement of Theorem~\ref{thm:one-walsh} with output mask $\alpha$ returns a mask in $M^\perp$. Translation symmetry gives the same upper bound on every superposition of nonzero masks. Section~\ref{sec:recorded-path} uses this fact for a missing write.

\subsection{The Transposed Wiring for a Single Quantum Query}\label{sec:transposed-wiring}

A separate consequence of the same relation between differences and masks concerns a single quantum query. We can express its optimal advantage as a two-query classical advantage for a different wiring.

For a list $W$, form $W^\vee$ by reversing the stages and replacing each $(P_t,Q_t)$ by $(Q_t^\top,P_t^\top)$. These matrices satisfy $Q_t^\top P_t^\top=0$, and each new stage uses an independent uniform function $V^{r_t}\to V^{s_t}$. Inverse queries use $\overleftarrow W$, which reverses the order and keeps every read and write unchanged.

Swapping the read and write matrices in this way has a structural counterpart for impossible differences and zero correlations in Feistel-like rounds~\cite{Sun24}. Agievich~\cite{agievich-xs} also reverses the order when transposing the characteristics of an XS-circuit. Here independent uniform functions allow us to compare every entry of the two probability matrices.

\begin{proposition}[Differences and masks through a network]\label{prop:stage-duality}
The difference and squared correlation matrices are products of the respective stage matrices in execution order, with the first factor on the right. They satisfy
\begin{equation}\label{eq:network-duality}
 D_{W^\vee(n)}=S_{W(n)}^\top .
\end{equation}
\end{proposition}
\begin{proof}
Conjugating a stage by a translation replaces $f(w)$ by $f(w+Pt)$ for a fixed $t$, preserving the law. Proposition~\ref{prop:wiener-khinchin} therefore gives both product rules. For one stage put $H=(\ker P)\otimes V$, $U=(\im Q)\otimes V$ and let $\Pi_H$ project onto the coordinates in $H$. As $U\subseteq H$, $\Pi_H$ and $\mathcal A_U$ commute. By~\eqref{eq:stage-difference} we have
\[
 D_{P,Q}=\Id-(\Id-\Pi_H)(\Id-\mathcal A_U).
\]
By~\eqref{eq:coset-average} the Walsh transform interchanges a coset average with projection onto the orthogonal space. Thus
\[
 \cF_X D_{P,Q}\cF_X
 =\Id-(\Id-\Pi_{U^\perp})(\Id-\mathcal A_{H^\perp})
 =D_{Q^\top,P^\top},
\]
because $U^\perp=(\ker Q^\top)\otimes V$ and $H^\perp=(\im P^\top)\otimes V$. Transposing the product of these symmetric matrices reverses the stage order, giving~\eqref{eq:network-duality}.
\end{proof}

\begin{corollary}[Reversing and transposing the stages]\label{cor:query-transpose}
If the rows of all $P_t$ span $\F^{1\times d}$ and the columns of all $Q_t$ span $\F^d$, then for either direction set $\cD$,
\[
 \Adv_{\cD}^{\mathrm q}(W(n),1)
 =\Adv_{\cD}^{\mathrm{cl}}(W^\vee(n),2).
\]
\end{corollary}
\begin{proof}
The write spans of $W$ and $W^\vee$ are full by the column and row hypotheses, respectively. Lemma~\ref{lem:shift-span} therefore gives both shift invariances for each list. By Theorem~\ref{thm:one-walsh} the two advantages are $d_{\cD}(S_{W(n)}^\top)$ and $d_{\cD}(D_{W^\vee(n)})$, equal by~\eqref{eq:network-duality}.
\end{proof}

Transposition reverses the arrows of the stage graph, up to relabelling, and exchanges the dimensions of the read and write spans. Hence the graph criterion is unchanged. The one-query identity uses only the joint distribution of two images. With several pairs, the encoding must also distinguish different ways of grouping the same table entries into paths. This is the role of repeated reads.

\section{Recovery of Paths from Repeated Reads}\label{sec:repeated-reads}

The address test of Section~\ref{sec:tuple-comparisons} lets us count paths using distinct table cells. The quantum encoding must also recover the original paths after it stores their entries by table.

Consider two Feistel tables with $k$ occupied cells each. Any entry $(a_1,z_1)$ in the first and $(a_2,z_2)$ in the second give a path with input $(a_1,a_2+z_1)$. The tables therefore describe $k^2$ evaluations, even if we recorded only $k$ disjoint paths. The entries no longer identify the original pairing.

A third round reads the first word again. Now
\[
 a_3+a_1=z_2 .
\]
The first and third addresses determine the required second value. A fourth round gives another check, $a_4+a_2=z_3$. We will count the independent checks that entries from different paths must satisfy to fit together. As in Carolan's canonical databases of disjoint chains~\cite[ePrint, Definitions~4.1--4.2]{carolan}, the aim is to retain collections whose entries determine only the intended paths.

\subsection{Paths with Prescribed Endpoints}\label{sec:composition-core}

\begin{definition}[Path through a list of stages]\label{def:period-path}
For a list $A$ of $\ell$ stages, a \emph{path} from $x$ to $y$ is a row of blocks $(a_j,z_j)\in V^{s_j}\times V^{r_j}$ satisfying
\begin{equation}\label{eq:period-path}
 a_j=P_j x+\sum_{i<j}P_jQ_i z_i,\qquad
 y=x+\sum_{j=1}^\ell Q_j z_j .
\end{equation}
Block $j$ specifies value $z_j$ at address $a_j$ in table $j$. A \emph{uniform row} is obtained by choosing $x$ and every $z_j$ independently and uniformly and computing the addresses by~\eqref{eq:period-path}.
\end{definition}

For a single row, any choice of $x$ and the values $z_j$ gives a path. We can realize it by filling one cell in each table. Several independently chosen rows, however, may prescribe different values at a common address. We therefore check for address collisions before storing the rows together.

The read span determines whether the stored entries identify the input. Indeed, subtracting the contributions of earlier writes from $a_j$ in~\eqref{eq:period-path} recovers $P_jx$ for every $j$. If the reads span all input forms, these values determine $x$ uniquely. The same entries also describe the reverse path. Substituting $x=y+\sum_i Q_i z_i$ and using $P_jQ_j=0$ gives
\begin{equation}\label{eq:row-two-ends}
 a_j=P_j y+\sum_{i>j}P_jQ_i z_i .
\end{equation}
The write span determines how many paths join two given endpoints. When it is full, $Q_{\rm all}=[Q_1\ \cdots\ Q_\ell]$ has rank $d$. For each $x,y$, the equation $Q_{\rm all}z=x+y$ has
\begin{equation}\label{eq:core-fibre}
 H=2^{n(\sum_j r_j-d)}
\end{equation}
solutions. The count is independent of both endpoints. Hence a uniform row has independent uniform endpoints. Equivalently, we can sample a uniform row by choosing $x$ and $y$ independently and uniformly and then choosing one of these $H$ solutions uniformly.

\subsection{Consistency of Entries from Different Paths}\label{sec:mixed-rows}

Two full periods repeat every read. It suffices to repeat a prefix whose reads span the input. After subtracting earlier writes, the reads in this prefix determine the only possible input. All remaining reads must agree with it. This allows the shorter core used in Section~\ref{sec:period-search}. We take
\begin{equation}\label{eq:repeated-core}
 A=W\,W[1:s],\qquad 1\le s\le L,\qquad R_{[s]}=\F^{1\times d},
\end{equation}
where $R_{[s]}$ is the read span of the first $s$ positions of $W$. The choice $s=L$ gives $A=W^2$. Two occurrences of the same position use the same read and write matrices but independent function tables.

To assemble a candidate path, choose one block at each of the $\ell=L+s$ stages from a collection of $u\ge2$ rows. A surjection $c\colon[\ell]\to[u]$ specifies the choice, with row $c(j)$ supplying the block $(\tilde a_j,\tilde z_j)$ at stage $j$. We call the resulting list a \emph{mixed row}. By~\eqref{eq:period-path}, it is a path precisely when a single input $x$ satisfies
\begin{equation}\label{eq:corrected-reads}
 b_j=P_jx\quad\text{for all }j,\qquad
 b_j=\tilde a_j+\sum_{i<j}P_jQ_i\tilde z_i .
\end{equation}
The corrected read $b_j$ removes the effect of the preceding writes. Two occurrences of a repeated read must therefore give the same value. Since $P_jQ_j=0$, the writes before $j$ cancel and the remaining condition is
\begin{equation}\label{eq:period-repeated-read}
 b_{j+L}=b_j
 \quad\Longleftrightarrow\quad
 \tilde a_{j+L}+\tilde a_j=\sum_{j<i<j+L}P_jQ_i\tilde z_i
 \qquad (1\le j\le s).
\end{equation}

\begin{lemma}[Independent checks from repeated reads]\label{lem:repeated-equations}
Suppose that the stage graph of $W$ is strongly connected and that $A$ satisfies~\eqref{eq:repeated-core}. For any fixed assignment $c$ using $u\ge2$ independent uniform rows,
\begin{equation}\label{eq:period-codimension}
 \Pr[\text{the mixed row is a path}]\le 2^{-n\lceil u/2\rceil}.
\end{equation}
\end{lemma}

The spanning assumption matters even for Feistel. In three rounds take one block from each of three independent uniform rows. The first two blocks fix the input. The remaining condition $a_3+a_1=z_2$ holds with probability $2^{-n}$, since the third address is independent and uniform. The lemma would require $2^{-2n}$ for three rows, but only the first read repeats and it sees just one input word.

When two occurrences of a read come from different rows, their equality constrains the two inputs. When both come from the same row, its input cancels. The edge used to enlarge an inherited input space in Section~\ref{sec:period-proof} then identifies a write that can be checked independently.

\begin{proof}
Let $x_r,z_i^{(r)}$ be the input and values of row $r$. Form an undirected graph on the $u$ rows. For each $j\le s$ with $c(j)\ne c(j+L)$, join $c(j)$ to $c(j+L)$. Thus a row is isolated if it never shares a repeated position with another row. This graph concerns the rows chosen by $c$, whereas the stage graph concerns the positions of $W$.

For an isolated row $r$, let $I_r$ comprise the positions it supplies in either period. Its reads in the prefix span $R_r^{\rm pre}=R_{I_r\cap[s]}$, and all its reads span $R_r^{\rm all}=R_{I_r}$. We obtain one check per isolated row and $v-1$ per component of $v\ge2$ rows. We first use the checks involving only values, then fix the values and check the inputs.

\paragraph{Value constraints for isolated rows.}
First consider an isolated row $r$ with $R_r^{\rm pre}=R_r^{\rm all}$.
Its set $I_r$ is nonempty and proper. Indeed, for each repeated position in $I_r$ both occurrences come from $r$ by isolation. If $I_r$ contained every position, no other row would supply a block.

Lemma~\ref{lem:outside-write} gives an edge from some $i\notin I_r$ to a position in $I_r$. In particular $R_r^{\rm all}Q_i\ne0$. Since $R_r^{\rm pre}=R_r^{\rm all}$, some $j\le s$ supplied by $r$ satisfies $P_jQ_i\ne0$. Both occurrences of $j$ come from $r$. Subtracting the valid equation for row $r$ from~\eqref{eq:period-repeated-read} gives
\begin{equation}\label{eq:isolated-value-check}
 \sum_{j<t<j+L} P_jQ_t\bigl(z_t^{(r)}+\tilde z_t\bigr)=0 .
\end{equation}
The interval contains one occurrence $t$ of position $i$. The value $z_t^{(r)}$ has a nonzero coefficient in this equation. It is absent from the mixed row because $i\notin I_r$. In particular it occurs in none of the equations selected for other isolated rows. Fix all values except one such value per row of this type. Each selected equation holds with probability at most $2^{-n}$, independently across these rows.

\paragraph{Input constraints within a connected component.}
Now fix all values. The inputs remain independent and uniform. In each component of size $v\ge2$ choose a rooted spanning tree. For each tree edge from parent $r$ to child $r'$, choose the repeated position $j$ giving this edge. By~\eqref{eq:corrected-reads}, $b_j=b_{j+L}$ prescribes
\[
 P_j(x_r+x_{r'})=\text{a constant determined by the values}.
\]
Expose the inputs starting at the root. Given the parent input, the new child satisfies the equation with probability $2^{-n\rk P_j}\le2^{-n}$. This gives $v-1$ checks per component.

\paragraph{Isolated rows with additional input forms.}
It remains to consider isolated rows with $R_r^{\rm pre}\subsetneq R_r^{\rm all}$. These can occur only when the repeated prefix is shorter than the period. Fix the inputs of the nonisolated rows and the evaluations of the forms in $R_r^{\rm pre}$ on $x_r$ for each isolated row. This fixes the first $s$ corrected reads. Since they span the input, at most one $x$ can satisfy~\eqref{eq:corrected-reads}. If none does, the mixed row cannot be a path.

Otherwise, for each remaining isolated row choose a form in one of its supplied reads outside $R_r^{\rm pre}$. Its evaluation on $x_r$ is still uniform on $V$, independently across these rows. The prescribed common input fixes that evaluation since the values in~\eqref{eq:corrected-reads} are fixed. This gives one more check per such row, including when $R_r^{\rm pre}=0$.

Each isolated row contributes one factor of at most $2^{-n}$. Each component of size $v\ge2$ contributes $v-1\ge v/2$ such factors. Multiplying the successive conditional bounds gives at least $\lceil u/2\rceil$ factors and proves~\eqref{eq:period-codimension}.
\end{proof}

\subsection{Mixed Paths through a Newly Added Row}\label{sec:row-cost}

Adding one row can create a new mixed path only if that path uses the added row. Mark this row among $k$ independent uniform rows. For any fixed pattern involving $u$ rows, there are at most $k^{u-1}$ choices of the other rows. The exponent in~\eqref{eq:period-codimension} compensates for this number of choices, since
\[
 k^{u-1}2^{-n\lceil u/2\rceil}
 \le k2^{-n}\big(k^2 2^{-n}\big)^{(u-2)/2}
 \le k2^{-n}\qquad(k^2\le2^n).
\]
For each pattern this is at most $k2^{-n}$, the scale of one collision involving the marked row. We next sum over the patterns.

\begin{corollary}[Probability of a mixed path using the marked row]\label{cor:marked-splices}
Under the hypotheses of Lemma~\ref{lem:repeated-equations}, mark one of $k\ge1$ independent uniform rows. If $2^\ell k^2 2^{-n}\le1/8$, the probability that some path combines entries of the marked row with entries of other rows is at most
\[
 \tfrac98\,2^\ell (k-1)2^{-n}.
\]
\end{corollary}
\begin{proof}
Choose the $u-1$ other rows and then assign a row to each of the $\ell$ positions. There are at most $\binom{k-1}{u-1}u^\ell$ choices using all $u$ rows. Put $a=\lceil u/2\rceil$. Since $u\le2^a$ and $u-2\le2(a-1)$,
\[
 \binom{k-1}{u-1}u^\ell 2^{-na}
 \le \frac{2^\ell(k-1)2^{-n}}{(u-1)!}
        (2^\ell k^2 2^{-n})^{a-1}.
\]
The power is one for $u=2$ and at most $1/8$ for $u\ge3$. Sum over $u$ using $\sum_{u\ge3}1/(u-1)!<1$.
\end{proof}

This estimate averages over all $k$ rows, including the old ones. Fixing their table entries first could leave many more ways to extend them. In the quantum proof we therefore fix the external matching, average over the internal paths consistent with that matching, and only then combine the amplitudes of different matchings.

\section{Quantum Security from Recording and Erasure}\label{sec:quantum-security}\label{sec:path-encodings}

In the classical proof we discarded assignments that fail the address test. In a quantum record we must also control the amplitudes that combine when a query erases part of a path. Both effects can be bounded using the classical estimates of Sections~\ref{sec:classical-security} and~\ref{sec:repeated-reads}.

For one cell with $n$-bit outputs, a vacancy represents the uniform state $|+\rangle$. Reading it gives squared mass $r/2^n$ on any set of $r$ values. Erasing a value takes the component along $|+\rangle$. For amplitudes $c_y$ supported on at most $r$ values, Cauchy--Schwarz gives
\[
 \left\|2^{-n/2}\sum_y c_y\right\|^2\le \frac r{2^n}\sum_y\|c_y\|^2 .
\]
Thus a bound on the number of possible values controls both reading and erasing. For the last write, however, all $2^n$ values may be possible. We then need the cancellation measured by the squared correlation bound of Lemma~\ref{lem:joint-cosets}.

\subsection{The Quantum Bound for a Repeated Core}\label{sec:core-bound}

In the decomposition~\eqref{eq:three-lists}, allow the core to repeat only a prefix as in~\eqref{eq:repeated-core}. Write $BAD$ for the entrance $B$, core $A=W\,W[1:s]$ and exit $D$ in execution order. Let $Q$ be the core permutation, $\phi\sim B(n)$ the entrance permutation and $\psi\sim\overleftarrow D(n)$ the inverse exit permutation, all sampled independently. An external pair $u\mapsto v$ fixes the endpoints $x,y$ as follows.
\begin{equation}\label{eq:period-outer}
 u\xrightarrow{\ \phi\ }x\xrightarrow{\ Q\ }y\xrightarrow{\ \psi^{-1}\ }v,
 \qquad x=\phi(u),\quad y=\psi(v).
\end{equation}

\begin{theorem}[Quantum security from a repeated core]\label{lem:period-quantum}
Let $W$ have $L$ stages, a strongly connected stage graph and full write span. Suppose its first $s$ positions have full read span. Put $A=W\,W[1:s]$. Let each of $B,D$ have at most $m\le L^2$ stages and pass the rank test in both orders. For independent uniform functions at every occurrence, $n\ge1$ and integer $q\ge0$,
\begin{equation}\label{eq:period-quantum-bound}
 \Adv_\pm^{\mathrm q}\big((BAD)(n),q\big)
 \le 32\sqrt{m+2L+2^{2L}}\;q^{3/2}2^{-n/2}.
\end{equation}
\end{theorem}

The outer lists must pass the rank test in both orders for two reasons. The ranks of $B$ and $\overleftarrow D$ control the joint probability of $x,y$. The other two ranks control erasure. A forward query returns $\psi^{-1}(y)$ and an inverse query returns $\phi^{-1}(x)$. The maps have laws $D(n)$ and $\overleftarrow B(n)$, respectively, so Lemma~\ref{lem:joint-cosets} applies to both.

In Zhandry's compressed function oracle~\cite{zhandry-record}, a fresh output hits one of $k$ old values with probability at most $k2^{-n}$. For quantum queries we need the \emph{norm} of the transition to a collision. Chung et al.~\cite[Definition~5.5 and Lemma~5.6]{cfhl-capacities} show how to add these norms over the queries. Here a single query reads a path of dependent addresses. We will bound the squared error of both recording and erasing a path by $O_W(k2^{-n})$ and use Theorem~\ref{thm:common-walk} to add the norms.

Write $\ell=L+s$ and $\mu=\law(\psi^{-1}\circ Q\circ\phi)$. The case $q=0$ is immediate. It suffices to consider $q\ge1$ with
\begin{equation}\label{eq:opening-range}
 C=m+2L+2^{2L},\qquad 1024\,Cq^3\le 2^n .
\end{equation}
Otherwise the right side of~\eqref{eq:period-quantum-bound} exceeds one. In this range $q\le |X|/4$ and $2^\ell q^2 2^{-n}\le1/8$.

\subsection{Common Weights for Recoverable Paths}\label{sec:recovery}

Fix a matching $I$ of $k$ external pairs $(\mathbf u,\mathbf v)$. Sample the outer tables $\omega$ of $\phi$ and $\psi$. For each pair $u\mapsto v$ choose a list $z$ of core values uniformly among the $H$ solutions of
\[
 Q_{\rm all}z=\phi(u)+\psi(v).
\]
Make these choices independently conditional on $\omega$. Each solution specifies one row of core entries by~\eqref{eq:period-path}. We call the collection of rows \emph{good} if
\begin{enumerate}[label=(\roman*)]
\item both outer address tests $\mathcal G_B(\mathbf u)$ and $\mathcal G_{\overleftarrow D}(\mathbf v)$ pass,
\item the $k$ addresses in each core table are distinct, and
\item no mixed row of~\eqref{eq:corrected-reads} forms a path.
\end{enumerate}
The first two conditions allow us to count assignments to independent table cells. The third ensures that, after we store the cells by table, we can still recover the assignment of cells to rows. All three conditions persist when a row is deleted.

Let $p_I$ be the probability of a good collection in this experiment. Let $G(I)$ be the probability that independently sampled network tables realize $I$ with good rows. The next count converts $p_I$ into the common weight $G(I)$.

\begin{lemma}[Weight and recovery of a matching]\label{lem:period-filter}
For every matching of size $k$,
\begin{equation}\label{eq:period-filter}
 G(I)=|X|^{-k}p_I,\qquad
 \theta(I):=\frac{G(I)}{K_*(I)}=\tau_k^2 p_I,\qquad
 \tau_k=\sqrt{\frac{(|X|)_k}{|X|^k}} .
\end{equation}
On a good collection, the outer sample and the occupied core cells determine the matching and every labelled row.
\end{lemma}
\begin{proof}
Fix the outer tables $\omega$. By~\eqref{eq:core-fibre}, the number of compatible lists per pair is $H$ and the value spaces $Y_j=V^{r_j}$ satisfy $\prod_j |Y_j|=|X|H$. Thus each good collection of $k$ rows has probability $H^{-k}$ when the endpoints are prescribed. In the actual network it specifies $k$ distinct cells per core table, so its probability is $(|X|H)^{-k}$. For the fixed matching these events are disjoint, since the completed functions determine every path from its input. Their probability ratio is $|X|^{-k}$, independently of $\omega$. Summing over the good collections and averaging over $\omega$ gives $G(I)=|X|^{-k}p_I$. The second identity follows from $K_*(I)=1/(|X|)_k$.

Now suppose we are given only the occupied cells and $\omega$. Every path through them must be an original row by (iii). Its input is unique by full read span in~\eqref{eq:period-path}. Thus its two endpoints and hence its external pair are known. All original rows occur, so we recover the whole collection.
\end{proof}

\paragraph{Average and pointwise losses.}
The classical recursion averages over unused replies, but a quantum record can concentrate its amplitudes on one reply. For a matching $I$ of size $h$ and a fresh query point $p$ in either direction, write $I_w$ for the extension by an unused partner $w$. We measure the loss in each case by
\begin{equation}\label{eq:matching-losses}
 \begin{aligned}
 \alpha_h&=\max_{I,p}\left(\theta(I)-\frac1{|X|-h}\sum_w\theta(I_w)\right),\\
 \beta_h&=\max_{I,p,w}\left((1-h/|X|)\theta(I)-\theta(I_w)\right).
 \end{aligned}
\end{equation}
The first loss averages over the available replies. Indeed $K_*(I_w)=K_*(I)/(|X|-h)$, so the quantity maximized is
\[
 \frac{G(I)-\sum_w G(I_w)}{K_*(I)} .
\]
Since $G(\varnothing)=1$ and $G(I)\le\min\{K_\mu(I),K_*(I)\}$, Lemma~\ref{lem:common-weights} gives $\Adv_\pm^{\mathrm{cl}}(\mu,q)\le\sum_{h<q}\alpha_h$. The second loss concerns one specified reply. Its normalization follows from
\begin{equation}\label{eq:matching-flat-partner}
 \frac{\tau_{h+1}}{\sqrt{|X|-h}}=\frac{\tau_h}{\sqrt{|X|}},
 \qquad (1-h/|X|)\theta(I)-\theta(I_w)=\tau_{h+1}^2(p_I-p_{I_w}).
\end{equation}
The last identity lets us estimate the loss for a specified reply by comparing the two experiments with prescribed endpoints.

\begin{lemma}[Loss on adding one pair]\label{lem:one-pair-loss}
For $0\le h<q$ in~\eqref{eq:opening-range},
\begin{equation}\label{eq:one-pair-loss}
 0\le\beta_h\le 2(C-1)h2^{-n},\qquad
 0\le\alpha_h\le\beta_h+h/|X|.
\end{equation}
\end{lemma}
\begin{proof}
In the experiment defining $p_{I_w}$, mark the new row and put $k=h+1$. Deleting the mark gives the experiment defining $p_I$. Since deletion preserves all three tests, $p_I-p_{I_w}$ is the probability that the old collection passes but the enlarged one fails. We bound the three possible causes of failure in turn.

For the two outer lists,~\eqref{eq:outer-mark} gives a combined failure probability of at most $2(m-1)h2^{-n}$.

For the remaining failures keep both outer tests on all $k$ pairs. At any prescribed core endpoints $(\mathbf x,\mathbf y)$ the mass of such outer samples is
\begin{equation}\label{eq:outer-product-mass}
 G_B(\mathbf u,\mathbf x)\,G_{\overleftarrow D}(\mathbf v,\mathbf y)
 \le |X|^{-2k}
\end{equation}
by independence and Lemma~\ref{lem:outer-domination}. This is a pointwise bound on the probability of the endpoints \emph{and} the two tests passing. We may therefore replace these weights by $|X|^{-2k}$ in the sum for the remaining failure probability, without conditioning on success. With independent uniform endpoints and a uniform choice among the $H$ solutions for each pair, the rows are independent and uniform by~\eqref{eq:core-fibre}.

In a uniform row the address at stage $j$ is uniform on the image of $P_j$ acting on words. Since $P_j\ne0$, the marked row collides with a given old row there with probability at most $2^{-n}$. Summing over stages and old rows gives $\ell h2^{-n}$. Finally, any new mixed path uses the marked row, so Corollary~\ref{cor:marked-splices} bounds the third contribution by $\tfrac98\,2^\ell h2^{-n}$. Together these estimates give
\[
 0\le p_I-p_{I_w}
 \le \big(2(m-1)+\ell+\tfrac98\,2^\ell\big)h2^{-n}
 \le 2(C-1)h2^{-n}.
\]
Use~\eqref{eq:matching-flat-partner} for $\beta_h$. Averaging the specified losses over $w$ and adding $h\theta(I)/|X|$ gives the expression for $\alpha_h$, proving the other bound.
\end{proof}

\paragraph{The additional cost of erasure.}
Number the core stages in query order. A stage $j$ is \emph{terminal} if $P_iQ_j=0$ for every $i>j$, so no later address depends on its write. Let $t_p$ count the terminal stages for a query at $p$. For each of the other $\ell-t_p$ stages, a later address restricts the erased value because that address must be one of the $h+1$ occupied cells. At each terminal stage we use Lemma~\ref{lem:joint-cosets} instead. Combining the two contributions, we define
\begin{equation}\label{eq:erasure-budget}
 r_h=\max_p\big((\ell-t_p)(h+1)+t_p(2m-1)\big)2^{-n}.
\end{equation}

\begin{proposition}[Classical losses and quantum erasure]\label{prop:period-encoding}
Under the hypotheses of Theorem~\ref{lem:period-quantum} and~\eqref{eq:opening-range}, the weights of~\eqref{eq:period-filter} and the erasure bound~\eqref{eq:erasure-budget} give
\begin{equation}\label{eq:period-open}
 \begin{aligned}
 \Adv_\pm^{\mathrm{cl}}(\mu,q)&\le\sum_{h<q}\alpha_h,\\
 \Adv_\pm^{\mathrm q}(\mu,q)&\le
 4\sum_{i<q}\sqrt{2\max_{h\le i}(\alpha_h+\beta_h+r_h)}
 +\frac{8q}{\sqrt{|X|}} .
 \end{aligned}
\end{equation}
\end{proposition}

The first inequality follows from the common weights alone. For the second, the squared error at a fresh point is bounded by the average loss $\alpha_h$. At a recorded point we single out the path at cost $\beta_h$ and restore its values at cost $r_h$. The term $8q/\sqrt{|X|}$ comes from compressing the ideal permutation. We first deduce the theorem from the proposition, whose proof concludes in Section~\ref{sec:combined-sizes}.

\begin{proof}[Proof of Theorem~\ref{lem:period-quantum} from Proposition~\ref{prop:period-encoding}]
The first and last $s$ stages in \eqref{eq:repeated-core} both have full read span. In either direction every stage before the last $s$ stages has a write detected by one of those later reads. Thus $t_p\le s\le L$. The hypothesis $m\le L^2$ gives
\[
 t_p(2m-1)\le 2L^3\le 2^{2L}.
\]
The last inequality holds at $L=2$ and persists since $(1+1/L)^3<4$ for $L\ge2$. Full read span requires $L\ge2$ because $P_1Q_1=0$ and $Q_1\ne0$.
Consequently $r_h\le C(h+1)2^{-n}$. Both $\alpha_h$ and $\beta_h$ are at most $2C(h+1)2^{-n}$ by Lemma~\ref{lem:one-pair-loss}. Substitution in~\eqref{eq:period-open} gives
\[
 \begin{aligned}
 \Adv_\pm^{\mathrm q}(\mu,q)
 &\le 4\sqrt{10C}\,2^{-n/2}\sum_{k=1}^q\sqrt k
       +8q\,2^{-dn/2}\\
 &\le32\sqrt C\,q^{3/2}2^{-n/2},
 \end{aligned}
\]
using $d\ge2$ and $q\ge1$. This proves~\eqref{eq:period-quantum-bound}.
\end{proof}

To prove the quantum bound in Proposition~\ref{prop:period-encoding}, we now represent the common weights on a space of quantum records.

\subsection{The Compressed Permutation Query}\label{sec:quantum-reference}

We use Carolan's compressed permutation query~\cite[ePrint, Eqs.~(56)--(62)]{carolan} as the reference update for two-way access. In $W_i$ a matching indexes a requirement on the permutation. In the reference it labels a basis state from which we can expose either endpoint of a pair. For forward access alone we will also use a record with one cell per input (Definition~\ref{def:cpa-numerical-ref}). The cells of this auxiliary record can have repeated answer labels even though the sampled oracle is a permutation.

Fix a query point $p=(b,x_0)$, including its direction. Here $x_0$ is an external input for $b=+$ and an external output for $b=-$. The partner of $x_0$ is the answer. For a query $s=(p,\xi)$, the phase in~\eqref{eq:reply-projections} acts on the exposed answer by $S_s|y\rangle=\chi_\xi(y)|y\rangle$. To apply this phase to a superposition of records, we must expose an answer even on records that contain no pair at $p$.

\begin{definition}[Matching records]\label{def:cca-matching-ref}
The reference space $\mathcal R$ has a basis state $|I\rangle$ for each partial matching $I$ on $X$. The \emph{parent} at $p$ is obtained by deleting the pair at $p$ if present. Records with the same parent form a block. A parent $I$ of size $h$ admits the $|X|-h$ partners in $Y_{p,I}$, the unused outputs for a forward query and the unused inputs for an inverse query.
\end{definition}

Within one block write $|\varnothing\rangle$ for absence at $p$ and $|y\rangle$ for the record extended by partner $y$. In the answer space $\mathcal Y=\C^{Y_{p,I}}$ put $g=(|X|-h)^{-1/2}\sum_{y\in Y_{p,I}}|y\rangle$. In the reference record, absence at $p$ represents this uniform superposition over the unused partners. Each experiment encodes the reference in its own private space, so this convention imposes no uniformity assumption on the cipher's conditional replies. To represent the direction $g$ only once, we keep only the component of the occupied records in $g^\perp$. The resulting \emph{exposure} is
\begin{equation}\label{eq:feistel-expose}
 \mathcal O_g\colon\C|\varnothing\rangle\oplus\mathcal Y\to\mathcal Y,
 \qquad a|\varnothing\rangle+c\longmapsto ag+(\Id-gg^*)c .
\end{equation}
The adjoint sends $v$ to $\langle g,v\rangle|\varnothing\rangle+(\Id-gg^*)v$, so $\mathcal O_g\mathcal O_g^*=\Id_{\mathcal Y}$. Let $\mathcal O_p$ be the direct sum over parents.

Write $\mathcal R_i$ for the span of records with at most $i$ pairs, and $\mathcal R_{p,i}$ for the span of records whose parent at $p$ has at most $i$ pairs. The latter space also includes records of size $i+1$ containing $p$. Write $\mathcal R^\circ_{p,i}$ for the subspace of $\mathcal R_{p,i}$ in which the occupied coefficients sum to zero separately on each parent. Exposure is an isometry on this subspace.

\begin{lemma}[Reference update]\label{lem:cca-exposure}
Start with the empty record $e$. For $s=(p,\xi)$ the update
\begin{equation}\label{eq:feistel-update}
 B_s=\mathcal O_p^*S_s\mathcal O_p
               +(\Id-\mathcal O_p^*\mathcal O_p)
\end{equation}
is unitary and satisfies $\mathcal O_p B_s=S_s\mathcal O_p$. It preserves $\mathcal R_{p,i}$ and $\mathcal R^\circ_{p,i}$ and sends $\mathcal R_i$ into $\mathcal R_{i+1}$.
\end{lemma}
\begin{proof}
In each block let $C_p$ swap absence and $g$, fixing their orthogonal complement. The numerical part of $C_p$ is~\eqref{eq:feistel-expose}. Thus $B_s=C_p(1\oplus S_s)C_p$ is the compressed permutation query in the Walsh basis. The kernel of $\mathcal O_p$ is the occupied uniform direction in each block. The update fixes this kernel and acts through $S_s$ on its orthogonal complement. This gives the identity and preserves the zero sums at $p$. The parent stays fixed and its block contains only sizes $h$ and $h+1$.
\end{proof}

\paragraph{The ideal permutation.}
Take the ideal private space to have one basis state per permutation of $X$ and let $\mathcal F_i=u_*(W_i)$. This is the span of the uniform vectors on permutations extending a matching of size at most $i$. Write $U_s^{\rm id}$ for the ideal phase. It sends $\mathcal F_i$ into $\mathcal F_{i+1}$ by~\eqref{eq:private-evaluation}.

We use the following one-query estimate of Kim~\cite[Lemmas~1--2 and Eq.~(3.11)]{kim-compression}. There is an isometry $J_*$ from the ideal private space into $\mathcal R$ with $J_* e_*=e$. For $i+1\le |X|/4$ and either direction,
\begin{equation}\label{eq:kim-embedding}
 J_*\mathcal F_i\subseteq\mathcal R_i\cap\mathcal R^\circ_{p,i},
 \qquad
 \big\|(B_s J_*-J_* U_s^{\rm id})|_{\mathcal F_i}\big\|
 \le \frac4{\sqrt{|X|}} .
\end{equation}
Here $\mathcal F_i$ is Kim's $A_i$ and $J_*$ is his $W_{|X|}$. A uniform vector on the permutations extending $I$ is proportional to the sum of the corresponding vectors for $I_w$. Thus size at most $i$ and size $i$ give the same span. Kim's embedding sends the part orthogonal to $\mathcal F_{j-1}$ in $\mathcal F_j$ to size $j$ with zero sums over extensions of each parent. Restricting the answer register of his XOR query to $|\widehat\xi\rangle$ gives the phase estimate in~\eqref{eq:kim-embedding}. We need centering of $B_s J_*\mathcal F_i$ only at the point $p$ of the current query.

\subsection{The Cost of Opening a Record}\label{sec:opening-lemma}

Theorem~\ref{thm:common-walk} asks for one encoding that approximately implements every query. We call it the \emph{closed} encoding. At a specified point $p$ we can also use an \emph{opened} encoding that implements the query there without error. The distance between the two encodings will bound the error of the closed one.

For composition we impose a stronger condition on the construction of the opened encoding. We require that inserting an exposed answer $y$ produce a vector supported only on private samples that give that same answer. This allows us to relabel each reply before applying its phase. For a law $\nu$ as in Definition~\ref{def:realization}, let $D_y$ project onto the numerical coordinate $y$ in each exposed block, acting as zero where $y$ is unavailable. The corresponding private projection is $\Pi_{p,y}^\nu$.

\begin{definition}[Closed and opened encodings]\label{def:path-opening}
The \emph{closed encoding} $E_\nu$ is an encoding in the sense of Definition~\ref{def:purified-ref}. For a point $p$ an \emph{insertion} is a linear map $\mathcal V_{\nu,p}$ from the exposed answer spaces to the private space satisfying
\begin{equation}\label{eq:path-insertion-reply}
 \Pi_{p,y}^\nu\mathcal V_{\nu,p}=\mathcal V_{\nu,p}D_y
 \qquad(y\in X).
\end{equation}
The \emph{opened encoding} and its error on parents of size at most $i$ are
\begin{equation}\label{eq:opening-cost}
 Z_{\nu,p}=\mathcal V_{\nu,p}\mathcal O_p,\qquad
 \eta_i^\nu=\max_p\big\|(E_\nu-Z_{\nu,p})|_{\mathcal R_{p,i}}\big\|.
\end{equation}
\end{definition}

Summing~\eqref{eq:path-insertion-reply} with Walsh signs gives
\begin{equation}\label{eq:path-insertion-phase}
 U_s^\nu\mathcal V_{\nu,p}=\mathcal V_{\nu,p}S_s .
\end{equation}
Conversely averaging over masks recovers~\eqref{eq:path-insertion-reply} by~\eqref{eq:reply-projections}. Lemma~\ref{lem:cca-exposure} gives
\begin{equation}\label{eq:opening-intertwine}
 U_s^\nu Z_{\nu,p}=Z_{\nu,p}B_s .
\end{equation}
For comparison with the ideal permutation using~\eqref{eq:kim-embedding}, only the smaller error
\[
 \eta_i^\circ=\max_p\big\|(E_\mu-Z_{\mu,p})|_{\mathcal R^\circ_{p,i}}\big\|
\]
is needed. Part~III constructs encodings of both laws directly and uses~\eqref{eq:opening-cost}.

\begin{lemma}[Opening bound]\label{prop:path-opening}
For a law $\mu$ with a closed encoding and insertions on the matching space, if $q\le |X|/4$, then
\begin{equation}\label{eq:one-sided-opening}
 \Adv_\pm^{\mathrm q}(\mu,q)
 \le 4\sum_{i=0}^{q-1}\eta_i^\circ+\frac{8q}{\sqrt{|X|}} .
\end{equation}
For two laws $\mu,\nu$ with closed encodings and insertions on the same reference satisfying Lemma~\ref{lem:cca-exposure}, at any budget $q$,
\begin{equation}\label{eq:path-sqrt-advantage}
 \Adv_{\cD}^{\mathrm q}(\mu,\nu;q)
 \le 4\sum_{i=0}^{q-1}(\eta_i^\mu+\eta_i^\nu).
\end{equation}
\end{lemma}
\begin{proof}
For the first bound take the ideal private space as reference in Theorem~\ref{thm:common-walk}, with levels $\mathcal F_i$, updates $U_s^{\rm id}$ and encodings $\Id$ and $E_\mu J_*$. Both preserve the required initial vectors. The ideal error is zero. Writing $\Delta_p=E_\mu-Z_{\mu,p}$, use~\eqref{eq:opening-intertwine} to expand the real error as
\[
 \begin{aligned}
 U_s^\mu E_\mu J_*-E_\mu J_*U_s^{\rm id}
 &=U_s^\mu\Delta_p J_*-\Delta_p B_s J_*\\
 &\quad + E_\mu(B_s J_*-J_*U_s^{\rm id}).
 \end{aligned}
\]
Both $J_*\mathcal F_i$ and $B_s J_*\mathcal F_i$ lie in $\mathcal R^\circ_{p,i}$ by~\eqref{eq:kim-embedding} and Lemma~\ref{lem:cca-exposure}. The norm on $\mathcal F_i$ is therefore at most $2\eta_i^\circ+4/\sqrt{|X|}$, proving~\eqref{eq:one-sided-opening}.

For the second bound use the record space itself as reference.
For either law $\lambda$ we have
\begin{equation}\label{eq:opening-comparison}
 U_s^\lambda E_\lambda-E_\lambda B_s
 =U_s^\lambda(E_\lambda-Z_{\lambda,p})-(E_\lambda-Z_{\lambda,p})B_s .
\end{equation}
Both $\mathcal R_i$ and $B_s\mathcal R_i$ lie in $\mathcal R_{p,i}$. Thus the norm is at most $2\eta_i^\lambda$ on $\mathcal R_i$. Apply Theorem~\ref{thm:common-walk}{} again.
\end{proof}

Lemma~\ref{lem:adv-affine}(ii) allows a general quantum simulation of $q$ calls to a composition at a cost of $2q$ calls to the inner permutation. An insertion satisfying~\eqref{eq:path-insertion-reply} retains each answer separately. We can therefore relabel the answers before applying the phase and keep the original budget $q$.

\begin{corollary}[Independent outside permutations]\label{cor:opening-composition}
Either bound of{} Lemma~\ref{prop:path-opening} still holds at budget $q$ if the sampled permutation $P$ is replaced by $S\circ P\circ R$ in both laws. The pair $(R,S)$ must have the same joint law in both experiments and be independent of $P$.
\end{corollary}
\begin{proof}
Fix $R,S$ and a label $s=(p,\xi)$ with $p=(b,x)$. A query to $S\circ P\circ R$ reads the answer $y$ of $P$ at $p'$ and returns $T(y)$, where
\[
 (p',T)=
 \begin{cases}
 ((+,Rx),S) & b=+,\\
 ((-,S^{-1}x),R^{-1}) & b=-.
 \end{cases}
\]
On the exposed answer space at $p'$ put $\widetilde S_s=\sum_y\chi_\xi(T(y))D_y$. In either experiment $\lambda$, let $\widetilde U_s^\lambda$ denote the phase of the composed oracle. Multiplying~\eqref{eq:path-insertion-reply} at $p'$ by $\chi_\xi(T(y))$ and summing over $y$ gives
\[
 \widetilde U_s^\lambda\mathcal V_{\lambda,p'}
 =\mathcal V_{\lambda,p'}\widetilde S_s .
\]
For~\eqref{eq:path-sqrt-advantage} use the same reference update in both experiments,
\[
 \widetilde B_s
 =\mathcal O_{p'}^*\widetilde S_s\mathcal O_{p'}
   +(\Id-\mathcal O_{p'}^*\mathcal O_{p'}).
\]
Since $\mathcal O_{p'}\mathcal O_{p'}^*=\Id$, this update acts unitarily on $\im\mathcal O_{p'}^*$ and fixes $\ker\mathcal O_{p'}$. The diagonal phase preserves each parent block, so $\widetilde B_s$ keeps the parent at $p'$ fixed and increases the record size by at most one. Moreover $\mathcal O_{p'}\widetilde B_s=\widetilde S_s\mathcal O_{p'}$. Thus~\eqref{eq:opening-comparison} holds with the new phases and the original $Z_{\lambda,p'}$. The error on $\mathcal R_i$ is still at most $2\eta_i^\lambda$, since the maximum in~\eqref{eq:opening-cost} includes $p'$. Theorem~\ref{thm:common-walk} now gives~\eqref{eq:path-sqrt-advantage} for fixed $R,S$.

For~\eqref{eq:one-sided-opening} the ideal law remains uniform. Relabel matchings by the unitary $L|I\rangle=|\{(Rx,S^{-1}y):(x,y)\in I\}\rangle$. Use $E_\mu L J_*$ as the real encoding. Relabelling sends parents at $p$ to parents at $p'$, preserving their sizes, uniform extensions and zero sums. Thus $L B_s L^*$ is the update at $p'$ with phase $\chi_\xi(T(y))$, and $Z_{\mu,p'}L$ intertwines the composed query with $B_s$. Equation~\eqref{eq:kim-embedding} still applies to the original label $s$. Finally average the bounds over $R,S$.
\end{proof}

\subsection{The Classical Weights as a Gram Matrix}\label{sec:row-endpoints}

To encode a matching we must store the entries by table without retaining the row labels. If two orthogonal matching states were mapped to the same unit vector, their normalized sum would have image of norm $\sqrt{2}$. Recovery in Lemma~\ref{lem:period-filter} prevents this overlap. After normalization by $\tau_k$, the squared lengths of the images will equal the ratios $\theta(I)$.

Use an orthogonal register for the outer tables $\omega$. For fixed-sample maps $T_\omega$ and outer probabilities $p_\omega$ write
\begin{equation}\label{eq:outer-mean-square}
 Tc=\sum_\omega\sqrt{p_\omega}\,|\omega\rangle\otimes T_\omega c,
 \qquad \|Tc\|^2=\mathbb E_\omega\|T_\omega c\|^2 .
\end{equation}
The input $c$ is independent of $\omega$ and may include an arbitrary workspace.

\paragraph{Uniform superposition over compatible values.}
To encode a pair of endpoints we give equal amplitude to all lists of values satisfying the endpoint equation. We first describe this operation for a general linear map. Its action on Walsh characters will also be used in Section~\ref{sec:feistel-core}.

For a tuple of $r$ words, view a mask $\beta=(\beta_1,\ldots,\beta_r)$ as an $n$ by $r$ matrix with columns $\beta_j$. For a binary matrix $M$ with $r$ rows the character identity is
\begin{equation}\label{eq:period-mask}
 \chi_\beta(Mz)=\chi_{\beta M}(z).
\end{equation}

\begin{lemma}[Uniform lift of a linear map]\label{lem:path-lift}
Let $M\in\F^{r\times m}$ have rank $r$ and act from $V^m$ to $V^r$. With $H=2^{n(m-r)}$, define
\begin{equation}\label{eq:path-lift}
 J_M|y\rangle=H^{-1/2}\sum_{z:Mz=y}|z\rangle .
\end{equation}
Then $J_M=H^{-1/2}\sT_M^\top$ is an isometry. By~\eqref{eq:period-mask}, we have
\[
 J_M|\widehat\beta\rangle=|\widehat{\beta M}\rangle .
\]
\end{lemma}
\begin{proof}
Since $M$ has rank $r$, the equation $Mz=y$ has $2^{n(m-r)}=H$ solutions for every $y$. Distinct right-hand sides have disjoint solution sets. Thus the vectors $J_M|y\rangle$ are orthonormal. The coefficient at $z$ after lifting a Walsh state is
\[
 \frac{\chi_\beta(Mz)}{\sqrt{2^{nr}H}}
 =2^{-nm/2}\chi_{\beta M}(z).
\]
\end{proof}

Use query order and let $x$ denote the starting state of the core. If $w$ is the external answer, the opposite endpoint is $\Phi(w)$. In~\eqref{eq:period-outer} we have $(x,\Phi,w)=(\phi(u),\psi,v)$ for a forward call and $(\psi(v),\phi,u)$ for an inverse call. With the write matrices of the core in the indicated order, the lift on answer coefficients is
\begin{equation}\label{eq:lift-outer}
 J_{x,\Phi}c=\frac1{\sqrt H}\sum_z |x,z\rangle\,
          c\bigl(\Phi^{-1}(x+Q_{\rm all}z)\bigr).
\end{equation}
Here $H$ counts the lists of values joining each pair of endpoints, as in~\eqref{eq:core-fibre}. The map $w\mapsto x+\Phi(w)$ is a permutation, so Lemma~\ref{lem:path-lift} makes $J_{x,\Phi}$ an isometry. By~\eqref{eq:row-two-ends}, reversing a path reverses the order of the cells without changing their contents.

For example, in the three-round list of Example~\ref{ex:three-period-tests} the input $(a,u)$ and output $(v,w)$ impose $z_2=a+v$ and $z_1+z_3=u+w$. Omitting the fixed input register, the lift is
\[
 2^{-n/2}\sum_{z\in V}|z,a+v,u+w+z\rangle .
\]
For a given $z$ the three cells have addresses $a,u+z,v$ in order. Each term of the lift now specifies a path for this input.

\paragraph{Storing the entries.}
At fixed $\omega$, list the pairs of $I$ in a fixed order of external inputs. Lift them independently in forward order, apply the three tests of Section~\ref{sec:recovery}, and store the surviving cells by table. All other cells carry a vacancy symbol $\varnothing$. Denote the resulting map by $R_{\omega,k}$ and assemble $R_k$ by~\eqref{eq:outer-mean-square}.

\begin{lemma}[Gram matrix of the partial tables]\label{lem:partial-gram}
On the size-$k$ matching space,
\begin{equation}\label{eq:labelled-weight}
 (\tau_k R_k)^*(\tau_k R_k)
   =\diag_{|I|=k}\theta(I).
\end{equation}
\end{lemma}
\begin{proof}
At fixed $\omega$, each surviving collection has amplitude $H^{-k/2}$ and gives a distinct partial table tuple by Lemma~\ref{lem:period-filter}. Even collections from different matchings have disjoint supports. Hence the Gram matrix is diagonal. The squared norm for $I$ is its conditional probability of passing at $\omega$. Averaging gives $p_I$ and the weight gives $\tau_k^2p_I=\theta(I)$.
\end{proof}

Since $0\le\theta(I)\le1$, the diagonal Gram matrix shows that $\tau_k R_k$ is a contraction. Different sizes give orthogonal images because each core table contains precisely $k$ occupied cells. This argument applies to partial tables, before we complete them to states in the private sample space.

\subsection{Opening the Path at a Specified Point}\label{sec:path-tables}

To open a record at $p$, we need only the path starting at that point. Its first address is known, and each value read determines the next address together with the preceding values. Thus the selected path is unambiguous even if the same cells admit other paths. This allows us to relax two of the three tests for that path.

\paragraph{Insertion at vacant addresses.}
Write $k=h+1$. For a matching $I_w$ containing $p$, call its pair at $p$ the marked pair. Define $R^0_{p,\omega,k}$ by the following operations.
\begin{enumerate}[label=(\roman*)]
\item Apply $R_{\omega,h}$ to the parent $I$ and lift the partner $w$ separately by~\eqref{eq:lift-outer} in query order.
\item Keep a term if every cell of the marked path is vacant in the parent. Insert the path into those cells.
\end{enumerate}
We do not repeat the outer address tests or the mixed-path test for the marked pair. At fixed $\omega$, reading the path from $p$ recovers its partner $w$. Removing its cells leaves the good parent, whose rows are recoverable by Lemma~\ref{lem:period-filter}. Thus storing the retained terms is injective.

Consequently $R^0_{p,k}$ contracts, and the fully tested terms of $R_k$ are an orthogonal part of $R^0_{p,k}$ on matchings containing $p$. Both assign them the same amplitudes by~\eqref{eq:row-two-ends}. For a vector $c$ of occupied records of size $k$, orthogonality and~\eqref{eq:matching-flat-partner} give
\begin{equation}\label{eq:relaxation-error}
 \begin{aligned}
 \|\tau_k(R_k-R^0_{p,k})c\|^2
 &\le \tau_k^2\sum_{I,w}\|c_{I_w}\|^2(p_I-p_{I_w})\\
 &\le \beta_h\|c\|^2 .
 \end{aligned}
\end{equation}
For the first inequality we count every term whose parent is good but whose enlarged collection fails a test. This can only increase the bound, since an address collision in the core would already have prevented insertion.

\paragraph{Completion of partial tables.}
A vacant cell should become uniform in the private function register. Its image then has nonzero overlap with every numerical value. To keep the completion contractive we remove the uniform component at occupied cells, as in~\eqref{eq:feistel-expose}.

\begin{definition}[Centered completion]\label{def:table-completion}
A partial table has a vacancy symbol $\varnothing$ and numerical labels $y\in Y$ at each cell. At each cell swap vacancy with $g=|+\rangle_Y$ and keep the numerical component, as in~\eqref{eq:feistel-expose}. Writing $\Pi_{+,Y}=gg^*$, this gives
\begin{equation}\label{eq:partial-table-coisometry}
 |\varnothing\rangle\longmapsto |+\rangle_Y,\qquad
 |y\rangle\longmapsto|y^\circ\rangle
 =(\Id_Y-\Pi_{+,Y})|y\rangle
 =|y\rangle-|Y|^{-1/2}|+\rangle_Y .
\end{equation}
Write $\mathcal S_0$ for the tensor product of these maps on the numerical tables. It acts as the identity on any other registers.
\end{definition}

Since $\mathcal O_g\mathcal O_g^*=\Id_Y$, the tensor product $\mathcal S_0$ contracts. For a word space $Y$ the two images have disjoint Walsh supports,
\begin{equation}\label{eq:walsh-wire-split}
 |+\rangle_Y=|\widehat 0\rangle,\qquad
 |y^\circ\rangle=|Y|^{-1/2}\sum_{\eta\ne0}\chi_\eta(y)|\widehat\eta\rangle .
\end{equation}
Thus the number of nonzero masks in a completed table equals its number of occupied cells on every surviving coordinate.

\paragraph{Reading one cell at a time.}
Fix a starting point and $t$ distinct numerical tables in query order. For our core $t=\ell$ and table $j$ has value space $Y_j=V^{r_j}$ in this order.  The first $j$ values are \emph{readable} when each address determined by the preceding values is occupied through step $j$. On this subspace let $\mathcal S_j$ leave the first $j$ path values numerical and apply centered completion elsewhere. There is no restriction on the later addresses.

On a readable prefix of length $j-1$, let $\mathcal T_j$ apply~\eqref{eq:partial-table-coisometry} only at the next address, keeping the result in the occupied numerical space of that cell. Then
\begin{equation}\label{eq:successive-completion}
 \mathcal S_{j-1}=\mathcal S_j\mathcal T_j,\qquad
 \mathcal S_0=\mathcal S_t\mathcal T_t\cdots\mathcal T_1 .
\end{equation}
Indeed, fixing the prefix fixes the next address. On this block both sides complete the same cells. Each $\mathcal T_j$ and $\mathcal S_j$ contracts on its domain. For a fixed prefix this follows from the one-cell contraction. Different controlling prefixes give orthogonal outputs because their first different values occur at a common address and stay numerical.

\paragraph{The two encodings.}
Let $G_p$ identify each exposed basis state $(I,w)$ with $|I_w\rangle$. At fixed $\omega$ use the following closed map on size $k$ and insertion on parent size $h$, respectively.
\begin{equation}\label{eq:period-closed}
 E_\omega=\tau_k\,\mathcal S_0 R_{\omega,k},\qquad
 \mathcal V_{p,\omega}=\tau_{h+1}\,\mathcal S_\ell R^0_{p,\omega,h+1}G_p .
\end{equation}
The closed map also acts at size zero. Combining the outer samples as in~\eqref{eq:outer-mean-square} gives a single map $E_\mu$. It is a contraction by Lemma~\ref{lem:partial-gram}, orthogonality across sizes before completion and contractivity of $\mathcal S_0$. The empty record gives uniform tables, so $E_\mu e=e_\mu$. All completed tables in the insertion still contain the path at $p$ with numerical answer $w$. This proves~\eqref{eq:path-insertion-reply} and gives $Z_{\mu,p}=\mathcal V_{\mu,p}\mathcal O_p$ in either direction. We abbreviate the maps to $E,Z_p$ below.

\subsection{The Classical Loss at a Fresh Point}\label{sec:period-absent}

At a fresh point we compare the completion of the parent tables with the insertion of a path to an unused partner. By~\eqref{eq:successive-completion}, we can complete the visited cells one at a time. Each step adds one occupied cell precisely when the address was vacant. Before completing the remaining cells, we project onto partial tables with one additional occupied cell in every core table. We show that this projection gives the insertion.

\begin{lemma}[Recording a fresh answer]\label{lem:period-absent}
For $c$ supported on size-$h$ matchings missing $p$ and $h<q$,
\begin{equation}\label{eq:period-absent-bound}
 \|(E-Z_p)c\|^2\le\alpha_h\|c\|^2 .
\end{equation}
\end{lemma}
\begin{proof}
Put $k=h+1$, $a=\tau_h R_hc$ and $\mathcal T=\mathcal T_\ell\cdots\mathcal T_1$, acting at each outer sample in query order. Let $\Pi^{\rm occ}_k$ project onto partial tables with $k$ occupied cells in every core table. We claim
\begin{equation}\label{eq:fresh-projection}
 \Pi^{\rm occ}_k\mathcal T a=\tau_k R^0_{p,k}G_p\mathcal O_pc .
\end{equation}
At fixed $\omega$ the projection retains just the paths that use vacant cells throughout. They all have available partners. Indeed, a partner already matched gives the same far endpoint as an old path, hence the same last address by~\eqref{eq:row-two-ends}. That cell would have been occupied. Conversely every retained insertion on the right is produced by filling these vacancies on the left.

The left side supplies independent uniform values at vacant cells. The right side supplies a uniform available partner and then one of its $H$ lists. Their amplitudes agree by~\eqref{eq:matching-flat-partner},
\[
 \frac{\tau_h}{\sqrt{|X|H}}
   =\frac{\tau_k}{\sqrt{(|X|-h)H}} .
\]
This proves~\eqref{eq:fresh-projection}. Now $Ec=\mathcal S_\ell\mathcal T a$ and $Z_pc=\mathcal S_\ell \Pi^{\rm occ}_k\mathcal T a$. Write $c'=G_p\mathcal O_pc$. By contractivity and orthogonality of the fully tested part of the insertion,
\[
 \begin{aligned}
 \|(E-Z_p)c\|^2
 &\le\|(\Id-\Pi^{\rm occ}_k)\mathcal T a\|^2\\
 &\le\|a\|^2-\|\tau_k R_k c'\|^2\\
 &=\sum_I\|c_I\|^2\left(\theta(I)-\frac1{|X|-h}\sum_w\theta(I_w)\right).
 \end{aligned}
\]
The last line uses Lemma~\ref{lem:partial-gram} twice and $c'_{I_w}=c_I/\sqrt{|X|-h}$. It gives the claimed classical loss.
\end{proof}

\subsection{Erasing a Recorded Value}\label{sec:path-erasure}

At a recorded point every visited cell is already occupied. Opening the path restores the uniform component removed by centered completion. The next lemma bounds the total squared error by the initial discrepancy and one squared deletion norm per table. Each deletion norm has a direct expression in terms of the possible values of the erased cell.

\begin{lemma}[Erasure of a path entry]\label{lem:path-erasure}
Fix a starting point and $t$ distinct numerical tables with value spaces $Y_1,\ldots,Y_t$ in query order. Let $a,b$ be supported on partial tables with $k$ occupied cells in each table. Assume the whole path is readable on $b$. Let $\mathsf{Del}_j$ replace cell $j$ of this path by a vacancy with multiplier $|Y_j|^{-1/2}$. Then
\begin{equation}\label{eq:path-counts}
 \|\mathcal S_0a-\mathcal S_t b\|^2
 \le \|a-b\|^2+\sum_{j=1}^t\|\mathsf{Del}_j b\|^2 .
\end{equation}
Write $r$ for the tables after deletion and $b_{r,y}$ for the coefficient obtained by restoring value $y$, zero if unavailable. Then
\begin{equation}\label{eq:feistel-one-erased-word}
 \|\mathsf{Del}_j b\|^2=\frac1{|Y_j|}\sum_r
           \left\|\sum_{y\in Y_j} b_{r,y}\right\|^2 .
\end{equation}
If at most $s$ values are possible for each $r$, this is at most $s\|b\|^2/|Y_j|$.
\end{lemma}
\begin{proof}
Put $a_0=a$ and $a_j=\mathcal T_j a_{j-1}$. At the selected address write $\pi_j$ for the projection onto the numerical uniform vector. Since that cell is occupied on $b$, we have $\mathcal T_j b=b-\pi_j b$. Hence
\[
 a_j-b=\mathcal T_j(a_{j-1}-b)-\pi_j b .
\]
The two terms are orthogonal. Indeed $\mathcal T_j^*\pi_j b=\mathsf{Del}_j b$ has $k-1$ occupied cells in table $j$, while $a_{j-1}$ and $b$ still have $k$ there. Earlier operations have touched only other tables. Also $\|\pi_j b\|=\|\mathsf{Del}_j b\|$, since a uniform numerical label becomes a vacancy under $\mathcal T_j^*$. Thus
\begin{equation}\label{eq:erasure-step}
 \|a_j-b\|^2
 =\|\mathcal T_j(a_{j-1}-b)\|^2+\|\mathsf{Del}_j b\|^2 .
\end{equation}
Use contractivity at each step and $\mathcal S_0a=\mathcal S_t a_t$ from~\eqref{eq:successive-completion} to obtain~\eqref{eq:path-counts}. The first $j-1$ values remain readable after deletion and determine the missing address. Grouping terms by $r$ gives~\eqref{eq:feistel-one-erased-word}, and Cauchy--Schwarz gives the last assertion.
\end{proof}

\subsection{The Cost of a Recorded Answer}\label{sec:recorded-path}

Fix $p$ and $k=h+1\le q$. Let $c$ be supported on occupied size-$k$ records, with zero sum over partners of each parent. Then $G_p\mathcal O_pc=c$. Set
\[
 a=\tau_k R_k c,\qquad b=\tau_k R^0_{p,k}c .
\]
We have $Ec=\mathcal S_0a$ and $Z_pc=\mathcal S_\ell b$. In Lemma~\ref{lem:path-erasure} the first term $\|a-b\|^2$ costs at most $\beta_h\|c\|^2$ by~\eqref{eq:relaxation-error}. We now bound the remaining terms, one per erased value.

\paragraph{Erasure constrained by a later read.}
For a nonterminal $j$ let $i$ be the first subsequent read with $P_iQ_j\ne0$. After deleting $z_j$ we can still read all intervening values because their addresses are independent of $z_j$. The address at $i$ is then $w+P_iQ_jz_j$ for a known $w$. It must be among $k$ occupied addresses. Each one allows at most $|Y_j|2^{-n\rk(P_iQ_j)}$ choices of $z_j$, so~\eqref{eq:feistel-one-erased-word} gives
\begin{equation}\label{eq:period-merge}
 \|\mathsf{Del}_j b\|^2\le k2^{-n}\|b\|^2\le k2^{-n}\|c\|^2 .
\end{equation}

\paragraph{Averaging a terminal write.}
At a terminal stage $j$, changing $z_j$ leaves all path addresses fixed. The vacancy test is therefore independent of $z_j$ and commutes with averaging over it. A test on the external answer could depend on $z_j$. This explains why the insertion in Section~\ref{sec:path-tables} checks only vacancies for the marked path.

\begin{lemma}[Erasure at a terminal stage]\label{lem:lift-coset}
Let $p$, $k=h+1$, $c$ and $b$ be as above, with $\sum_w c_{I_w}=0$ for each parent $I$. For every terminal stage $j$ in query order,
\begin{equation}\label{eq:exact-terminal-exposure}
 \|\mathsf{Del}_j b\|^2\le (2m-1)2^{-n}\|c\|^2 .
\end{equation}
\end{lemma}
\begin{proof}
Write $c$ in answer and parent coordinates, with zeros at unavailable answers. At fixed $\omega$, before placing the marked cells in the tables, the insertion for $b$ is
\[
 \tau_k\,\mathsf{Vac}\,(J_{x,\Phi}\otimes R_{\omega,h})c ,
\]
where $\mathsf{Vac}$ tests the vacancies and the lift of~\eqref{eq:lift-outer} keeps a separate value register for each stage. Let $\pi_j$ project register $z_j$ onto its uniform vector. After deletion the other values can still be read from the starting point, skipping $j$. Their addresses are independent of $z_j$. Removing these other cells recovers the parent tables. Thus grouping by the erased tables in~\eqref{eq:feistel-one-erased-word} is the same as grouping by the parent tables and all the other marked values.

Averaging register $z_j$ commutes with $\mathsf{Vac}$. Consequently
\[
 \begin{aligned}
 \|\mathsf{Del}_j b\|^2
 &=\tau_k^2\,\mathbb E_\omega
 \|\mathsf{Vac}\,(\pi_j J_{x,\Phi}\otimes R_{\omega,h})c\|^2\\
 &\le\mathbb E_\omega\|(\pi_j J_{x,\Phi}\otimes\Id)c\|^2 .
 \end{aligned}
\]
We used $\tau_k\le1$ and dropped two contractions at each fixed $\omega$ before taking the expectation.

Put $M_j=(\im Q_j)\otimes V$. In~\eqref{eq:lift-outer}, averaging $z_j$ averages the endpoint $y=x+Q_{\rm all}z$ over $y+M_j$. For an answer vector $v$ the resulting coefficient at $z$ is
\[
 \frac1{\sqrt H\,|M_j|}\sum_{a\in M_j}v\bigl(\Phi^{-1}(y+a)\bigr).
\]
Each endpoint occurs $H$ times, so
\begin{equation}\label{eq:coset-projection}
 \|\pi_j J_{x,\Phi}v\|^2=\|\mathcal A_{M_j}\sT_\Phi v\|^2 .
\end{equation}
The coefficients on each parent are independent of $\omega$ and still sum to zero. The space $M_j$ has at least $2^n$ elements since $Q_j\ne0$. Finally $\Phi^{-1}$ has law $D(n)$ for a forward call and $\overleftarrow B(n)$ for an inverse call. Both lists pass the rank test. Lemma~\ref{lem:joint-cosets} with the parent as workspace proves the bound.
\end{proof}

Summing over the two kinds of stage as in~\eqref{eq:erasure-budget}, we obtain from~\eqref{eq:path-counts}, \eqref{eq:period-merge} and~\eqref{eq:exact-terminal-exposure}
\begin{equation}\label{eq:cca-occupied-cost}
 \|(E-Z_p)c\|^2\le(\beta_h+r_h)\|c\|^2 .
\end{equation}

\subsection{The Quantum Bound over All Record Sizes}\label{sec:combined-sizes}

A superposition can contain records of several sizes. Opening a path leaves one marked cell uncentered in each numerical table. In the first table the number of nonzero Walsh masks therefore determines the parent size up to one.

\begin{lemma}[Errors at adjacent parent sizes]\label{lem:path-sizes}
Fix $p$ and write $\Delta_p=E_\nu-Z_{\nu,p}$. Decompose $c=\sum_{h=0}^i(a_h+o_h)$ by parent size $h$ and by absence or occupation at $p$. Suppose
\[
 \|\Delta_p a_h\|\le A_h\|a_h\|,\qquad
 \|\Delta_p o_h\|\le B_h\|o_h\|
\]
and that $\Delta_p(a_h+o_h)$ has only $h$ or $h+1$ nonzero Walsh masks in the first table in query order. Then
\begin{equation}\label{eq:degree-sum-three}
 \|\Delta_p c\|^2\le 2\max_{h\le i}(A_h^2+B_h^2)\|c\|^2 .
\end{equation}
\end{lemma}
\begin{proof}
Put $c_h=a_h+o_h$. Cauchy--Schwarz and orthogonality at input give $\|\Delta_p c_h\|^2\le(A_h^2+B_h^2)\|c_h\|^2$. In the projection $\Pi_j$ onto $j$ nonzero masks, only $c_j$ and $c_{j-1}$ can contribute. Hence
\[
 \|\Delta_p c\|^2=\sum_j\|\Pi_j\Delta_p c\|^2
 \le2\sum_{j,h}\|\Pi_j\Delta_p c_h\|^2
 =2\sum_h\|\Delta_p c_h\|^2 .
\]
The $c_h$ are orthogonal, giving~\eqref{eq:degree-sum-three}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:period-encoding}]
The classical inequality follows from Lemma~\ref{lem:common-weights} as shown after~\eqref{eq:matching-losses}. For the quantum inequality take $c\in\mathcal R^\circ_{p,i}$. Each occupied component $o_h$ separately has zero partner sums. Lemma~\ref{lem:period-absent} and~\eqref{eq:cca-occupied-cost} therefore allow $A_h^2=\alpha_h$ and $B_h^2=\beta_h+r_h$ in Lemma~\ref{lem:path-sizes}.

In both encodings the $h$ parent cells in the first table are centered. The extra cell, when present, is centered in $E$ and numerical in $Z_p$. By~\eqref{eq:walsh-wire-split}, only the two counts $h,h+1$ of nonzero masks can occur. Lemma~\ref{lem:path-sizes} thus gives
\[
 (\eta_i^\circ)^2\le 2\max_{h\le i}(\alpha_h+\beta_h+r_h).
\]
Substitution in~\eqref{eq:one-sided-opening} yields~\eqref{eq:period-open}.
\end{proof}

\section{Period Bounds for Quantum CCA Security}\label{sec:period-search}

Theorem~\ref{lem:period-quantum} requires a core whose repeated reads span the input and two outer lists that pass the rank test in both orders. If $r$ periods pass both tests, we can place $r$ periods on each side of a core of two complete periods.

\begin{corollary}[Quantum security from the forward and reverse rank tests]\label{thm:rank-transfer}
Suppose $F(W^r)$ and $F(\overleftarrow{W^r})$ for a positive integer $r$. With independent uniform functions at every occurrence, for every $n\ge1$ and integer $q\ge0$,
\begin{equation}\label{eq:rank-to-q-cca}
 \Adv_\pm^{\mathrm q}(W^{2r+2}(n),q)
 \le 32\sqrt{rL+2L+2^{2L}}\;q^{3/2}2^{-n/2}.
\end{equation}
\end{corollary}
\begin{proof}
Full forward rank gives classical CPA security at $r$ periods by Corollary~\ref{cor:cpa-period}. Thus Lemma~\ref{lem:invariant-obstruction} excludes a common invariant difference space. By Lemma~\ref{lem:stage-graph}, $W$ has both spans full and a strongly connected graph.

First suppose $r\le\rho$. In Theorem~\ref{lem:period-quantum} take
\[
 B=D=W^r,\qquad A=W^2,\qquad s=L,\qquad m=rL\le L^2 .
\]
Both copies of $W^r$ pass the rank test in both orders, and the first $L$ reads of $A$ span the input. Substituting $m=rL$ in~\eqref{eq:period-quantum-bound} gives~\eqref{eq:rank-to-q-cca}.

If $r>\rho$, Lemma~\ref{lem:period-growth} gives both ranks at $\rho$. The case just proved therefore applies at $2\rho+2$ periods. Append $2(r-\rho)$ independent periods using Corollary~\ref{cor:opening-composition}. This preserves the bound at the same query budget, and the coefficient at $\rho$ is no larger than the one at $r$.
\end{proof}

Under~\eqref{eq:period-escape}, $r=\rho=\min\{d,L\}$ gives $2\rho+2$ periods. To save two periods we need only repeat a set of reads spanning the input. The rest of the two central periods can then contribute to the outer lists.

\subsection{A Shorter Core across a Period Boundary}\label{sec:period-cuts}

Assume throughout that $W$ has no common invariant difference space. Then $\rho\ge2$ because a single stage has a proper read span. Choose positions $v<w$ of $W$. Start the core at $v$ in one period and finish it at $w$ in the next. This gives
\begin{equation}\label{eq:period-rotated}
 A=W[v:L]W[1:w]=W'W[v:w],\qquad
 W'=W[v:L]W[1:v-1].
\end{equation}
Thus $A$ is a period of the cyclic shift $W'$ followed by a second copy of $W[v:w]$. It satisfies~\eqref{eq:repeated-core} if the reads in this interval span the input. We may include stage $v$ in both the entrance and the core, and stage $w$ in both the core and the exit. Adjacent copies of a stage merge in law by~\eqref{eq:group-shear-def}.

To choose the cuts we need to know how far back to trace a read before it inherits all input forms. We first give a length that guarantees full rank for any consecutive list, then consider shorter lists.

Starting at position $v$, trace the reads that contribute to its inherited space by following a chain of positions
\begin{equation}\label{eq:backward-chain}
 v=i_1,i_2,\ldots,i_s,\qquad P_{i_j}Q_{i_{j+1}}\ne0\quad(1\le j<s).
\end{equation}
At each step take the nearest earlier occurrence of $i_{j+1}$. Since $P_tQ_t=0$, consecutive positions differ. Each step moves back at most $L-1$ stages. It crosses a period boundary precisely when $i_{j+1}>i_j$.

\begin{lemma}[Rank on consecutive stages]\label{lem:consecutive-rank}
Any $\rho(L-1)+1$ consecutive stages of the repeated wiring pass the rank test in both orders.
\end{lemma}
\begin{proof}
By~\eqref{eq:period-expansion}, $\mathcal E_W^{s-1}(\operatorname{row}(P_v))$ is the span of the reads reached by chains of at most $s$ positions. Indeed, a write affects a sum of read spaces precisely when it affects some summand. By~\eqref{eq:growth-iterations} the span is full at $s=\rho$.

Each of the last $L$ stages has at least $\rho(L-1)+1-L=(\rho-1)(L-1)$ stages before it. This accommodates every chain of at most $\rho$ positions ending at that read. All of the last $L$ stages are therefore full, and their writes span because these stages cover one complete period. The same reasoning applies in reverse order.
\end{proof}

When $d<L$, the preceding length bound need not locate suitable cuts. Suppose a position $v$ still lacks an input form after $d-1$ periods. Any chain supplying that form must cross at least $d-1$ period boundaries. A shortest such chain has a useful ordering, which will determine the cuts.

\begin{lemma}[A chain of independent reads]\label{lem:period-chain}
Suppose $d<L$ and $H_v^{(d-1)}$ is proper. There is a chain $v=i_1<\cdots<i_d$ as in~\eqref{eq:backward-chain} and a basis $p_1,\ldots,p_d$ with $p_j\in\operatorname{row}(P_{i_j})$ such that, for $1\le j<d$,
\begin{equation}\label{eq:period-chain}
 \begin{aligned}
 H_v^{(j)}&=\langle p_1,\ldots,p_j\rangle,\\
 p_jQ_{i_{j+1}}&\ne0,\qquad p_jQ_{i_k}=0\quad(j+1<k\le d).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Choose a shortest chain from $v$ reaching a read outside $H_v^{(d-1)}$. It has at most $d$ positions by~\eqref{eq:growth-iterations}. With fewer positions, or with even one step inside a period, the chain would cross at most $d-2$ boundaries. It would then fit inside $W^{d-1}$ when traced from the last occurrence of $v$. This would put the final read in $H_v^{(d-1)}$. Thus the chain has $d$ positions and crosses a boundary at every step, so $i_1<\cdots<i_d$.

For $j<d$ choose $p_j\in\operatorname{row}(P_{i_j})$ detecting $Q_{i_{j+1}}$ and a column $u_j$ of that matrix with $p_j u_j=1$. If $p_jQ_{i_k}\ne0$ for $k>j+1$, we could skip directly to $i_k$. Hence $(p_a u_j)_{a,j<d}$ is lower triangular with diagonal ones. Both the $d-1$ rows $p_j$ and the $d-1$ columns $u_j$ are independent. The chain through $i_j$ fits into $j$ periods, giving $p_1,\ldots,p_j\in H_v^{(j)}$. These spaces grow strictly until full by~\eqref{eq:period-growth}. Since $H_v^{(d-1)}$ is proper, $\dim H_v^{(j)}=j$ for $j<d$. Choose $p_d$ in $\operatorname{row}(P_{i_d})$ outside $H_v^{(d-1)}$ to complete the basis.
\end{proof}

When a rank is deficient after $d-1$ periods and $d<L$, the chain in Lemma~\ref{lem:period-chain} tells us how far the corresponding outer list must extend into the next period. We now show that the two cuts still leave enough reads between them.

\begin{lemma}[An interval with full read span]\label{lem:period-interval}
There are positions $1\le v<w\le L$ such that $W[v:w]$ has full read span and both lists
\begin{equation}\label{eq:period-outers}
 B=W^{\rho-1}W[1:v],\qquad D=W[w:L]W^{\rho-1}
\end{equation}
pass the rank test in both orders.
\end{lemma}
\begin{proof}
If $\rho=L$, take $v=1,w=L$. Each outer list has length $\rho(L-1)+1$, so Lemma~\ref{lem:consecutive-rank} applies. The same endpoints work if $W^{\rho-1}$ already passes both ranks, since extending a list at either end preserves its full stages. In both cases $W[v:w]=W$ has full read span.

Suppose now that $\rho=d<L$ and put
\[
 K_+=\im C_{W^{d-1}},\qquad K_-=\im C_{(\overleftarrow W)^{d-1}} .
\]
We may assume that $K_+$ is proper. Indeed, reversing $W$ and replacing $(v,w)$ by $(L+1-w,L+1-v)$ exchanges $B,D$ and reverses each list.

\emph{Forward ranks.}
Choose the last position $v$ with $\im Q_v\not\subseteq K_+$. Such a position exists because the writes span. Its last occurrence in $W^{d-1}$ cannot be full, so Lemma~\ref{lem:period-chain} gives a chain $v=i_1<\cdots<i_d$. The writes at $i_2,\ldots,i_d$ lie in $K_+$ and contain the $d-1$ independent columns $u_j$ from the proof of that lemma. They therefore span $K_+$. The write at $v$ completes the span.

Both $B$ and $D$ contain $W^{d-1}$, so it suffices to find a full occurrence of $v$ in each. In $B$ the occurrence in period $d$ is full by~\eqref{eq:period-growth}. In $D$ any $w\le i_d$ suffices. Starting at $i_d$ in the initial suffix, we can follow the predecessor edges to $i_{d-1},\ldots,i_1$ in successive periods. Thus the last occurrence of $v$ inherits the entire basis.

\emph{Reverse ranks.}
If $K_-$ is full, take $w=i_d$. The interval contains the whole chain, and both reverse ranks hold. Otherwise apply the forward argument to the reversed period. In the original numbering its chain is $w=j_1>j_2>\cdots>j_d$, where $w$ is the first position writing outside $K_-$. We have $w\le i_d$, since otherwise all forward chain writes would lie in $K_-$. Likewise $j_d\le v$ since the reverse chain writes span. The first inequality gives both forward ranks. In reversed numbering the second reads $L+1-v\le L+1-j_d$, so the forward argument for the reversed period gives $F(\overleftarrow D)$ and $F(\overleftarrow B)$.

\emph{Reads between the cuts.}
In the first reversed period the inherited space at $w$ is a line $\langle g\rangle$ by~\eqref{eq:period-chain}. Thus $g$ spans $\operatorname{row}(P_w)$ and $gQ_w=0$. If $gQ_t\ne0$ for some $t>w$, then $t$ would be a predecessor of $w$ in this period. Its nonzero read space would lie in $\langle g\rangle$, contradicting $P_tQ_t=0$. Hence $gQ_t=0$ for all $t\ge w$.

Since the forward chain writes span, $gQ_{i_a}\ne0$ for some $i_a<w\le i_d$. In the reversed list we have the predecessor path
\[
 \underbrace{i_d\to i_{d-1}\to\cdots\to i_a}_{\text{first period}}
 \ \longrightarrow\
 \underbrace{w}_{\text{second period}} .
\]
At this second occurrence of $w$ the inherited space has dimension two by~\eqref{eq:period-chain} if $d>2$ and by~\eqref{eq:period-growth} if $d=2$. It contains the independent rows $p_a,\ldots,p_d$, so $d-a+1\le2$. As $a<d$, we have $a=d-1$. On the plane spanned by $p_{d-1},p_d$, the kernel of $p\mapsto pQ_{i_d}$ is $\langle p_d\rangle$, since $p_{d-1}$ detects this write and $p_d$ annihilates it. The nonzero row $g$ lies in that kernel, so $g=p_d$. Thus the positions $i_1,\ldots,i_{d-1}$ all lie in $[v,w)$ and the read at $w$ completes the basis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:universal-periods}(ii)]
Choose $v,w,B,D$ as in Lemma~\ref{lem:period-interval} and take $A,W'$ from~\eqref{eq:period-rotated}. The cyclic shift $W'$ has a strongly connected stage graph and full write span by Lemma~\ref{lem:stage-graph}. Its first $s=w-v+1$ reads span the input. Each outer list has at most $m=\rho L\le L^2$ stages and passes the rank test in both orders. These are the hypotheses of Theorem~\ref{lem:period-quantum}.

In execution order,
\[
 BAD=W^{\rho-1}\,
 \underbrace{W[1:v]W[v:L]}_{\text{two copies of stage }v}\,
 \underbrace{W[1:w]W[w:L]}_{\text{two copies of stage }w}\,
 W^{\rho-1}.
\]
At each boundary the two copies read the same address because $P_tQ_t=0$. Their functions add to a single independent uniform function. Merging the two boundary pairs therefore gives the law of $W^{2\rho}(n)$. With $m=\rho L$, the coefficient in~\eqref{eq:period-quantum-bound} is $32\sqrt{\rho L+2L+2^{2L}}$, as required in~\eqref{eq:universal-round-adv}.
\end{proof}

For balanced Feistel, $W=(\sR,\sL)$ and $\rho=2$. The cuts $v=1,w=2$ give three rounds on each side of a four-round core. Merging the two boundary pairs leaves eight rounds. The general proof needs the stored entries to determine their grouping into paths. A three-round Feistel core can admit several groupings. Part~III averages over those groupings and controls the resulting amplitudes, which allows the shorter core.

\part{Quantum Security of Balanced Feistel}
\section{Quantum Security of Balanced Feistel}\label{sec:feistel-primal}

The graph criterion of Lemma~\ref{lem:stage-graph} settles eventual security for balanced Feistel. The minimum round counts require a separate analysis.  Corollary~\ref{cor:perfect-indistinguishability} gives the same criterion for zero advantage under CPA and CCA. Balanced Feistel separates the two models when the goal is negligible advantage. At four rounds we can bound the advantage of every adaptive quantum encryption strategy, while a strategy with access to decryption can still distinguish with high probability.

\subsection{Minimum Round Counts}\label{sec:balanced-results}\label{sec:feistel-minima}

On $X=V^2$, let $\Feis_r$ denote the permutation given by the $r$ alternating updates of Example~\ref{ex:balanced-example}, starting with $\sR_{F_1}$. Write $\mu_r=\law(\Feis_r)$.{} For $W=(\sR,\sL)$, the permutation $W^j(n)$ has law $\mu_{2j}$.

\begin{theorem}[Quantum security of balanced Feistel]\label{thm:balanced-feistel-flagship}\label{thm:security}
For independent uniform round functions $F_i\colon V\to V$, every $n\ge1$ and every integer $q\ge0$,
\begin{equation}\label{eq:feistel-sharp-bound}
 \begin{aligned}
 \Adv_+^{\mathrm q}(\mu_r,q)&\le \min\{1,24q^{3/2}/2^{n/2}\} && (r\ge4),\\
 \Adv_\pm^{\mathrm q}(\mu_r,q)&\le \min\{1,24q^{3/2}/2^{n/2}\} && (r\ge5).
 \end{aligned}
\end{equation}
The second bound permits a superposition of encryption and decryption in each call to~\eqref{eq:oracle}. In either case advantage at least $\delta>0$ requires $q\ge(\delta/24)^{2/3}2^{n/3}$.
\end{theorem}

It suffices to treat four rounds under CPA and five under CCA. We construct insertions satisfying~\eqref{eq:path-insertion-reply} for each possible reply. Corollary~\ref{cor:opening-composition} then covers every additional independent round at the same query budget. The difficulty is that the same table entries can form several collections of paths. The closed encoding averages over these possibilities, but answering a query singles out one path and restricts the average.

For each law we need to bound the squared cost of opening a path at step $i$ by $O((i+1)2^{-n})$ for $0\le i<2^n$. Indeed, Lemma~\ref{prop:path-opening} sums the opening errors, and $\sum_{i<q}\sqrt{i+1}\le q^{3/2}$. Section~\ref{sec:feistel-proof-strategy} describes the construction. The proof concludes in Section~\ref{sec:feistel-degrees}.

The lower bounds on rounds use the tests of Kuwakado and Morii~\cite{kuwakado-morii} and Ito et al.~\cite{ito-feistel}, with the extension to random round functions for CPA described in Section~\ref{sec:feistel-ideal-law}. We give explicit bounds with the same sampled permutation used throughout the experiment.

\begin{proposition}[Three rounds under CPA and four under CCA]\label{prop:feistel-short}
For every $n\ge1$,
\begin{equation}\label{eq:feistel-short-bound}
 \Adv_+^{\mathrm q}(\mu_3,5n)\ge1-2^{7-n},\qquad
 \Adv_\pm^{\mathrm q}(\mu_4,15n)\ge1-2^{7-n}.
\end{equation}
In each case the test proving the bound accepts every choice of the round functions with certainty.
\end{proposition}

\begin{corollary}[Minimum numbers of rounds]\label{cor:feistel-rounds}
With independent uniform round functions the minimum numbers of balanced Feistel rounds for security against polynomially many queries are four under Q2-CPA and five under Q2-CCA.{} For the two-round period $W=(\sR,\sL)$ the first secure periods are therefore two and three, respectively.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:balanced-feistel-flagship} gives security at four and five rounds, respectively. Proposition~\ref{prop:feistel-short} excludes the preceding round count in each model. The three-round test also applies under CCA. For $r=1,2$, appending independent rounds gives $\Adv_+^{\mathrm q}(\mu_r,10n)\ge\Adv_+^{\mathrm q}(\mu_3,5n)$ by Lemma~\ref{lem:adv-affine}(ii). This excludes all shorter lengths.{} Count complete periods by rounding up $4/2$ and $5/2$.
\end{proof}

\paragraph{Earlier bounds.}
Hosoyamada and Iwata~\cite[full version, Theorem~3]{hosoyamada-iwata} claimed adaptive quantum CPA security for four rounds. Bhaumik et al.~\cite[Section~4.2, Eqs.~(12)--(13)]{bhaumik-bad-norms} identified a gap in the proof. The collision condition in that step can be independent of the fresh value being averaged over, so it can hold for every choice of that value. Bhaumik et al.~\cite[Theorem~2]{bhaumik-bad-norms} prove a four-round bound of order $q^3 2^{-n/2}$ for one joint nonadaptive query on $q$ inputs, with a uniform random function as the ideal oracle. In~\eqref{eq:feistel-sharp-bound} the queries are adaptive and the ideal oracle is a uniform permutation.

A separate result of Hosoyamada and Iwata~\cite[full version, Theorem~4 and Appendix~G]{hosoyamada-iwata} gives constant advantage against four rounds under quantum CPA with $O(2^{n/3})$ queries. Their block length is $2n$ in our notation. Together with~\eqref{eq:feistel-sharp-bound}, this gives query complexity $\Theta(2^{n/3})$ for constant advantage under Q2-CPA at four rounds.

For the same two-way XOR oracle as in~\eqref{eq:oracle}, Carolan~\cite[full version, Eq.~(54) and Theorem~6.5]{carolan} gives a trace-norm bound of order $q^3 2^{-n/2}$ at seven rounds on $2n$-bit blocks. It implies that constant advantage requires $\Omega(2^{n/6})$ queries. Equation~\eqref{eq:feistel-sharp-bound} raises this lower bound to $\Omega(2^{n/3})$ and applies from five rounds onward. The bound leaves open the query complexity for constant advantage against five rounds under Q2-CCA.

\subsection{Distinguishability with One Fewer Round}\label{sec:feistel-ideal-law}

In Example~\ref{ex:three-period-tests} the{} first output word of three rounds depends on the second input word only through its translate by $F_1(a)$. Varying the first input word gives the two translates used in the CPA test. In four rounds, decrypting, translating one word and encrypting gives a similar relation at the other end.

Each test collects $5n$ Walsh masks. The CPA test needs one forward call per mask. The CCA test needs two inverse calls and one forward call, including the call that clears the intermediate answer. Since the oracle is sampled only once, the ideal analysis must account for all $5n$ measurements of the same permutation.

To select one output word we use the truncation procedure of Hosoyamada and Sasaki~\cite[Section~5.2]{hosoyamada-sasaki-projection}, also used by Sun et al.~\cite[preprint, Section~2.4]{sun-type1-qcca}.

\begin{lemma}[One word of a composition]\label{lem:projected-query}
Let $X=V^2$, let $G,H\colon X\to X$ have XOR oracles and let $\tau$ be a public permutation of $X$. For $j\in\{1,2\}$ write $\operatorname{pr}_j\colon V^2\to V$ for projection onto word $j$. The XOR oracle for $\operatorname{pr}_j\circ H\circ\tau\circ G$ can be implemented with two calls to $G$ and one to $H$. If $G$ is public, one call to $H$ suffices.
\end{lemma}
\begin{proof}
Compute $G(x)$ in a zero register and apply $\tau$ to it. Query $H$ with the answer register for word $j$ in state $|z\rangle$ and the other in $|+\rangle_V$. XOR by any word fixes $|+\rangle_V$. Undo $\tau$ and the first query. This clears the intermediate register and leaves $|z+\operatorname{pr}_j H\tau G(x)\rangle$ in the selected word.
\end{proof}

In each test we use the permutation $P$ to evaluate a function $f_P\colon D\to V$ on $D=\F\times V$. We collect $5n$ masks using Simon's procedure~\cite{simon} and accept if they fail to span $D$.

The following identity lets us analyze all the measurements made with one fixed permutation. For a unit vector $|\varphi\rangle\in\C^D\otimes\mathcal H$, the Walsh measurement on the first register yields a mask $w$ orthogonal to $s$ precisely on the image of $(\Id+X_s)/2$. Here $X_s$ translates by $s$. Taking the squared length of this projection for $|\varphi\rangle=|D|^{-1/2}\sum_{x\in D}|x\rangle|f_P(x)\rangle$ gives the identity of Kaplan et al.~\cite[preprint, Appendix~0.A, Eq.~(3)]{kllnp-simon}
\[
 \Pr[w\in s^\perp\mid P]=\tfrac12(1+p_s),\qquad
 p_s=\langle\varphi|(X_s\otimes\Id)|\varphi\rangle
 =\Pr_{x\in D}[f_P(x)=f_P(x+s)] .
\]
A period $s\ne0$ gives $p_s=1$, forcing every mask into $s^\perp$.

\paragraph{The shift under CPA.}
Fix distinct $a_0,a_1\in V$. Kaplan et al.~\cite[Section~3.1]{kllnp-simon} and Santoli and Schaffner~\cite[Section~3]{santoli-schaffner} extended the test of Kuwakado and Morii~\cite{kuwakado-morii} to random round functions. In our coordinates a forward query on $(a_b,u)$ gives
\[
 f_P(b,u)=a_b+\operatorname{pr}_1P(a_b,u),\qquad
 f_{\Feis_3}(b,u)=F_2(u+F_1(a_b)).
\]

Changing $b$ and adding $F_1(a_0)+F_1(a_1)$ to $u$ leaves the argument of $F_2$ unchanged.

\paragraph{The shift under CCA.}
We use the test of Ito et al.~\cite{ito-feistel} with the query directions reversed. Fix distinct $c_0,c_1\in V$ and set $\tau'(a,w)=(a,w+c_0+c_1)$. To evaluate $\Psi_P=P\tau'P^{-1}$, decrypt, shift the second word by $c_0+c_1$ and encrypt. Define
\[
 f_P(b,a)=c_{b+1}+\operatorname{pr}_2\Psi_P(a,c_b)
 \qquad (b+1\text{ in }\F).
\]
Using $c_{b+1}$ in place of $c_b$ as the output offset adds the same constant $c_0+c_1$ for both values of $b$, preserving all periods. Lemma~\ref{lem:projected-query} with $(G,\tau,H)=(P^{-1},\tau',P)$ evaluates this function with two inverse queries and one forward query.

For $P=\Feis_4$, undoing rounds four and three gives $v=a+F_4(c_b)$ and $u=c_b+F_3(v)$. Round one adds a function of the first word to the second, so the shift $\tau'$ commutes with it. The shifted second word after round one is therefore $u'=c_{b+1}+F_3(v)$. Round two now gives $v+F_2(u)+F_2(u')$ in the first word. The unordered pair $\{u,u'\}$ depends only on $v$, and round three gives
\[
 f_{\Feis_4}(b,a)=F_3(v)+F_3\bigl(v+F_2(c_0+F_3(v))+F_2(c_1+F_3(v))\bigr).
\]
Here $b$ enters only through $v$. The two functions therefore have the respective nonzero periods
\[
 \begin{aligned}
 s_{\Feis_3}&=(1,F_1(a_0)+F_1(a_1)),\\
 s_{\Feis_4}&=(1,F_4(c_0)+F_4(c_1)).
 \end{aligned}
\]

All masks lie in the corresponding hyperplane, so acceptance is certain even if the function has further collisions. The $5n$ samples use $5n$ forward queries in the first test and $15n$ queries in the second.

Under the ideal law, condition on the sampled permutation $P$ before considering the $5n$ measurements. If $p_s\le1/2$ for every $s\ne0$, then each fixed $s$ is orthogonal to all $5n$ masks with probability at most $(3/4)^{5n}$. The masks fail to span only when such a nonzero $s$ exists. Summing the probabilities and averaging over $P$ gives
\begin{equation}\label{eq:translation-repetition}
 \Pr_*[\mathrm{accept}]
 \le \Pr_*\!\left[\max_{s\ne0} p_s>1/2\right]+(|D|-1)(3/4)^{5n}.
\end{equation}

\begin{lemma}[Repeated sampling under the ideal law]\label{lem:feistel-ideal-sampling}
For $n\ge2$, each test of Proposition~\ref{prop:feistel-short} accepts with probability at most $114\cdot2^{-n}$ when its $5n$ samples use the same uniform permutation $P$ of $V^2$.
\end{lemma}
\begin{proof}
Fix $s\ne0$. Translation by $s$ partitions $D$ into $2^n$ pairs. Let $A_j$ be the event that $f_P$ agrees on pair $j$, so $p_s=2^{-n}\sum_j\mathbf1_{A_j}$. We bound its second moment using the two- and four-point matrices of Section~\ref{sec:pushforward}.

For $m\in\{1,2\}$ choose distinct pairs with indices $j_1,\ldots,j_m$. Let $\mathbf x$ list their $2m$ points in $X$ under the embedding $(b,u)\mapsto(a_b,u)$ for CPA or $(b,a)\mapsto(a,c_b)$ for CCA. Write $\lambda$ for the law of $P$ or $\Psi_P$, respectively. Each agreement prescribes the XOR of one word of the two images. Let $\mathcal Y$ consist of distinct image tuples satisfying these $m$ constraints. By~\eqref{eq:tuple-lift},
\[
 \Pr_*\!\left[\bigcap_{\ell=1}^m A_{j_\ell}\right]
  =\sum_{\mathbf y\in\mathcal Y}K_\lambda^{(2m)}[\mathbf y,\mathbf x].
\]

In CPA the column is uniform on distinct image tuples. In CCA the uniform conjugate $\Psi_P$ of the fixed-point-free involution $\tau'$ gives a uniform perfect matching on $X$. Each possible edge among the $2m$ points occurs with probability $1/(2^{2n}-1)$. The probability of at least one such edge is at most $\binom{2m}{2}/(2^{2n}-1)$. Outside this event all distinct tuples in their complement have the same mass by symmetry.

In either uniform tuple count, fix the first image of each pair. The $m$ remaining images admit at least $(2^{2n}-7)^m$ distinct assignments, since at most $2m$ points are excluded and there are $2m$ image positions. The XOR constraints permit at most $(2^n)^m$ assignments. Thus
\[
 \Pr_*\!\left[\bigcap_{\ell=1}^m A_{j_\ell}\right]
 \le \frac{6}{2^{2n}-1}
      +\left(\frac{2^n}{2^{2n}-7}\right)^m
 \le 8\cdot2^{-2n}+\bigl(2^{1-n}\bigr)^m .
\]
Only CCA needs the first summand. For the last inequality use $2^{2n}-7\ge 2^{2n-1}$ and $n\ge2$. Averaging over the ordered choices of two pairs, the two indices agree with probability $2^{-n}$. Consequently
\[
 \begin{aligned}
 \mathbb E_*p_s^2
 &=2^{-2n}\left(\sum_j\Pr_*[A_j]+\sum_{j\ne k}\Pr_*[A_j\cap A_k]\right)\\
 &\le 8\cdot2^{-2n}+2^{-n}2^{1-n}+(2^{1-n})^2
 =14\cdot2^{-2n}.
 \end{aligned}
\]
Markov's inequality and a union bound over all $2^{n+1}-1$ nonzero shifts give $\Pr_*[\max_{s\ne0} p_s>1/2]\le112\cdot2^{-n}$.

Equation~\eqref{eq:translation-repetition} now bounds the acceptance probability by
\[
 112\cdot2^{-n}+(2^{n+1}-1)(3/4)^{5n}\le114\cdot2^{-n},
\]
since $(3/4)^5<1/4$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:feistel-short}]
The tests accept every choice of the round functions, since the sampled masks lie in the hyperplanes determined by the periods above. For $n\ge2$ the ideal acceptance probability is at most $114\cdot 2^{-n}\le 2^{7-n}$ by Lemma~\ref{lem:feistel-ideal-sampling}. For $n=1$ the right sides of~\eqref{eq:feistel-short-bound} are negative.
\end{proof}

\subsection{Proof Strategy for the Upper Bounds}\label{sec:feistel-proof-strategy}

The four-round CPA and five-round CCA constructions share three inner rounds and a round at the entrance. The fifth round acts at the exit. This difference determines the record we use to compare each construction with a uniform permutation.

\paragraph{The choice of record.}
A forward query addresses an input cell. A two-way query can also address an output, so the record must give the same pair when read from either endpoint. We use the forward records of Definition~\ref{def:cpa-numerical-ref} for CPA and the matchings of Definition~\ref{def:cca-matching-ref} for CCA. In each model the reference is shared by Feistel and the uniform permutation.

In either model, one closed encoding must serve every query. Opening the record at a specified point makes its answer readable. The bound on the change of encoding must hold on a superposition of records, even when some contain the queried pair and others do not.

\paragraph{Pairings of table entries.}
A record specifies the endpoints of paths through the round tables. Several pairings of the same table entries can realize different collections of paths. Summing all their amplitudes can increase the norm. We instead average the amplitudes over the pairings allowed by the Walsh masks. A query singles out one path and hence restricts the average. The key estimate is that fixing the entrance state of that path leaves its first mask uniformly weighted. Each competing middle value then selects only one of the $2^n$ masks. With $k$ paths the squared error from marking one path is at most $(k-1)2^{-n}$ on unit vectors (Lemma~\ref{lem:feistel-mark}).

For a fresh query, the analogous cost comes from reserving the cells required by a new path. Section~\ref{sec:feistel-pairing} constructs the encodings. Section~\ref{sec:feistel-sum} proves the opening estimate for both cases and combines them using the Walsh supports of the resulting table states.

\section{Pairing Feistel Table Entries in the Walsh Basis}\label{sec:feistel-pairing}\label{sec:q2-dual}

In Part~II full rank controlled the endpoints of a path and repeated reads let us recover which cells belonged together.  A Feistel record specifies the endpoints of several paths through the round tables. The closed encoding of Definition~\ref{def:path-opening} must combine these paths into one state of the tables without increasing the norm. To open the record we must also be able to single out the path that answers a particular query. The difficulty is that the same table entries can belong to several different collections of paths.

\subsection{The Three-Round Core}\label{sec:feistel-mixed-records}\label{sec:feistel-outer}

Set $T_i=F_{i+1}$ for $i=1,2,3$ and $\phi=\sR_{F_1}$. In five rounds set $\psi=\sR_{F_5}$. The common core and the two permutations are
\begin{equation}\label{eq:flank-core-flank}
 Q=\sL_{T_3}\circ\sR_{T_2}\circ\sL_{T_1},\qquad
 \Feis_4=Q\circ\phi,\qquad \Feis_5=\psi^{-1}\circ Q\circ\phi ,
\end{equation}
since $\sR_{F_5}$ is an involution.

For comparison with the uniform permutation, keep the same three independent uniform core tables. In the ideal experiment replace $\phi$ and, in CCA, $\psi$ by independent uniform permutations of $V^2$, independent of the core. In either model the uniform choice of $\phi$ makes the composition uniform. The CCA ideal law is the masked Feistel construction of Carolan~\cite[full version, Fig.~2]{carolan} and Huang et al.~\cite[Fig.~1 and Lemma~1]{huang-feistel-tools}. In both experiments let $\omega=\phi$ under CPA and $\omega=(\phi,\psi)$ under CCA. Write $\nu$ for the law induced by the private sample $(\omega,T_1,T_2,T_3)$ as in Definition~\ref{def:realization}.

Fix the outer sample $\omega$ and an external pair $x\mapsto y$. The input to $Q$ is $(a,u)=\phi(x)$ and its output is $(z,w)=y$ under CPA or $(z,w)=\psi(y)$ under CCA. As Figure~\ref{fig:three-table-core} shows, the intermediate states $(v,u)$ and $(v,w)$ share one word $v$. The endpoints fix the middle value $m=u+w$ and leave $v$ free. The three table entries must satisfy
\begin{equation}\label{eq:feistel-affine-trail}
 T_1(u)=a+v,\qquad T_2(v)=m=u+w,\qquad T_3(w)=z+v .
\end{equation}
For each $v$ the three prescribed entries occur with probability $2^{-3n}$. Distinct choices of $v$ prescribe different values at $T_1(u)$. Thus the probability that the permutation maps $x$ to $y$ is $2^{-2n}$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=stealth,
  font=\small,
  wire/.style={thick},
  fbox/.style={draw, rounded corners=2pt, fill=blue!7, minimum width=0.68cm, minimum height=0.48cm, inner sep=1pt},
  xor/.style={draw, circle, inner sep=0pt, minimum size=0.32cm, thick},
  dot/.style={fill, circle, inner sep=1.2pt}
]
  \def\yT{1.12}
  \def\yB{0.0}
  \def\yM{0.56}
  \node[left] at (0,\yM) {$x$};
  \node[right] at (10.4,\yM) {$y$};
  \draw[dashed, rounded corners=2pt, fill=black!4] (0.42,-0.22) rectangle (1.12,1.50);
  \node at (0.77,\yM) {$\phi$};
  \draw[wire] (0,\yT) -- (0.42,\yT);
  \draw[wire] (0,\yB) -- (0.42,\yB);
  \draw[dashed, rounded corners=2pt, fill=black!4] (9.28,-0.22) rectangle (9.98,1.50);
  \node at (9.63,\yM) {$\psi^{-1}$};
  \draw[wire,->] (9.98,\yT) -- (10.4,\yT);
  \draw[wire,->] (9.98,\yB) -- (10.4,\yB);
  \node[xor] (x1) at (2.55,\yT) {};
  \draw (x1.west)--(x1.east) (x1.south)--(x1.north);
  \node[xor] (x2) at (5.2,\yB) {};
  \draw (x2.west)--(x2.east) (x2.south)--(x2.north);
  \node[xor] (x3) at (7.85,\yT) {};
  \draw (x3.west)--(x3.east) (x3.south)--(x3.north);
  \draw[wire] (1.12,\yT) -- node[above,yshift=1pt] {$a$} (x1.west);
  \draw[wire] (x1.east) -- (5.2,\yT) node[dot] (d2) {} -- (x3.west);
  \node[above,yshift=3pt,fill=blue!10,rounded corners=1.5pt,inner sep=1.5pt] at (5.2,\yT) {$v$};
  \draw[wire] (x3.east) -- node[above,yshift=1pt] {$z$} (9.28,\yT);
  \draw[wire] (1.12,\yB) -- node[below,yshift=-1pt] {$u$} (2.55,\yB) node[dot] (d1) {} -- (x2.west);
  \draw[wire] (x2.east) -- (7.85,\yB) node[dot] (d3) {} -- node[below,yshift=-1pt] {$w$} (9.28,\yB);
  \node[fbox] (t1) at (2.55,\yM) {$T_1$};
  \draw[->] (d1) -- (t1.south);
  \draw[->] (t1.north) -- (x1.south);
  \node[fbox] (t2) at (5.2,\yM) {$T_2$};
  \draw[->] (d2) -- (t2.north);
  \draw[->] (t2.south) -- (x2.north);
  \node[fbox] (t3) at (7.85,\yM) {$T_3$};
  \draw[->] (d3) -- (t3.south);
  \draw[->] (t3.north) -- (x3.south);
  \node[font=\footnotesize,below,yshift=-14pt] at (2.55,\yB) {$T_1(u)=a+v$};
  \node[font=\footnotesize,below,yshift=-14pt] at (5.2,\yB) {$T_2(v)=m=u+w$};
  \node[font=\footnotesize,below,yshift=-14pt] at (7.85,\yB) {$T_3(w)=z+v$};
\end{tikzpicture}
\caption{The three tables of the Feistel core $Q$. In four rounds the output is $(z,w)$, and in five rounds it is $\psi^{-1}(z,w)$. Fixing the endpoints $(a,u)$ and $(z,w)$ leaves one free word $v$ (shaded).}\label{fig:three-table-core}
\end{figure}

For several paths the same entries may admit different groupings. Given a first address $u$, a middle value $m$ and an exit address $w$, the first and last equations in~\eqref{eq:feistel-affine-trail} determine the free endpoints $a,z$ from the chosen entries. Only $u+m=w$ remains to be checked.{} This is the mixed path of Section~\ref{sec:mixed-rows}.

When the selected values $m=T_2(v)$ are distinct, write $v_m$ for the address of the selected entry with value $m$. Other entries of $T_2$ may have the same value.

For $n\ge2$ choose linearly independent $r_1,r_2\in V$ and put $r_3=r_1+r_2$. Take the first addresses $U$, middle values $M$ and exit addresses $S_{\rm exit}$ all equal to $\{r_1,r_2,r_3\}$. A bijection $\pi\colon U\to M$ assigns exit $u+\pi(u)$ to each $u$. To realize the prescribed exit set it must have no fixed point, since a fixed point would give exit zero. The only two such bijections are the two three-cycles. In order $(r_1,r_2,r_3)$ they give
\begin{equation}\label{eq:two-feistel-pairings}
 \begin{aligned}
 \pi_1&=(r_3,r_1,r_2), & \text{with exits }&(r_2,r_3,r_1),\\
 \pi_2&=(r_2,r_3,r_1), & \text{with exits }&(r_3,r_1,r_2).
 \end{aligned}
\end{equation}
Both give precisely $S_{\rm exit}$. Even when the first addresses, middle values and exit addresses are all known, the pairing can remain ambiguous.

With $k$ paths, a specified first address $u$ can still be paired with several middle values $m$, each giving a different exit $w=u+m$. Choosing a single pairing would discard the other possibilities. We keep them by averaging their amplitudes at each Walsh coordinate. A query that specifies a path restricts this average to the pairings containing its edge. We must bound the change caused by that restriction.

The last table plays a different role under CPA. The second output word depends only on the first two tables,
\[
 w=u+T_2(a+T_1(u)).
\]
A mask on $w$ alone leaves the last table with zero mask at $w$. Its Walsh coordinate then gives no indication of which exit the path used.

\subsection{The Role of the Outer Rounds}\label{sec:feistel-records}

\paragraph{Outer permutations.}
We use two properties of the outer rounds. At a fresh query the entry address should rarely coincide with a recorded one. At a recorded CCA query, restoring the last value requires bounding sums of amplitudes over all partners with the same exit address.

For either outer permutation $\Phi$ define
\[
 a_\Phi(y)=\operatorname{pr}_2\Phi(y),\qquad
 (H_\Phi c)_w=\sum_{y:\,a_\Phi(y)=w} c_y .
\]
Thus $H_\Phi$ sums the coefficients of all partners that give the same exit address.
Averaging over $M=V\times\{0\}$ leaves this address fixed, so
\[
 2^{-n}\|H_\Phi c\|^2=\|\mathcal A_M\sT_\Phi c\|^2 .
\]
A single outer round fails the rank test of Lemma~\ref{lem:joint-cosets}. Here we need the estimate just for this $M$, and we can compute it directly.

\begin{lemma}[Two estimates for an outer round]\label{lem:feistel-outer-gram}
Let $\Phi=\sR_f$ for a uniform function $f\colon V\to V$, or let $\Phi$ be a uniform permutation $\Sigma$ of $V^2$. For distinct $y,y'\in V^2$ and any vector $c=(c_y)_{y\in V^2}$ independent of $\Phi$ with $\sum_y c_y=0$,
\begin{equation}\label{eq:outer-tests}
 \Pr[a_\Phi(y)=a_\Phi(y')]\le2^{-n},
 \qquad \mathbb E_\Phi\|H_\Phi c\|^2\le\|c\|^2 .
\end{equation}
The coefficients can be vectors in a workspace.
\end{lemma}

\begin{proof}
On input $(s,t)$ the round $\sR_f$ gives address $t+f(s)$. Distinct inputs in the same row $s$ never collide, and inputs in different rows collide with probability $2^{-n}$. Expanding the squared norm gives
\[
 \mathbb E\|H_{\sR_f}c\|^2
 =\|c\|^2+2^{-n}\left(
 \left\|\sum_{s,t}c_{s,t}\right\|^2-\sum_s\left\|\sum_t c_{s,t}\right\|^2\right).
\]
If the total sum vanishes, the right-hand side is at most $\|c\|^2$. Equality holds whenever every row sum vanishes.

For $\Sigma$ any two distinct inputs have equal exit addresses with probability $(2^n-1)/(2^{2n}-1)=1/(2^n+1)$. Hence the matrix $\mathbb E H_\Sigma^*H_\Sigma$ has diagonal one and all off-diagonal entries $1/(2^n+1)$. Its eigenvalue on zero-sum vectors is $2^n/(2^n+1)$.
\end{proof}

\paragraph{The exit in four rounds.}
In CCA the record of Section~\ref{sec:quantum-reference} is a matching of external inputs and outputs. In four-round CPA there is no outer permutation at the exit. Taking $c_{z,w}=m_w$ with $\sum_w m_w=0$ gives $\|H_{\Id}c\|^2=2^n\|c\|^2$, cancelling the factor $2^{-n}$ from erasing a word in Lemma~\ref{lem:path-erasure}. We keep the exit address $w$ in the computational basis and the word $z=v+T_3(w)$ in the Walsh basis. The phase on $z$ then shifts a mask, so we can answer without restoring a numerical value of $T_3(w)$.

\begin{definition}[Forward records~\cite{zhandry-record}]\label{def:cpa-numerical-ref}
For forward queries each input has its own cell. With $g=|+\rangle_X$ use the space
\[
 \mathcal R^{\rm CPA}=\bigotimes_{x\in X}
       \bigl(\C|\varnothing\rangle\oplus g^\perp\bigr).
\]
The parent consists of the other cells. A cell occupies the summand $g^\perp$ when it stores an answer. Give each record weight $\tau_k=1$ under CPA.
\end{definition}

At the queried cell use~\eqref{eq:feistel-expose} restricted to $\C|\varnothing\rangle\oplus g^\perp$. The restriction is unitary onto $\C^X$, taking absence to $g$ and preserving every zero-sum answer. Different cells may use the same answer, so there is no correction for unavailable partners. The update~\eqref{eq:feistel-update} preserves the parent and increases the number of occupied cells by at most one. Here $\mathcal R_i$ counts at most $i$ occupied input cells, and $\mathcal R_{p,i}$ counts only those outside the queried cell. Thus Lemma~\ref{lem:cca-exposure} and the comparison~\eqref{eq:path-sqrt-advantage} for two encodings apply to this reference.

\begin{definition}[CPA records in mixed coordinates~\cite{zhandry-record}]\label{def:cpa-mixed-ref}
At each input $x\in X$ use the following basis of the ambient answer space $\C^X$,
\[
 |w,\eta\rangle_{\rm mix}
 =|\widehat\eta\rangle\otimes|w\rangle
 =2^{-n/2}\sum_{z\in V}\chi_\eta(z)|z,w\rangle
 \qquad(w,\eta\in V).
\]
The mixed label lists the exit address $w$ first. We keep the mask $\xi=(\xi_z,\xi_w)$ of the query $s=(p,\xi)$ in the order of the output $(z,w)$. In this basis the vector $g$ for an absent cell and the phase $S_s$ satisfy
\begin{equation}\label{eq:cpa-mixed-inclusion}
 g=2^{-n/2}\sum_{w\in V}|w,0\rangle_{\rm mix},\qquad
 S_s|w,\eta\rangle_{\rm mix}=\chi_{\xi_w}(w)|w,\eta+\xi_z\rangle_{\rm mix} .
\end{equation}
\end{definition}

The occupied space is still $g^\perp$. Its full Walsh basis consists of $|\widehat\eta\rangle\otimes|\widehat\zeta\rangle$ with $(\eta,\zeta)\ne(0,0)$. For coefficients in any workspace $\mathcal K$, the mixed coordinates give
\begin{equation}\label{eq:mixed-zero-sum}
 \sum_{w,\eta}|w,\eta\rangle_{\rm mix}\otimes c_{w,\eta}\in g^\perp\otimes\mathcal K
 \quad\Longleftrightarrow\quad \sum_w c_{w,0}=0 .
\end{equation}

\subsection{Averaging over Active Pairings}\label{sec:feistel-core}

We return to the ambiguity in~\eqref{eq:two-feistel-pairings}. A first address $u$ paired with a middle value $m$ fixes the exit address $w=u+m$. Call $e=(u,m)$ an \emph{edge}. The Walsh transform of the three entries for one edge determines which pairings can contribute at the same coordinate.

\paragraph{One edge in the Walsh basis.}
Exchange the two words in the three-round lift of Section~\ref{sec:row-endpoints}.  The input $(a,u)$ and output $(z,w)$ in~\eqref{eq:feistel-affine-trail} give the three values $(a+v,u+w,z+v)$. For a fixed edge $e=(u,m)$ the middle value $m=u+w$ is already known. We store its address $v_m=v$ in its place, keeping the outer values $t_u=T_1(u)$ and $j_w=T_3(w)$. As in Section~\ref{sec:feistel-mixed-records}, this indexing requires distinct middle values among the selected entries.

For fixed $e$, the endpoint words $a,z$ and the three registers satisfy
\[
 \begin{pmatrix}a\\z\end{pmatrix}
 =L_{\rm edge}\begin{pmatrix}t_u\\v_m\\j_w\end{pmatrix},
 \qquad L_{\rm edge}=\begin{pmatrix}1&1&0\\0&1&1\end{pmatrix}.
\]
Since $L_{\rm edge}$ has independent rows, Lemma~\ref{lem:path-lift} shows that the uniform lift $J_e\colon\C^{V^2}\to\C^{V^3}$ is an isometry with $2^n$ terms per fibre. In numerical and Walsh coordinates, respectively,
\begin{equation}\label{eq:one-path-cpa-cca}
 \begin{aligned}
 J_e|a,z\rangle&=2^{-n/2}\sum_{v\in V}|a+v,v,z+v\rangle,\\
 J_e|\widehat\alpha,\widehat\beta\rangle
 &=|\widehat\alpha,\widehat{\alpha+\beta},\widehat\beta\rangle .
 \end{aligned}
\end{equation}
Indeed, $(\alpha,\beta)L_{\rm edge}=(\alpha,\alpha+\beta,\beta)$. Here $\delta=\alpha+\beta$ is the mask on the temporary address register $v_m$. Once the value $m$ is placed in the cell at $v_m$, the Walsh mask of that cell acts on the value register. The Walsh masks of~\eqref{eq:fourier-def} and the register indices obey the same addition law,
\begin{equation}\label{eq:feistel-add}
 (u,\alpha)+(m,\delta)=(w,\beta)\qquad\text{in }V\times V.
\end{equation}

In CPA the mixed label $|w,\eta\rangle_{\rm mix}$ already specifies the mask on $z$. Since $z=v+j_w$, its sign factors as $\chi_\eta(z)=\chi_\eta(v)\chi_\eta(j_w)$. Applying~\eqref{eq:one-path-cpa-cca} linearly in $z$ gives
\begin{equation}\label{eq:one-path-slice}
 J_e|a,\widehat\eta\rangle
 =\underbrace{2^{-n/2}\sum_{v\in V}\chi_\eta(v)|a+v,v\rangle}_{J_{e,\eta}|a\rangle}
 \otimes|\widehat\eta\rangle .
\end{equation}
The answer phase shifts $\eta$ by $\xi_z$ without reading a numerical value of $T_3(w)$. The first two registers obey~\eqref{eq:feistel-add} with $\beta=\eta$.

\paragraph{Compatibility of table entries.}
At fixed $\omega$, expand a size-$k$ record in the CCA matching basis or in the full mixed answer basis for CPA. Each term specifies $k$ edges since $u$ and $w$ determine $m=u+w$. Keep terms with distinct $u$'s, distinct $m$'s and distinct $w$'s, and denote their respective sets by $U,M,S_{\rm exit}$. At this point $m$ indexes the register $v_m$. We test whether the addresses $v_m$ are distinct only after averaging in Walsh coordinates.

A \emph{pairing block} groups terms with the same table indices. In CCA the indices are $(U,M,S_{\rm exit})$. In CPA the last table carries a mask function $\beta\colon V\to V$ with $\beta(w)=\eta$ at each exit and zero elsewhere. An exit with mask zero is indistinguishable from an unused position in this table. Thus the CPA pairing block is specified by $(U,M,\beta)$, and only the exits in $\supp\beta$ are visible.

The zero sum in~\eqref{eq:mixed-zero-sum} holds for each fixed parent of a CPA query. It can involve several pairing blocks. Indeed, varying $w$ at mask $\eta=0$ also varies the middle value $u+w$ and hence the set $M$ on surviving terms. We must apply the cancellation on the parent space before separating those terms. The pairing maps below act on the ambient answer space, which includes individual labels $|w,0\rangle_{\rm mix}$ outside $g^\perp$.

\begin{definition}[Compatible and active pairings]\label{def:feistel-pairings}
A \emph{pairing} is a bijection $\pi\colon U\to M$ whose exit set $E(\pi)=\{u+\pi(u):u\in U\}$ has size $k$. It is \emph{compatible} with the pairing block if
\[
 E(\pi)=S_{\rm exit}\quad\text{in CCA},\qquad
 \supp\beta\subseteq E(\pi)\quad\text{in CPA}.
\]
At a Walsh coordinate $\theta$, write $\alpha_u,\delta_m$ for the masks on $t_u,v_m$. In CCA let $\beta_w$ denote the mask on $j_w$. In CPA put $\beta_w=\beta(w)$, fixed by the pairing block. A compatible pairing is \emph{active} at $\theta$ if every edge satisfies~\eqref{eq:feistel-add}, that is,
\begin{equation}\label{eq:feistel-active}
 \alpha_u+\delta_{\pi(u)}=\beta_{u+\pi(u)}\qquad(u\in U).
\end{equation}
\end{definition}

For each compatible $\pi$, let $J_\pi$ be the tensor product over $e=(u,\pi(u))$ of $J_e$ in CCA or $J_{e,\beta(w)}$ in CPA. Order the output registers by their indices, so the target space is the same for all pairings in the pairing block. The edges use disjoint registers. By~\eqref{eq:feistel-add}, the image of $J_\pi$ is spanned by precisely the coordinates at which $\pi$ is active.

\paragraph{Averaging at one coordinate.}
Group the retained terms by $\pi(u)=u+w$. At fixed $\pi$ the free endpoint data are $(a_u)_{u\in U}$ and, in CCA, $(z_w)_{w\in S_{\rm exit}}$. Thus the input to this pairing block has the form $c=(c_\pi)_\pi$ in a direct sum over compatible pairings. In CPA we work on this entire ambient space before restricting to the occupied vectors of~\eqref{eq:mixed-zero-sum}.

A table entry records no query index. As observed by Bhaumik et al.~\cite{bhaumik-bad-norms}, forgetting which query used it can increase a norm. Here the multiplicity can be read off from the Walsh masks. Let $\mathcal P_\theta$ be the set of active pairings at $\theta$. Since $J_\pi J_\pi^*$ is the diagonal projection onto the coordinates where $\pi$ is active, summing all the images gives
\begin{equation}\label{eq:feistel-incidence}
 \mathcal Ic=\sum_\pi J_\pi c_\pi,\qquad
 \mathcal I\mathcal I^*|\theta\rangle
 =\sum_\pi J_\pi J_\pi^*|\theta\rangle
 =|\mathcal P_\theta|\,|\theta\rangle .
\end{equation}
A row with $t$ active pairings has norm $\sqrt t$. We need a contraction that also preserves the common amplitude whenever all $t$ contributions agree. Dividing their sum by $t$ has both properties.

\begin{definition}[Average over active pairings]\label{def:path-average}
For $c=(c_\pi)_\pi$ define
\begin{equation}\label{eq:feistel-join}
 (\mathsf{Avg}c)_\theta=
 \begin{cases}
 \displaystyle\frac1{|\mathcal P_\theta|}\sum_{\pi\in\mathcal P_\theta}(J_\pi c_\pi)_\theta
     &\text{if }\mathcal P_\theta\ne\varnothing,\\
 0 &\text{otherwise}.
 \end{cases}
\end{equation}
Every active pairing counts in the denominator, including those with zero coefficient.
\end{definition}

For each $\pi$, the vectors $J_\pi^*|\theta\rangle$ at its active coordinates form an orthonormal basis. In these bases the coefficients are $c_{\theta,\pi}=(J_\pi c_\pi)_\theta$. Each nonempty row of~\eqref{eq:feistel-join} averages $|\mathcal P_\theta|$ such coefficients and has squared norm $1/|\mathcal P_\theta|$. Distinct rows have disjoint supports, so $\mathsf{Avg}$ contracts. If the active amplitudes agree, it preserves their common value.

\begin{example}[Averaging two pairings]\label{ex:six-cycle}
In CCA consider the two pairings $\pi_1,\pi_2$ of~\eqref{eq:two-feistel-pairings}. Both are compatible with the same block. Together their edges form a six-cycle between the entry and middle registers. At zero masks both are active. If their amplitudes are $c_1,c_2$, the average is $(c_1+c_2)/2$, even when $c_2=0$. Put the same nonzero mask on $t_{r_1}$ and $v_{r_3}$ and zero elsewhere. Only $\pi_1$ pairs these registers, so only its amplitude contributes and the denominator is one.
\end{example}

\subsection{The Closed Encoding of Reference Records}\label{sec:feistel-encodings}\label{app:cca-encodings}

We can now combine the paths without specifying a query. Write $E_\omega$ for the encoder at fixed outer sample $\omega$. The closed encoding $E_\nu$ keeps $\omega$ in a separate register as in~\eqref{eq:outer-mean-square}. The input $c$ is independent of $\omega$. We use the weight $\tau_k$ of~\eqref{eq:period-filter} in CCA and $\tau_k=1$ in CPA. We describe the operations before applying this weight.
\[
 \text{records}\xrightarrow{G_{\rm all}}\text{pairings}
 \xrightarrow{\mathsf{Avg}}\text{shared words}
 \xrightarrow{R}\text{partial tables}
 \xrightarrow{\mathcal S_0}\text{full tables}.
\]

\paragraph{From records to partial tables.}
In CPA expand occupied cells in the mixed basis $|w,\eta\rangle_{\rm mix}$. The map $G_{\rm all}$ discards terms with repeated entries $u$, middle values $m=u+w$ or exits $w$. Group the survivors by the pairing block of Definition~\ref{def:feistel-pairings} and the pairing $\pi(u)=m$, retaining $a_u$ and, in CCA, $z_w$. This relabeling is injective. From $w=u+\pi(u)$ we recover $x=\phi^{-1}(a_u,u)$ and either $y=\psi^{-1}(z_w,w)$ or the CPA label $(w,\beta(w))$.

The pairing average $\mathsf{Avg}$ of~\eqref{eq:feistel-join} leaves one set of shared registers. Return $t_u,v_m$ and, in CCA, $j_w$ to numerical coordinates. The map $R$ discards terms in which two middle addresses $v_m$ coincide. On every remaining term it writes the first two partial tables by setting
\begin{equation}\label{eq:feistel-route}
 r_1(u)=t_u\quad(u\in U),\qquad r_2(v_m)=m\quad(m\in M).
\end{equation}
In CCA the third table is also a partial function, with $r_3(w)=j_w$ for $w\in S_{\rm exit}$. In CPA the third register already describes the entire table in the Walsh basis. Its state is $\bigotimes_{w\in V}|\widehat{\beta(w)}\rangle$.

The value $m$ in the second table recovers its address $v_m$ because the addresses are distinct and each $m$ occurs once. The first and third registers recover the remaining shared words in CCA, or the first words and the full mask function $\beta$ in CPA. Distinct retained labels thus have orthogonal images, so $R$ preserves norms on their span.

Apply $\mathcal S_0$ of Definition~\ref{def:table-completion} to the numerical tables, namely $r_1,r_2,r_3$ in CCA and $r_1,r_2$ in CPA. This leaves the third register unchanged in CPA.

\begin{definition}[Closed encoder]\label{def:closed-encoder}
On size $k$, the fixed encoder at outer sample $\omega$ is
\begin{equation}\label{eq:feistel-closed}
 E_\omega=\tau_k\,\mathcal S_0 R\mathsf{Avg}G_{\rm all}.
\end{equation}
For $k>2^n$ the distinctness test in $G_{\rm all}$ gives the zero map.
\end{definition}

Each factor contracts. By~\eqref{eq:walsh-wire-split}, all surviving coordinates from a size-$k$ record have $k$ nonzero masks in the first table after centered completion. Thus different sizes have orthogonal images. For the empty record there is one empty pairing, its weight is $\tau_0=1$, and all tables are in the uniform state. This proves $\|E_\nu\|\le1$ and $E_\nu e=e_\nu$.

For $y\in V$, a centered word $|y^\circ\rangle$ has amplitude $1-2^{-n}$ at $y$ and $-2^{-n}$ at every other word by~\eqref{eq:partial-table-coisometry}. To read a path with the prescribed values, we leave its numerical cells uncentered.

\subsection{Reserving an Exit for a Query}\label{sec:feistel-restricted-averages}

The closed encoding averages over every active pairing. To insert a path through an edge $(u,m)$, we must leave both the middle value $m$ and the exit $w=u+m$ available in the parent record. The same restriction arises when we remove a recorded edge and consider the pairings of the remaining entries.

\begin{definition}[Average with a reserved exit]\label{def:feistel-reserved-exit}
Use primes for the data of a parent with $h$ pairs and suppose $u\notin U'$. A parent pairing $\pi'\colon U'\to M'$ forbids the exits
\begin{equation}\label{eq:parent-exit-exclusions}
 \operatorname{Forb}(\pi')=E(\pi')\cup(u+M'),\qquad
 |\operatorname{Forb}(\pi')|\le 2h .
\end{equation}
At a parent coordinate $\theta$, define $\mathsf{Avg}_w$ by replacing $\mathcal P_\theta$ in both the numerator and the denominator of~\eqref{eq:feistel-join} by
\begin{equation}\label{eq:restricted-feistel-join}
 \mathcal P_{\theta,w}=\{\pi'\in\mathcal P_\theta:w\notin\operatorname{Forb}(\pi')\}.
\end{equation}
The row is zero when $\mathcal P_{\theta,w}$ is empty.
\end{definition}

In CCA the pairing block fixes both $M'$ and $E(\pi')$, so either every pairing in the block allows $w$ or none does. In CPA only the exits with nonzero masks are visible. The restriction can remove some pairings while keeping others.

\begin{example}[An invisible exit]\label{ex:feistel-invisible-exit}
In CPA take $n\ge2$, distinct nonzero $r,s$, $U'=\{0,r\}$, $M'=\{0,s\}$ and $\beta'=0$. At zero masks both bijections are active. The bijection with $\pi'(0)=0$ has exits $\{0,r+s\}$, and the other has exits $\{r,s\}$. For $u=r+s$ and $w=0$, the middle value $r+s$ is new in both cases. Only the second pairing leaves exit zero free. Hence the rows at this coordinate are
\[
 \mathsf{Avg}=(\tfrac12,\tfrac12),\qquad
 \mathsf{Avg}_0=(0,1),\qquad \mathsf{Avg}-\mathsf{Avg}_0=(\tfrac12,-\tfrac12).
\]
\end{example}

Each $\mathsf{Avg}_w$ contracts by the same row calculation as $\mathsf{Avg}$. We need two bounds on the change of the average. If the exit $w$ is kept in a register, squared norms add over $w$. If that register is erased, the amplitudes can add.

\begin{lemma}[Cost of reserving an exit]\label{lem:join-tensors}\label{lem:feistel-join-restriction}
Fix an entry $u\in V$ and a parent pairing block of size $h$ with $u\notin U'$. For each $w\in V$ put $\Delta_w=\mathsf{Avg}-\mathsf{Avg}_w$. Let $c$ and each $c_w$ belong to the direct sum of the endpoint spaces over the compatible parent pairings in this block. Then
\begin{equation}\label{eq:feistel-join-row-column}
 \sum_w\|\Delta_wc\|^2\le 2h\|c\|^2,\qquad
 \left\|\sum_w\Delta_wc_w\right\|^2\le 2h\sum_w\|c_w\|^2 .
\end{equation}
The bounds also hold on the orthogonal direct sum of such blocks for the same $h,u$. In either case one may replace $\Delta_w$ by $R\Delta_w G$ for contractions $G$ into the common input space and $R$ from the common output space, both independent of $w$.
\end{lemma}
\begin{proof}
Fix $\theta$ with $t=|\mathcal P_\theta|>0$. Let $j$ be the number of active pairings excluded by $w$ and $r_w$ the row of $\Delta_w$ at $\theta$. If $j<t$, the restricted averaging row has entries summing to one. Its orthogonal projection onto the constant vectors is the original averaging row. By Pythagoras,
\[
 \|r_w\|^2=\frac1{t-j}-\frac1t=\frac{j}{t(t-j)}\le\frac jt .
\]
If $j=t$, the restricted row is zero and $\|r_w\|^2=1/t\le j/t$. Each pairing forbids at most $2h$ exits by~\eqref{eq:parent-exit-exclusions}, so summing $j$ over $w$ counts at most $2ht$ exclusions. Hence $\sum_w\|r_w\|^2\le 2h$.

Write $c_\theta$ for the vector of input coefficients at $\theta$ over the active pairings, and $c_{w,\theta}$ for the corresponding part of $c_w$. At this coordinate Cauchy--Schwarz gives
\[
 \begin{aligned}
 \sum_w\|r_wc_\theta\|^2
 &\le \Big(\sum_w\|r_w\|^2\Big)\|c_\theta\|^2,\\
 \left\|\sum_w r_wc_{w,\theta}\right\|^2
 &\le \Big(\sum_w\|r_w\|^2\Big)\sum_w\|c_{w,\theta}\|^2 .
 \end{aligned}
\]
In the second line we apply the inequality to the concatenated row $(r_w)_w$. The input coordinates for distinct $\theta$ are orthogonal by~\eqref{eq:feistel-join} and the basis description following it. Summing first over $\theta$ and then over the orthogonal blocks gives~\eqref{eq:feistel-join-row-column}. For the first bound with $R\Delta_w G$, use $\|R\Delta_w Gc\|\le\|\Delta_w Gc\|$ and $\|Gc\|\le\|c\|$. For the second, take the common $R$ outside the sum and apply the bound to $(Gc_w)_w$.
\end{proof}

\subsection{Insertion of a Feistel Path}\label{sec:feistel-attach}\label{app:feistel-attach}

Fix $p=(+,x)$ and $(a,u)=\phi(x)$. Exposure~\eqref{eq:feistel-expose} gives an answer and a parent of size $h$. The parent is the record with the entry at $p$ removed if present. We encode the parent while reserving the cells needed for the exposed answer.

For a forward CCA call, write the exposed vector as $\sum_y |y\rangle c_y$, extending $c_y$ by zero on parents already using $y$. The parent coefficients $c_y$ do not depend on the outer sample. At fixed $\omega$ relabel them by $(z,w)=\psi(y)$, writing $c_{w,z}=c_{\psi^{-1}(z,w)}$. In CPA write $c_{w,\eta}$ directly in mixed coordinates. In both models we put the exit $w$ first in the coefficient $c_{w,\ell}$, with $\ell=z$ in CCA and $\ell=\eta$ in CPA.

\paragraph{The parent tables.}
Let $G$ apply $G_{\rm all}$ to the parent and require $u\notin U'$. This test is independent of the answer. Write $L$ for the map that reserves only this entry and $L_w$ for the map that also reserves exit $w$ and middle value $u+w$ as in Definition~\ref{def:feistel-reserved-exit}. Thus
\begin{equation}\label{eq:feistel-parent}
 L=R\mathsf{Avg}G,\qquad L_w=R\mathsf{Avg}_wG,\qquad \Gamma_w=L-L_w=R\Delta_w G .
\end{equation}
Here $\Delta_w=\mathsf{Avg}-\mathsf{Avg}_w$. The contractions $G$ and $R$ are common to all $w$. Lemma~\ref{lem:join-tensors} therefore gives
\begin{equation}\label{eq:feistel-restriction-applied}
 \sum_w\|\Gamma_wc\|^2\le 2h\|c\|^2,\qquad
 \left\|\sum_w \Gamma_wc_w\right\|^2\le 2h\sum_w\|c_w\|^2 .
\end{equation}
On the image of $L_w$, the address $u$ is vacant in $r_1$ and the value $u+w$ is absent from $r_2$. The last table has a vacancy at $w$ in CCA and $\beta'(w)=0$ in CPA\@.

\paragraph{The new path.}
The only remaining choice in~\eqref{eq:feistel-affine-trail} is the middle address $v$. It must be free in the second table.

\begin{definition}[Insertion and opening]\label{def:marked-insertion}
Let $\Pi_v^{\rm free}$ project onto partial parent tables with $v\notin\operatorname{dom}r_2$. Given exposed coefficients $c_{w,\ell}$, form $\Pi_v^{\rm free}L_wc_{w,\ell}$ for every $v,w,\ell$. Insert the first two cells
\[
 r_1(u)=a+v,\qquad r_2(v)=u+w .
\]
In CCA the label is $(w,z)$. Insert $r_3(w)=z+v$ and multiply by $2^{-n/2}$. In CPA the label is $(w,\eta)$. Set $\beta(w)=\eta$ and multiply by $2^{-n/2}\chi_\eta(v)$. These are the amplitudes of~\eqref{eq:one-path-cpa-cca} and~\eqref{eq:one-path-slice}, respectively.

Let $A_{p,\omega}$ be the sum of the resulting partial-table vectors over all branches. It acts on the entire answer space for each parent, including the component along $g$. Let $t=3$ in CCA and $t=2$ in CPA. The completion $\mathcal S_t$ of Section~\ref{sec:path-tables} leaves all $t$ inserted numerical values unchanged. On parents of size $h$ set
\begin{equation}\label{eq:feistel-opened}
 \mathcal V_{p,\omega}=\tau_{h+1}\mathcal S_t A_{p,\omega},\qquad
 Z_{\nu,p}=\mathcal V_{\nu,p}\mathcal O_p ,
\end{equation}
where $\mathcal V_{\nu,p}$ assembles the maps $\mathcal V_{p,\omega}$ as in~\eqref{eq:outer-mean-square}. For $h\ge 2^n$, no parent with distinct first addresses leaves a first address free, so the insertion is zero. For an inverse query traverse the path in reverse.
\end{definition}

\begin{lemma}[Query action on an inserted path]\label{lem:marked-intertwining}
For every allowed point $p$ and fixed outer sample $\omega$, the map $A_{p,\omega}$ contracts on the direct sum of the exposed answer spaces over all parents. For every $s=(p,\xi)$ the insertion in~\eqref{eq:feistel-opened} satisfies
\[
 U_s^\nu\mathcal V_{\nu,p}=\mathcal V_{\nu,p} S_s .
\]
In CCA, reversing the paths and restoring the original register order gives the same closed encoder $E_\omega$ for each $\omega$. Consequently one closed encoder $E_\nu$ serves both directions.
\end{lemma}
\begin{proof}
Fix the outer sample. From the first two inserted entries we recover
\begin{equation}\label{eq:three-round-recovery}
 v=a+r_1(u),\qquad w=u+r_2(v).
\end{equation}
The last table then gives $z=v+r_3(w)$ or $\eta=\beta(w)$. Deleting the inserted entries and resetting $\beta(w)$ to zero in CPA recovers the routed parent tables. This identifies the branch even if several parent pairings contributed to its amplitude. Distinct $(v,w,\ell)$ give orthogonal images. Within each branch insertion preserves the norms of the retained partial tables before multiplication by the branch amplitude. Thus
\begin{equation}\label{eq:feistel-insertion-norm}
 \|A_{p,\omega}c\|^2=2^{-n}\sum_{v,w,\ell}\|\Pi_v^{\rm free}L_wc_{w,\ell}\|^2
 \le\sum_{w,\ell}\|c_{w,\ell}\|^2 .
\end{equation}
Here each $\Pi_v^{\rm free}L_w$ contracts and the $2^n$ choices of $v$ cancel the factor $2^{-n}$. For parent size $h$, every surviving partial table in the first register has $h+1$ occupied cells. Different sizes therefore have orthogonal images before completion, so the bound holds on their direct sum.

In CCA the uncentered cells yield $y=\psi^{-1}(z,w)$, so the oracle multiplies the branch by $\chi_\xi(y)$. In CPA we have $z=v+T_3(w)$, giving the phase
\[
 \chi_{\xi_w}(w)\chi_{\xi_z}(v)\chi_{\xi_z}(T_3(w)).
\]
The last factor shifts the mask of $T_3(w)$ from $\eta$ to $\eta+\xi_z$. The middle factor replaces $\chi_\eta(v)$ in the branch amplitude by $\chi_{\eta+\xi_z}(v)$. Since $L_w$ is independent of $\eta$, the shift and the remaining factor $\chi_{\xi_w}(w)$ give~\eqref{eq:cpa-mixed-inclusion}. We have proved the phase identity~\eqref{eq:path-insertion-phase} on each parent block, since its weight $\tau_{h+1}$ is independent of the answer.

For an inverse query, $P^{-1}=\phi^{-1}\circ Q^{-1}\circ\psi$ with $Q^{-1}=\sL_{T_1}\circ\sR_{T_2}\circ\sL_{T_3}$. Exchange $(\phi,T_1,a,u)$ and $(\psi,T_3,z,w)$ and reverse every external pair. An edge $(u,m)$ with exit $w$ becomes $(w,m)$ with exit $u$. Both the middle address $v_m$ and the addition rule~\eqref{eq:feistel-add} are unchanged, so reversal bijects the active pairings and preserves the averaging denominators. The tests for distinct entry and exit addresses exchange roles. The test on the middle addresses, the weight $\tau_k$ and centered completion are unchanged. Returning the registers to their original order therefore gives the same $E_\omega$ for both directions at every fixed $\omega$, hence the same $E_\nu$. The reversed insertion reads the inverse answer.
\end{proof}

For a fixed answer $y$, multiply the phase identity in Lemma~\ref{lem:marked-intertwining} by $\chi_\xi(y)$ and average over $\xi$. Character orthogonality gives~\eqref{eq:path-insertion-reply} for the insertion $\mathcal V_{\nu,p}$. The opened encoding $Z_{\nu,p}=\mathcal V_{\nu,p}\mathcal O_p$ therefore satisfies~\eqref{eq:opening-intertwine}. It remains to compare $Z_{\nu,p}$ with the closed encoding on the whole parent space $\mathcal R_{p,i}$.

\section{The Cost of Opening a Feistel Path}\label{sec:feistel-sum}\label{sec:feistel-opening}

Fix either of the two laws $\nu$ in Section~\ref{sec:feistel-mixed-records}. The insertion implements the query exactly by Lemma~\ref{lem:marked-intertwining}. To apply the opening bound we need the distance between two maps on the same reference, the closed encoding $E_\nu$ and the opened encoding $Z_{\nu,p}$. We bound this distance uniformly over the permitted points $p$.

\begin{lemma}[Opening error for a Feistel path]\label{lem:feistel-coarse-flanks}
For the maps of Section~\ref{sec:feistel-pairing}, under both quantum CPA and quantum CCA, and for $0\le i<2^n$,
\begin{equation}\label{eq:feistel-opening}
 (\eta_i^\nu)^2\le (18i+6)2^{-n}.
\end{equation}
The parent size in~\eqref{eq:opening-cost} counts occupied input cells in CPA and matching pairs in CCA. In either case $i$ bounds this size.
\end{lemma}

At a fixed parent size $h$, an absent point requires a new path, while a recorded point requires a choice among the pairings of $h+1$ paths. These two input spaces are orthogonal. Their images under $E_\nu-Z_{\nu,p}$ can overlap. Section~\ref{sec:feistel-degrees} controls the overlap by counting nonzero Walsh masks in the first table.

\subsection{Opening Error at an Absent Point}\label{sec:feistel-fresh}\label{app:feistel-fresh}

When $p$ is absent, exposure gives the uniform reference vector over the available partners. The closed encoding $E_\nu$ fills vacant table cells along the path. Once we impose the restrictions for insertion, these two descriptions give the same amplitudes. In CCA the agreement uses the matching weights in~\eqref{eq:matching-flat-partner}.

\begin{lemma}[Opening bound for a fresh path]\label{lem:feistel-fresh}
If $c$ is supported on records of size $h$ missing $p$, then
\begin{equation}\label{eq:feistel-fresh}
 \|(E_\nu-Z_{\nu,p})c\|^2\le4\tau_h^2\frac h{2^n}\,\|c\|^2 .
\end{equation}
\end{lemma}
\begin{proof}
Both encodings vanish for $h>2^n$. Fix $0\le h\le2^n$, $p=(+,x)$ and an outer sample $\omega$. Write $(a,u)=\phi(x)$ and $b_0=R\mathsf{Avg}G_{\rm all}c$. Before completing the tables, apply $\mathcal T_2\mathcal T_1$ of~\eqref{eq:successive-completion} to $b_0$. These maps visit $u$ and then $v=a+r_1(u)$. We first count collisions at these two addresses and then reserve the exit $w=u+r_2(v)$.

\paragraph{The two address tests.}
Let $\Pi^{\rm occ}_{h+1}$ project onto $h+1$ occupied cells in each of the first two tables. As in~\eqref{eq:fresh-projection}, a{} failed vacancy test leaves $h$ entries in its table. The two ways to fail first are orthogonal because the first table has $h$ entries in one case and $h+1$ in the other.

All pairings in a block have the same entry set. Thus projecting $b_0$ onto vacancy at $u$ gives $Lc$ in~\eqref{eq:feistel-parent}. To estimate the discarded norm, expand $c=\sum_I |I\rangle c_I$ in the original record coordinates, using the ambient mixed basis in CPA. Let $F_\omega$ project onto the records in which some input $x'$ has $\operatorname{pr}_2\phi(x')=u$. The test is diagonal in these coordinates, and $b_0-Lc=R\mathsf{Avg}G_{\rm all}F_\omega c$. Each of the $h$ inputs of $I$ differs from $x$. By~\eqref{eq:outer-tests} and a union bound, the probability that $I$ fails the test is at most $h2^{-n}$. Since the coefficients $c_I$ are independent of $\omega$ and the maps after the test contract,
\[
 \begin{aligned}
 \mathbb E_\omega\|b_0-Lc\|^2
 &\le \mathbb E_\omega\|F_\omega c\|^2\\
 &=\sum_I\Pr_\omega[I\text{ fails the test}]\,\|c_I\|^2
 \le h2^{-n}\|c\|^2 .
 \end{aligned}
\]

On the passing part the first value is uniform, hence so is $v$. Its branches are orthogonal in the first cell. Since every second table in $Lc$ has $h$ occupied cells,
\[
 \begin{aligned}
 \|(\Id-\Pi^{\rm occ}_{h+1})\mathcal T_2\mathcal T_1 b_0\|^2
 &\le\|b_0-Lc\|^2+
     2^{-n}\sum_v\|(\Id-\Pi_v^{\rm free})Lc\|^2\\
 &=\|b_0-Lc\|^2+h2^{-n}\|Lc\|^2 .
 \end{aligned}
\]
The equality counts each partial second table once for each of its $h$ occupied addresses. Taking expectations and using $\|Lc\|\le\|c\|$ bounds the squared cost of the two tests by $2h2^{-n}\|c\|^2$.

\paragraph{Reserving the new edge.}
Let $I_{v,w}$ insert $r_1(u)=a+v$ and $r_2(v)=u+w$ into vacant cells. Their values recover $v,w$, so the insertion is isometric and different $(v,w)$ give orthogonal images. Put
\[
 \begin{aligned}
 \Pi^{\rm occ}_{h+1}\mathcal T_2\mathcal T_1 b_0
   &=2^{-n}\sum_{v,w} I_{v,w}\Pi_v^{\rm free}Lc,\\
 b'&=2^{-n}\sum_{v,w} I_{v,w}\Pi_v^{\rm free}L_wc .
 \end{aligned}
\]
The first line expands the two uniform values. In the second line $L_w$ also reserves exit $w$ and middle value $u+w$. By~\eqref{eq:feistel-restriction-applied},
\[
 \|\Pi^{\rm occ}_{h+1}\mathcal T_2\mathcal T_1 b_0-b'\|^2
 =2^{-2n}\sum_{v,w}\|\Pi_v^{\rm free}\Gamma_wc\|^2
 \le2h2^{-n}\|c\|^2 .
\]
This difference lies in the image of $\Pi^{\rm occ}_{h+1}$, orthogonal to both address failures. Thus $\mathbb E_\omega\|\mathcal T_2\mathcal T_1b_0-b'\|^2\le4h2^{-n}\|c\|^2$.

\paragraph{The inserted answer.}
We have $E_\omega c=\tau_h\mathcal S_2\mathcal T_2\mathcal T_1b_0$. We claim $\tau_h\mathcal S_2 b'=\mathcal V_{p,\omega}\mathcal O_pc$. In CPA the last table already has mask zero at $w$. The multiplier $2^{-n}$ in $b'$ is the product of the reference amplitude at $|w,0\rangle_{\rm mix}$ and the insertion amplitude $2^{-n/2}\chi_0(v)$.

In CCA expand the vacant $T_3(w)$ as $2^{-n/2}\sum_z|z+v\rangle$. A parent already using $y=\psi^{-1}(z,w)$ has exit $w$ and vanishes under $L_w$. Hence only unused partners contribute on each parent. By~\eqref{eq:matching-flat-partner},
\[
 \underbrace{\frac{\tau_h}{2^{3n/2}}}_{\text{three vacant cells}}
 =\underbrace{\frac{\tau_{h+1}}{2^{n/2}\sqrt{2^{2n}-h}}}_{\text{insertion and exposure}} .
\]
This proves the claim. Apply contractivity of $\mathcal S_2$ and average as in~\eqref{eq:outer-mean-square} to obtain~\eqref{eq:feistel-fresh}. An inverse query uses the reversal in Lemma~\ref{lem:marked-intertwining}.
\end{proof}

\subsection{Opening Error at a Recorded Point}\label{sec:feistel-recorded}\label{app:cca-proof}\label{app:cpa-adaptation}

Here the path already uses occupied cells. Opening it requires selecting its edge in the average and restoring the numerical values of its cells. In Example~\ref{ex:six-cycle}, two pairings can contribute to the same coordinate while using different edges at a specified entry. To read the recorded answer, we first separate those contributions.

\paragraph{Marking the queried edge.}
At fixed $\omega$, a recorded forward point $x$ determines $(a,u)=\phi(x)$. Group the pairings by the edge $e=(u,\pi(u))$ at this entry. Write $c_e$ for the input in group $e$ and $h_e$ for the average~\eqref{eq:feistel-join} within that group. To \emph{mark} the queried edge we replace $\mathsf{Avg}c$ by $\sum_e h_e$. The two vectors agree at every coordinate where only one group is active.

Fix $e=(u,m)$ and $w=u+m$. Remove $u,m$ from $U,M$. In CCA also remove $w$ from $S_{\rm exit}$, and in CPA reset $\beta(w)$ to zero. The resulting parent has $m\notin M'$. Hence its pairing extends by $e$ precisely when it avoids exit $w$, the condition in~\eqref{eq:restricted-feistel-join}. At a given Walsh coordinate the extension is active if and only if the parent pairing is active and $\alpha_u+\delta_m=\beta_w$.

When the local equation holds, deleting $e$ gives a bijection from the active pairings in its group to the active parent pairings counted by $\mathsf{Avg}_w$. Thus the denominators agree. Put the local endpoint registers first and extend $c_e$ by zero on parent pairings that forbid $w$. This preserves its norm. With $J_e^{\rm loc}=J_e$ in CCA and $J_e^{\rm loc}=J_{e,\beta(w)}$ in CPA, we obtain
\begin{equation}\label{eq:feistel-parent-factor}
 h_e=(J_e^{\rm loc}\otimes\mathsf{Avg}_w)c_e,\qquad
 \sum_e\|h_e\|^2\le\sum_e\|c_e\|^2=\|c\|^2 .
\end{equation}

The inequality follows from contractivity of each group average.

\begin{lemma}[Error bound for a marked edge]\label{lem:feistel-mark}
On a pairing block of size $k\ge1$ with $u\in U$, suppose the endpoint word $a_u=a$ is fixed in every input group. Then
\begin{equation}\label{eq:forget-mark}
 \left\|\mathsf{Avg}c-\sum_e h_e\right\|^2\le\frac{k-1}{2^n}\|c\|^2 .
\end{equation}
\end{lemma}
\begin{proof}

For each candidate edge $e'=(u,m')$ in a compatible pairing, let $P_{e'}$ project onto the coordinates satisfying $\alpha_u+\delta_{m'}=\beta_{u+m'}$. In CCA the candidate exit always belongs to $S_{\rm exit}$. Whenever a pairing using $e'$ is active, $P_{e'}$ retains the coordinate.

Fix a coordinate $\theta$ with $r\ge1$ active groups. Let $p_e$ be the fraction of the active pairings in each such group. The full average is $\sum_e p_e(h_e)_\theta$. By Cauchy--Schwarz and $\sum_e p_e=1$,
\[
 \left\|\sum_e(1-p_e)(h_e)_\theta\right\|^2
 \le \left(r-2+\sum_e p_e^2\right)\sum_e\|(h_e)_\theta\|^2
 \le (r-1)\sum_e\|(h_e)_\theta\|^2 .
\]
For each active $e$, the factor $r-1$ counts the other active groups $e'$. Sum over $\theta$ to obtain
\begin{equation}\label{eq:path-mark}
 \left\|\mathsf{Avg}\,c-\sum_e h_e\right\|^2
 \le\sum_e\sum_{e'\ne e}\|P_{e'}h_e\|^2 .
\end{equation}

Fix $e=(u,m)$ and hold all masks except $\alpha_u,\delta_m$ fixed. Denote the fixed masks, including $\beta_w$, by $\theta'$. Since $a_u=a$ throughout the group, the input register $|a\rangle$ factors out. Its Walsh coefficient at $\alpha_u$ is $2^{-n/2}\chi_{\alpha_u}(a)$. By~\eqref{eq:feistel-parent-factor},
\begin{equation}\label{eq:feistel-pin}
 {(h_e)}_\theta=2^{-n/2}\chi_{\alpha_u}(a)
 \mathbf1_{\{\delta_m=\alpha_u+\beta_w\}}\,b_{\theta'}
\end{equation}
for a vector $b_{\theta'}$ independent of $\alpha_u,\delta_m$. All $2^n$ choices of $\alpha_u$ therefore carry equal squared weight, with $\delta_m$ determined by the local equation. For $e'=(u,m')$ with $m'\ne m$, the competing equation fixes just one choice,
\[
 \alpha_u=\delta_{m'}+\beta_{u+m'} .
\]

Consequently $\|P_{e'}h_e\|^2=2^{-n}\|h_e\|^2$. For each $e$ there are at most $k-1$ competitors, one per $m'\in M\setminus\{m\}$. Use~\eqref{eq:feistel-parent-factor} in~\eqref{eq:path-mark} to obtain~\eqref{eq:forget-mark}.
\end{proof}

Fixing $a$ is essential. With only $u$ fixed, a unit input in the first pairing of Example~\ref{ex:six-cycle} could be concentrated on the all-zero Walsh coordinate. The separate averages would sum to $1$ there, while the full average would give $1/2$ for every $n\ge2$.

\paragraph{Opening the recorded path.}
We now combine the cost of marking the edge with the cost of restoring its numerical values. The latter cost is controlled by the erasure estimate of Lemma~\ref{lem:path-erasure}.

\begin{lemma}[Opening bound for a recorded path]\label{lem:function-completion}\label{lem:partial-table-coisometry}\label{lem:erased-word-norm}
If $c$ is supported on records of size $k\ge1$ containing $p$, then
\begin{equation}\label{eq:feistel-recorded-bound}
 \|(E_\nu-Z_{\nu,p})c\|^2
 \le 2^{-n}\|c\|^2
 \begin{cases}
  2k+1 &\text{in CCA},\\
  5k-3 &\text{in CPA}.
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
For $k>2^n$ the closed encoder and the insertion both vanish. Assume $1\le k\le2^n$ and put $h=k-1$. We first mark the queried edge while the numerical values are still centered. We then restore those values in query order. Since each numerical table has $k$ occupied cells, Lemma~\ref{lem:path-erasure} bounds the squared error by the cost of marking plus one squared erasure norm per numerical table.

In units of $2^{-n}\|c\|^2$, we will bound the cost of marking by $k-1$ and that of the first erasure by $k$ in both models. The two bounds diverge at the second erasure. Under CCA the exit addresses in the last table allow us to recover the missing middle value. This bounds the second cost by $1$, and averaging over the outer permutation bounds the third by $1$ as well. Under CPA the last table stays in the Walsh basis, so there is no third erasure. A zero mask can then hide the exit address, and we will show that the second erasure costs at most $3k-2$ even in the presence of these hidden exits.

\paragraph{Insertion after marking.}
Fix $\omega$ and a forward point $p=(+,x)$, so $(a,u)=\phi(x)$ is fixed. Identifying each occupied record with its parent and answer gives a vector $c^{\rm raw}$ of the original answer coefficients. Write $d=\mathcal O_pc$ for the answer vector after exposure. Both belong to the direct sum of answer spaces over the parents. Marking uses $c^{\rm raw}$, whereas the opened encoding uses $d$.

As in Section~\ref{sec:feistel-attach}, write $c^{\rm raw}_{w,\ell}$ for the coefficients at fixed $\omega$, with $\ell=z$ in CCA and $\ell=\eta$ in CPA. Write $G_{\rm all}c=\bigoplus_B c_B$ over the surviving pairing blocks $B$, and let $h_{B,e}$ be the average in block $B$ over the group with edge $e$ at $u$. Marking this edge replaces $\mathsf{Avg}G_{\rm all}c$ by $\bigoplus_B\sum_e h_{B,e}$.

We first identify the result of routing this vector. Let $I_{v,w,\ell}$ insert the cells of Definition~\ref{def:marked-insertion} without the scalar multiplier. Put $\rho_\ell(v)=1$ in CCA and $\rho_\ell(v)=\chi_\eta(v)$ in CPA. Then
\[
 \begin{aligned}
 R\left(\bigoplus_B\sum_e h_{B,e}\right)
 &=2^{-n/2}\sum_{v,w,\ell}\rho_\ell(v)\,
       I_{v,w,\ell}\Pi_v^{\rm free}L_wc^{\rm raw}_{w,\ell}\\
 &=A_{p,\omega}c^{\rm raw} .
 \end{aligned}
\]
Indeed, deleting $e=(u,u+w)$ leaves a parent passing $G$ with $w\notin\operatorname{Forb}(\pi')$. Conversely, each such parent pairing $\pi'$ extends uniquely by $e$. At a coordinate satisfying the local mask equation, this bijection identifies the active group with the active parent pairings allowed by $\mathsf{Avg}_w$. The two averages therefore have the same denominator. Extending the coefficients by zero on forbidden parent pairings gives the factorization~\eqref{eq:feistel-parent-factor}.

The local factor in~\eqref{eq:one-path-cpa-cca} or~\eqref{eq:one-path-slice} supplies $2^{-n/2}\rho_\ell(v)$. The middle addresses are distinct precisely when the parent passes the test in $R$ and $v$ is free. Thus the parent map is $\Pi_v^{\rm free}R\mathsf{Avg}_wG=\Pi_v^{\rm free}L_w$, proving the first equality. The second is the definition of insertion.

Put $b_{\rm closed}=R\mathsf{Avg}G_{\rm all}c$. The endpoint $a$ is fixed in every group, so contractivity of $R$ and Lemma~\ref{lem:feistel-mark} give
\begin{equation}\label{eq:feistel-centered-mark}
 \begin{aligned}
 \|b_{\rm closed}-A_{p,\omega}c^{\rm raw}\|^2
 &\le\sum_B\left\|\mathsf{Avg}c_B-\sum_e h_{B,e}\right\|^2\\
 &\le\frac{k-1}{2^n}\sum_B\|c_B\|^2
 \le\frac{k-1}{2^n}\|c\|^2 .
 \end{aligned}
\end{equation}

\paragraph{Cancellation of the uniform component.}
On occupied CPA records exposure is the identity, so $d=c^{\rm raw}$. In CCA the difference $c^{\rm raw}-d$ is the constant component of the partner coefficients on each parent. Its contribution vanishes after centered completion.

Indeed, extend the constant coefficients to all partners at their original amplitude. For fixed $\omega$ write $(z,w)=\psi(y)$ for partner $y$. The added terms vanish under $L_w$, since a parent using $y$ already uses exit $w$. For fixed $v,w$ the parent map $\Pi_v^{\rm free}L_w$ is independent of $z$. Summing over all $z$ therefore puts the inserted value $z+v$ in the uniform state, which centered completion annihilates. Thus the two insertions have the same centered image in both models,
\begin{equation}\label{eq:unread-leakage}
 \mathcal S_0 A_{p,\omega}c^{\rm raw}=\mathcal S_0 A_{p,\omega}d .
\end{equation}

\paragraph{Restoring the numerical values.}
At fixed $\omega$ put $b_\omega=A_{p,\omega}d$. Write $\mathsf{Del}_{j,\omega}$ for erasure of the $j$th inserted value with amplitude $2^{-n/2}$ as in Lemma~\ref{lem:path-erasure}. These maps depend on the starting endpoint determined by $\omega$. With the outer register included,~\eqref{eq:outer-mean-square} gives
\begin{equation}\label{eq:feistel-erasure-average}
 b_\nu=\sum_\omega\sqrt{p_\omega}\,|\omega\rangle\otimes b_\omega,
 \qquad
 \|\mathsf{Del}_j b_\nu\|^2=\mathbb E_\omega\|\mathsf{Del}_{j,\omega}b_\omega\|^2 .
\end{equation}

Apply Lemma~\ref{lem:path-erasure} to the partial tables
\[
 a'=\tau_k\big(b_{\rm closed}-A_{p,\omega}c^{\rm raw}+b_\omega\big),
 \qquad b'=\tau_k b_\omega .
\]
Both have $k$ occupied cells per numerical table. Equation~\eqref{eq:unread-leakage} gives $\mathcal S_0a'=E_\omega c$, while $\mathcal S_t b'$ is the opened vector by~\eqref{eq:feistel-opened}. The difference $a'-b'$ is just the marking error scaled by $\tau_k$. Use~\eqref{eq:feistel-centered-mark} in~\eqref{eq:path-counts} and average over $\omega$ with $\tau_k\le1$ to obtain
\begin{equation}\label{eq:function-completion-bound}
 \|(E_\nu-Z_{\nu,p})c\|^2\le\frac{k-1}{2^n}\|c\|^2+\sum_{j=1}^t\|\mathsf{Del}_j b_\nu\|^2 .
\end{equation}

\paragraph{Erasing a value with few candidates.}
By~\eqref{eq:feistel-insertion-norm} and contractivity of exposure, $\|b_\nu\|\le\|c\|$. After erasing $r_1(u)$ its value must still satisfy $a+r_1(u)\in\operatorname{dom}r_2$. The domain has $k$ entries, so there are at most $k$ candidates. Lemma~\ref{lem:path-erasure} gives
\[
 \|\mathsf{Del}_1 b_\nu\|^2\le\frac{k}{2^n}\|b_\nu\|^2\le\frac{k}{2^n}\|c\|^2 .
\]

In CCA, erasing $r_2(v)$ leaves $v=a+r_1(u)$ known. The first and last domains determine the XOR of all middle values, since each path contributes $m=u+w$ exactly once. The missing value is therefore
\begin{equation}\label{eq:feistel-middle-restoration}
 r_2(v)=\sum_{u'\in\operatorname{dom}r_1}u'
 +\sum_{w'\in\operatorname{dom}r_3}w'
 +\sum_{v'\in\operatorname{dom}r_2\setminus\{v\}}r_2(v').
\end{equation}
There is one candidate, so $\|\mathsf{Del}_2 b_\nu\|^2\le\|c\|^2/2^n$ by~\eqref{eq:feistel-one-erased-word}.

\paragraph{The last cell in CCA.}
Write the exposed vector $d$ in partner coordinates $d_y$ and extend by zero on parents already using $y$. Erasing $z+v$ contributes $2^{-n/2}$ in addition to the insertion amplitude $2^{-n/2}$. The first two cells still determine $v,w$ by~\eqref{eq:three-round-recovery}, so distinct $(v,w)$ give orthogonal terms. At fixed $\omega$ we obtain
\begin{equation}\label{eq:feistel-exit-gram}
 \begin{aligned}
 \|\mathsf{Del}_{3,\omega}b_\omega\|^2
 &=2^{-2n}\sum_{v,w}
 \left\|\Pi_v^{\rm free}L_w\sum_z d_{\psi^{-1}(z,w)}\right\|^2\\
 &\le 2^{-n}\|H_\psi d\|^2 .
 \end{aligned}
\end{equation}
The second line drops the contraction before averaging over the outer sample. Since $d$ is independent of that sample and sums to zero on each parent, Lemma~\ref{lem:feistel-outer-gram} gives $\|\mathsf{Del}_3 b_\nu\|^2\le 2^{-n}\|c\|^2$. The inverse direction uses $\phi$ in place of $\psi$.

\paragraph{The second cell in CPA.}
Erasing $r_2(v)=u+w$ leaves the last table in the Walsh basis. In CPA we identify the occupied input $c$ with $c^{\rm raw}=d$. Write $c=c_0+c_{\ne0}$, where $c_0=\sum_w |w,0\rangle_{\rm mix} c_w$ contains all terms with mask $\eta=0$ at the queried input. By~\eqref{eq:mixed-zero-sum}, $\sum_w c_w=0$ on the original parent space. We use this cancellation before partitioning the coefficients into pairing blocks, since it need not hold within a single pairing block.

For $\eta=0$ the mask table carries no trace of $w$. The only inserted value left after erasure is $r_1(u)=a+v$. Denote its insertion by $I_v$. At fixed $\omega=\phi$ the map $L$ of~\eqref{eq:feistel-parent} is common to all $w$. Thus we may subtract $L\sum_w c_w=0$ to obtain
\begin{equation}\label{eq:feistel-zero-exit-cancellation}
 \begin{aligned}
 \mathsf{Del}_{2,\omega} A_{p,\omega}c_0&=2^{-n}\sum_v I_v \Pi_v^{\rm free}\sum_w L_wc_w\\
 &=-2^{-n}\sum_v I_v \Pi_v^{\rm free}\sum_w \Gamma_wc_w .
 \end{aligned}
\end{equation}
Thus only the exclusions in~\eqref{eq:parent-exit-exclusions} can disturb the cancellation, which holds without error for an empty parent. Distinct $v$ give orthogonal first values. The second bound in~\eqref{eq:feistel-restriction-applied} gives
\[
 \|\mathsf{Del}_{2,\omega} A_{p,\omega} c_0\|^2\le2^{-n}\left\|\sum_w \Gamma_w c_w\right\|^2
 \le\frac{2(k-1)}{2^n}\|c_0\|^2 .
\]
The bound holds for each $\omega$, hence also in~\eqref{eq:feistel-erasure-average}.

For $\eta\ne0$, the exit $w$ belongs to $\supp\beta$, a set of size at most $k$. Each choice of $w$ determines $u+w$. By~\eqref{eq:feistel-one-erased-word} the squared cost on this part is at most $(k/2^n)\|c_{\ne0}\|^2$.

Although $c_0\perp c_{\ne0}$, their erased images can share a coordinate, as Example~\ref{ex:shared-erasure} below illustrates. The triangle inequality on the images and Cauchy--Schwarz on the input norms give
\[
 \|\mathsf{Del}_2 b_\nu\|^2
 \le2^{-n}\left(\sqrt k\,\|c_{\ne0}\|+\sqrt{2(k-1)}\,\|c_0\|\right)^2
 \le\frac{3k-2}{2^n}\|c\|^2 .
\]

For an inverse CCA query the same estimates apply with the two outer permutations interchanged. In units of $2^{-n}\|c\|^2$, the marking error and successive erasures in~\eqref{eq:function-completion-bound} contribute at most
\[
 \begin{aligned}
 \mathrm{CCA}\qquad &(k-1)+k+1+1=2k+1 ,\\
 \mathrm{CPA}\qquad &(k-1)+k+(3k-2)=5k-3 .
 \end{aligned}
\]
This proves~\eqref{eq:feistel-recorded-bound}.
\end{proof}

\begin{example}[Overlapping images after erasure]\label{ex:shared-erasure}
At fixed $\omega$ consider the two parent pairings with $U'=\{0,r\}$, $M'=\{0,s\}$ and $u=r+s$ from Example~\ref{ex:feistel-invisible-exit}. Fix a final mask table $\beta$ with $\beta(0)\ne0$ and all other masks zero. The parent pairing with exits $\{0,r+s\}$ uses $\beta'=\beta$ and allows the mark $(w,\eta)=(s,0)$. The pairing with exits $\{r,s\}$ uses $\beta'=0$ and allows $(w,\eta)=(0,\beta(0))$. At each zero-mask exit $w'\ne0$, use $|w',0\rangle_{\rm mix}-|0,0\rangle_{\rm mix}$ to satisfy~\eqref{eq:mixed-zero-sum}. The subtracted terms repeat exit zero and are discarded.

Fix distinct middle addresses $v,v_0,v_s$ and first-table values with $r_1(u)=a+v$. The two pairings can use different parent inputs. For each $\pi'$ take $a_{u'}=r_1(u')+v_{\pi'(u')}$ for $u'\in U'$. Erasing $r_2(v)$ removes $r$ in the first case and $r+s$ in the second. Both leave the same $r_1$, the entries $r_2(v_0)=0$, $r_2(v_s)=s$ and the same $\beta$.
\end{example}

\subsection{From Opening Errors to Advantage}\label{sec:feistel-degrees}

\begin{proof}[Proof of Lemma~\ref{lem:feistel-coarse-flanks}]
The closed map in Definition~\ref{def:closed-encoder} contracts and sends $e$ to $e_\nu$. Lemma~\ref{lem:marked-intertwining} proves~\eqref{eq:path-insertion-phase} in every allowed direction. Fix $p$ and a parent size $h\le i$. At an absent point the squared cost on unit vectors is at most $4i2^{-n}$ by Lemma~\ref{lem:feistel-fresh}. At a recorded point $k=h+1$. Lemma~\ref{lem:function-completion} bounds the squared cost in units of $2^{-n}$ by $2h+3$ under CCA and $5h+2$ under CPA. Both are at most $5i+3$.

In the first table in query order both encodings center the $h$ parent cells. The closed encoding centers the queried cell if present, and the opened encoding leaves its value numerical. By~\eqref{eq:walsh-wire-split} only $h$ or $h+1$ nonzero masks occur in this table. Lemma~\ref{lem:path-sizes} therefore gives
\[
 (\eta_i^\nu)^2\le 2\big(4i+5i+3\big)2^{-n},
\]
as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:balanced-feistel-flagship}]
We now apply Lemma~\ref{prop:path-opening} with the estimate of Lemma~\ref{lem:feistel-coarse-flanks}. Take $r=4$ under CPA and $r=5$ under CCA. The two experiments of Section~\ref{sec:feistel-mixed-records} give $\mu_r$ and the uniform law with the same reference. In CCA, reversal preserves the active pairings and their denominators. Thus a single closed encoder serves both directions in each experiment by Lemma~\ref{lem:marked-intertwining}.

For $1\le q\le2^n$ use~\eqref{eq:path-sqrt-advantage} with~\eqref{eq:feistel-opening}. Cauchy--Schwarz gives
\[
 \begin{aligned}
 \Adv_{\cD}^{\mathrm q}(\mu_r,q)
 &\le 8\,2^{-n/2}\sum_{i=0}^{q-1}\sqrt{18i+6}\\
 &\le 8\,2^{-n/2}\sqrt{q(9q^2-3q)}
 \le 24q^{3/2}2^{-n/2}.
 \end{aligned}
\]
The advantage is zero for $q=0$ and at most one for every $q$. Since $24q^{3/2}2^{-n/2}>1$ for $q>2^n$, this proves~\eqref{eq:feistel-sharp-bound} for all $q$ at the two base round counts.{} As in~\eqref{eq:period-quantum-bound}, the dependence on $q$ and $n$ is $q^{3/2}2^{-n/2}$.

For larger round counts the remaining rounds form an independent permutation $S$ applied after the base construction. Since the insertions respect each answer projection, Corollary~\ref{cor:opening-composition} with $R=\Id$ preserves the estimate at the original budget $q$. The ideal law remains uniform after composition with $S$. This gives~\eqref{eq:feistel-sharp-bound} for every $r\ge4$ under CPA and every $r\ge5$ under CCA.
\end{proof}

\section{Conclusion and Open Questions}\label{sec:conclusion-open}

Two classical transcripts containing the same input--output pairs impose the same constraint on a permutation. The order in which the adversary learned those pairs can still affect its next decision. We therefore represent the constraint by a matching and keep the order of the queries in the strategy. Both classical and quantum security can then be expressed in terms of the same matching probabilities.

This separation gives a direct link between the two proof methods. Taking the diagonal of each matrix in a feasible solution of the quantum dual SDP gives a feasible solution of the classical dual LP with the same bound. After normalization by the matching probabilities of a uniform permutation, the classical dual step averages over the possible replies, as in Vaudenay's adaptive recursion.

The quantum dual serves two purposes here. When the cipher distribution is invariant under independent XOR shifts of the inputs and outputs, the Wu--Bao measurement attains the dual bound for a suitable choice of parity and direction. This proves its optimality for one quantum query under both CPA and CCA (Theorem~\ref{thm:one-walsh}). For balanced Feistel, the dual gives a security bound without requiring us to identify an optimal strategy. The same entries in the three inner round tables can be grouped into paths in several ways. We average over these groupings and bound the change in the average when a query singles out one path. The dual turns this local estimate into a bound for the entire interaction.

For balanced Feistel on $2n$-bit blocks with independent uniform round functions, the minimum numbers of rounds for security against polynomially many quantum queries are four under CPA and five under CCA (Corollary~\ref{cor:feistel-rounds}). In both cases Theorem~\ref{thm:balanced-feistel-flagship} bounds the distinguishing advantage by $O(q^{3/2}/2^{n/2})$. This estimate leaves two quantitative questions.

\paragraph{Four rounds under quantum CPA.}
Together with the result of Hosoyamada and Iwata, our bound gives a query complexity of $\Theta(2^{n/3})$ for constant advantage (Section~\ref{sec:balanced-results}). Can we bound the distinguishing advantage by $O(q^3/2^n)$ throughout $1\le q\le 2^{n/3}$? At $q=\lfloor 2^{n/4}\rfloor$, for instance, this would improve the guarantee from $O(2^{-n/8})$ to $O(2^{-n/4})$.

\paragraph{Five rounds under quantum CCA.}
Here our bound leaves the query complexity for constant advantage unresolved. It guarantees vanishing advantage for $q=o(2^{n/3})$. Does the advantage still tend to zero for $q=\lfloor 2^{(1/3+\epsilon)n}\rfloor$ for some fixed $\epsilon>0$, when the adversary can choose between encryption and decryption in superposition?

\phantomsection
\makeatletter
\begingroup
\def\toclevel@section{0}
\addcontentsline{toc}{section}{References}
\endgroup
\makeatother
\begingroup
\raggedright

\endgroup

\end{document}